\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,tikz,multicol}
\usepackage{changepage}
\usepackage{fancyvrb}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{03C6}{\ensuremath{\varphi}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_0}}
\DeclareUnicodeCharacter{2097}{\ensuremath{{}_l}}
\DeclareUnicodeCharacter{2102}{\ensuremath{\mathbb C}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb R}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\setlist{itemsep=0pt,parsep=0pt,topsep=2pt,partopsep=0pt}
\setlist[enumerate]{label=\textup{(\arabic*)},ref=\arabic*}
\setlist[enumerate,2]{label=\textup{(\alph*)},ref=\alph*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareUrlCommand\leanname{\urlstyle{tt}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hq}{\mathbb{H}}
\newcommand{\Oc}{\mathbb{O}}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Herm}[2]{\mathrm{Herm}_{#1}(#2)}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Dens}[1]{\mathcal{D}_{#1}}
\newcommand{\psd}{\succeq 0}
\newcommand{\J}{\mathsf{J}}
\newcommand{\jp}{\circ}
\newcommand{\Lm}[1]{L_{#1}}
\newcommand{\Qr}[1]{U_{#1}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{r}
\newcommand{\Om}{\Omega}
\newcommand{\Omo}{\Omega^{\circ}}
\newcommand{\G}{G}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Jz}{\J_{0}}
\newcommand{\Alb}{\mathsf{A}}
\newcommand{\Spin}[1]{\mathsf{V}_{#1}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\hl}{\lambda}
\newcommand{\Pc}[2]{\J_{#1#2}}
\newcommand{\jsize}{\mathfrak{s}}
\newcommand{\Al}{\mathcal{A}}
\newcommand{\Words}{\Al^{*}}
\newcommand{\emptyword}{\varnothing}
\newcommand{\W}[1]{W_{#1}}
\newcommand{\K}[1]{K_{#1}}
\newcommand{\Sbar}{\overline{S}}
\newcommand{\units}{\Sbar^{\times}}
\newcommand{\Zcl}[1]{\overline{#1}^{\mathrm{Zar}}}
\newcommand{\mem}{\mathfrak{m}}
\newcommand{\reach}{\mathcal{R}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\nlp}{\mathsf{r}}
\newcommand{\tf}[2]{\langle #1,#2\rangle_{\tr}}
\newcommand{\Blk}{\mathcal{B}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\Ws}{\overline{W}}
\newcommand{\nlpr}[1]{\nlp_{#1}}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\newcommand{\leanrepo}{\href{https://github.com/macgregor-sudo/finite-quantum-memory}{\texttt{github.com/macgregor-sudo/finite-quantum-memory}}}
\usepackage{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\usepackage{leannote}
\hypersetup{pdftitle={On Albert's theorem and the cone without amplitudes},pdfauthor={Robert R. MacGregor}}
\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\pagenumbering{roman}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v2\enspace$\cdot$\enspace 24 December 2026\par}
\vspace{0.9in}%

{\Large On Albert's theorem\\[0.25ex] and the cone without amplitudes\par}%
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}%
\coverhead{Abstract}
Choose one of three measurements independently and uniformly at each step, make it on the same system and record the outcome. For a particular triple of unsharp measurements on the Albert algebra $\mathsf A=\mathrm{Herm}_3(\mathbb O)$, all three outcomes are possible in every state. Starting from the maximally mixed state, the outcome process admits a finite hidden Markov model. If each choice is recorded too, how many levels must a quantum device have to reproduce the full record probabilities $p(w)$? No finite number will do. A $d$-level realization with one initial state and one fixed completely positive map per choice--outcome pair for all lengths would give a unital Jordan embedding $\mathsf A\hookrightarrow\mathrm{Herm}_m(\mathbb C)$ for some $m\le d$. Albert proved that no such embedding exists. Yet for all past and future words $u,v$, $p(uv)=\operatorname{Tr}(Q_uR_v)$ with $12\times12$ complex positive semidefinite matrices $Q_u,R_v$. No smaller size works for all records.

\vspace{0.3in}
\coverhead{AI Statement}
The text, mathematics and original Lean~4 code were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.2, Sol~6.2) and Gemini~4 (Carbon, Argon, Neon). Every numbered theorem, proposition, lemma and corollary is formalized in Lean (Appendix~\ref{app:formalization}).
\emph{Except for this sentence, all content herein was generated by AI and has not been understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \leanrepo\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
 \clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:1}

\leannoteexplain{Margin notes name the Lean declarations used for the adjacent statement and say how the Lean statement relates to the printed one; see Appendix~\ref{app:formalization}.}%
Measure a quantum system with $n$ levels again and again, each time with one of a few fixed unsharp (not projective) measurements
chosen independently with the same probabilities each time, and record the setting and the outcome. The system itself is a device with $n$ levels that
reproduces the probabilities of all records. For sufficiently rich measurements no device with fewer
levels can do so. This paper asks how many levels are needed when the observables form a different algebra.

A measurement record is a word $w$ over a finite alphabet of letters, and the probabilities of the records form a
\emph{function on words} $p$ (Definition~\ref{def:function-on-words}). A \emph{completely positive (CP) realization} of $p$ uses a finite quantum memory of dimension $d$. It consists of a density
matrix on $\C^d$ and one CP map per letter. The value at a word is the trace after its maps are applied. The
same density matrix and the same maps serve for words of every length. A CP realization is normalized if the sum of its maps preserves trace.
The least such $d$ is written $\mem(p)$, and $\mem(p)=\infty$ if no CP realization exists.

Jordan, von Neumann and Wigner classified the simple finite-dimensional formally real algebras of observables,
the \emph{Euclidean Jordan algebras}
\cite[\S1, pp.~30--31; \S22, Fundamental Theorem~2, pp.~63--64]{JordanvNWigner1934}. Apart from $\R$, the simple ones
$\J$ are the real, complex and quaternionic Hermitian matrices with the product $x\jp y=\frac12(xy+yx)$, the spin
factors, and one exception, the Albert algebra $\Alb$ of Hermitian $3\times3$ matrices over the octonions. Albert
proved that $\Alb$ is not an algebra of real matrices with this product
\cite[\S1, p.~65; \S6, Thm.~5, pp.~70--73]{Albert1934}, \cite[\S22, p.~64]{JordanvNWigner1934}
and later ruled out all associative algebras \cite[pp.~372--374]{Albert1950}. A system with observables $\Alb$
is a mathematical system, and no claim is made that it occurs in nature.

By Theorem~A, every CP realization of the probabilities of
one sufficiently rich measurement process yields a faithful unital Jordan representation of the observables
$\J$ by complex Hermitian matrices, of size at most the dimension of the realization. For $\Alb$ this is
impossible, so no such process on $\Alb$ has a CP realization.

Fanizza, Lumbreras and Winter give processes with no finite CP realization whose unique admissible stable cones
have no semidefinite representation \cite[arXiv v2, Thms.~7--8, pp.~6--7]{FLW2024}. For the nine-letter process
on $\Alb$ studied here, the cone $\Om$ of squares has a small positive semidefinite (psd) lift.
It is the image under a linear map of a linear slice of the cone of $12\times12$ complex psd matrices.
(For a quasi-realization, as in Definition~\ref{def:function-on-words}, an admissible stable cone is a closed convex cone of functionals
that contains the readout functional, is mapped into itself by composition with the operator of each letter, and is
nonnegative on the start vector \cite[arXiv v2, Prop.~2 and the paragraph after it,
pp.~3--4]{FLW2024}.)

A psd lift of the cone, or a psd factorization of each past--future table of probabilities, does not supply CP
letter maps. The Hankel block of $p$ at $(s,t)$ is the matrix $(p(uv))$ over past words $u$ of length $s$
and future words $v$ of length $t$, and a factorization through $k\times k$ psd matrices assigns psd matrices $Q_u$
and $R_v$ with $p(uv)=\Tr(Q_uR_v)$; the least $k$ is the complex psd rank. Nothing in such a factorization asks that appending a letter to the past act by a
CP map on the factors. For the nine-letter process below, the factorizations of all Hankel blocks come from one
psd lift of the whole cone (Proposition~\ref{prop:twelve-lift}), and still no CP realization exists.

\emph{Main results.} The central hypothesis is a \emph{Zariski-dense quasi-realization} of $p$ on a simple Euclidean Jordan algebra $\J$ of
rank at least two. Let $\Om$ be the cone of squares of $\J$ and $\G$ the identity component of the
determinant-one subgroup of the cone automorphism group $G(\Om)$ of Faraut and Kor\'anyi
\cite{FarautKoranyi1994}. A minimal quasi-realization of $p$ on $\J$ (a start vector, letter operators
and a readout functional reproducing $p$) is Zariski dense if the elements $g\in\G$ for which both $g$ and
$g^{-1}$ are limits of positively rescaled word operators are Zariski dense in $\G$
(Definition~\ref{def:zariski-dense}). Thus any polynomial equation in the matrix entries
that holds for these reversible updates must hold throughout $\G$.

Theorem~A (Theorem~\ref{thm:A}): for such $p$, every CP realization of dimension $d$ yields a Jordan
representation of $\J$, in this paper always a faithful unital one by complex Hermitian matrices
(Definition~\ref{def:jordan-rep}), of size at most $d$. Hence $\mem(p)$ is at least the least size $\jsize(\J)$ of a
Jordan representation. The hypothesis concerns the word probabilities only: neither an embedding of $\J$ in the
matrices of the realization nor an action of $\G$ on them is assumed. The CP maps need not sum to a trace-preserving
map, so the exclusion covers a larger class than quantum instruments. The word \emph{amplitudes} in the title refers
to a complex space carrying a faithful unital Jordan representation of $\J$ by Hermitian matrices. A Jordan algebra that embeds in an associative algebra with the product
$\frac12(xy+yx)$ is called \emph{special}, and one that does not is called \emph{exceptional}.
By Albert's theorem \cite[pp.~372--374]{Albert1950} and the classification
(Theorems~\ref{thm:albert} and~\ref{thm:jvnw}), the Albert algebra is the only exceptional
simple Euclidean Jordan algebra.

Theorem~B (Theorem~\ref{thm:B}): if moreover $p$ is normalized and stationary and its letter operators are positive
multiples of elements of $\G$, then $p$ has a CP realization of dimension $d$ if and only if $\J$ has a Jordan
representation of size at most $d$, so $\mem(p)=\jsize(\J)$. Table~\ref{tab:capacity} lists the resulting values
\cite[\S4, p.~1070]{HancheOlsen1983}, \cite[\S3.3, Table~1, p.~19]{BarnumGraydonWilce2020}, and each row occurs
(Proposition~\ref{prop:witness}).

Counting dimensions gives $\dim\J\le d^2$, since the reachable matrices span a real
subspace of $\Herm d\C$ that maps onto $\J$ (Lemma~\ref{lem:quotient}). For $\Herm n\C$
this gives the full bound $d\ge n$. For the spin factor $\Spin m$ it gives only
$d\ge\sqrt{m+1}$, while the least dimension grows exponentially in $m$. For the
Albert algebra it gives $d\ge6$, yet no finite dimension suffices.

\begin{table}[htbp]\centering\footnotesize
\caption{Rank and $\mem(p)$ for the functions of Theorem~\ref{thm:B}. The rank of $\J$ is the number of atoms
(primitive idempotents) in a \emph{Jordan frame}, a family of orthogonal atoms summing to the identity element;
it is the capacity of the full Jordan model, the largest number of states one measurement distinguishes perfectly
\cite[Sec.~II.B, p.~3]{MasanesMuller2011}, \cite[\S3.1, pp.~11--13]{BarnumGraydonWilce2020}.}\label{tab:capacity}
\begin{tabular}{@{}lcc@{}}
\toprule
Algebra & Rank & $\mem(p)$\\
\midrule
real, $\Herm n\R$, $n\ge3$ & $n$ & $n$\\
complex, $\Herm n\C$, $n\ge3$ & $n$ & $n$\\
quaternionic, $\Herm n\Hq$, $n\ge3$ & $n$ & $2n$\\
spin factor $\Spin m$, $m\ge2$ & $2$ & $2^{\lfloor m/2\rfloor}$\\
Albert algebra, $\Alb=\Herm3\Oc$ & $3$ & $\infty$\\
\bottomrule
\end{tabular}
\end{table}

Theorem~C (Theorem~\ref{thm:C}): the nine-letter process $\nlp$, a normalized stationary function on words with
rational values and a Zariski-dense quasi-realization on $\Alb$ of dimension $27$, has no CP realization. It starts
from the maximally mixed state $e/3$ ($e$ the identity element). At each step one of three frames with rational entries is chosen independently and
uniformly, then measured at sharpness $\frac12$ (Definition~\ref{def:tests}), and the setting is recorded with the outcome. More generally, a function on words with a Zariski-dense quasi-realization on $\Alb$
has no CP realization.

The cone $\Om$ has a complex psd lift of size $12$ and none smaller, and the Hankel blocks of $\nlp$ with
sufficiently long past and future have complex psd rank exactly $12$ (Proposition~\ref{prop:twelve-lift} and
Theorem~\ref{thm:twelve}). Twelve measures the size of a factorization, not the dimension of a CP realization.

A locally purified state (LPS) applies CP maps that may change from site to site, between matrix spaces whose sizes,
the bond dimensions, may vary. For any fixed bound on the bond dimensions, no LPS reproduces the length-$L$ marginal
of $\nlp$ once $L$ is large enough (Theorem~\ref{thm:lps}), and the least total variation distance from that
marginal to the distributions of such LPS tends geometrically to one, uniformly in the start state
(Theorem~\ref{thm:tv}).

Recording only the outcomes gives a process with a finite nonnegative realization (Proposition~\ref{prop:erased}).
Depolarizing every update at a fixed rate $0<\varepsilon<1$ also gives a process with a finite nonnegative
realization (Section~\ref{sec:open}).

\emph{The proof of Theorem~A.} Compress the CP realization to the support of its reachable states, the images
of its density matrix under its word maps. By Lemma~\ref{lem:quotient} their span maps onto $\J$
by a quotient map intertwining the word operators. Among the limits of positively rescaled word maps inducing the
identity on the minimal quasi-realization, take a CP idempotent of least rank. Its range can be identified
with a sum of matrix blocks. Each $g\in\G$ lifts to a blockwise congruence $X\mapsto AXA^*$, and the Lie
algebra $\g$ of $\G$ lifts through a homomorphism $s$ acting by $X\mapsto s(Z)X+Xs(Z)^*$.

For $H_a$ defined by a Jordan frame and a traceless $a$ (\S\ref{ss:jordan}), the eigenvalues of $s(H_a)$
are real and add in pairs within each block under the lifted action. Let $\mu$ be the largest across all blocks.
In block coordinates the image of the reachable span under the idempotent contains a positive definite
element. Its component at $2\mu$ is positive semidefinite and has nonzero image in $\J$.
Conversely every eigenvalue of $H_a$ on $\J$ is a pair sum, so the largest is $2\mu$.
Choose $H_a\ne0$ and a block attaining $\mu>0$. It has a nonzero weight space.
On the sum of all its nonzero weight spaces the bound for all $H_a$ makes the frame atoms act
by idempotents that annihilate one another, and derivations extend the product identity to all of $\J$
(Theorem~\ref{thm:halfweight-jordan}). An irreducible subspace gives the Hermitian representation.
\[
\underset{\text{compress}}{\ref{lem:support}}\to
\underset{\text{idempotent}}{\ref{prop:minimal-rank-idempotent}}\to
\underset{\text{blocks}}{\ref{thm:choi-effros}}\to
\underset{\text{lifts}}{\ref{thm:lie-action}}\to
\underset{\text{half weights}}{\ref{prop:pair-sum}}\to
\underset{\text{Jordan product}}{\ref{thm:halfweight-jordan}}\to
\underset{\text{Hermitian}}{\ref{thm:doubling}}.
\]
Proofs printed only in outline are headed ``Idea of proof''; Appendix~\ref{app:formalization} lists them and names
the Lean formalization that supplies their details.

\subsection{Relation to earlier work}\label{ss:intro-earlier}

Satake classified linear embeddings of self-dual homogeneous cones into positive definite Hermitian forms
equivariant under groups inducing the full connected cone actions \cite[\S\S2.1--2.2, pp.~123--125; Thm.~1, pp.~125--127; \S3.4,
pp.~131--132; \S4, Cases~1--5, pp.~133--138]{Satake1972}, \cite[p.~219]{Satake1976corr}. His classification excludes
the cone of squares of $\Alb$ \cite[\S4, Case~5, p.~138]{Satake1972} and gives the congruence construction normalized in
Proposition~\ref{prop:sufficiency}. Garner and M\"uller characterize the unrestricted probabilistic models
embedding exactly in finite-dimensional quantum theory as those of special Euclidean Jordan algebras
\cite[arXiv v2, Def.~1, p.~2; Lemma~3, pp.~3--4; Main Theorem, p.~4]{GarnerMuller2020}, \cite[Def.~2, p.~8; Lemma~8,
pp.~12--13; Thm.~2, p.~13]{MullerGarner2023}. Satake assumes the equivariance, and Garner and M\"uller start from
an embedding of the states and effects of the whole model. Theorem~\ref{thm:A} assumes only a CP realization of one
function on words with a Zariski-dense quasi-realization on $\J$. The congruence action of each element of $\G$ and of $\g$ on the
range of a minimal-rank idempotent of the realization (Theorem~\ref{thm:lie-action}) is derived from these hypotheses, not assumed, and the conclusion is a
Jordan representation of size at most the dimension of the realization.

The terms quasi-realization and CP realization are those of Monr\`as and Winter, whose CP realization problem asks
for a normalized stationary CP realization \cite[arXiv v1, Defs.~1--2, p.~2; Def.~8, p.~7]{MonrasWinter2016}, for the hidden quantum Markov models of
Monr\`as, Beige and Wiesner \cite[arXiv v2, \S\S4.1--4.2, pp.~9--10]{MonrasBeigeWiesner2010}. There the function is the word distribution of a stochastic process and
the sum of the CP maps preserves trace; here the same notions are used for any function on words, and normalization
is stated where it is assumed. The criterion of Monr\`as and Winter \cite[arXiv v1, Thm.~21, p.~25]{MonrasWinter2016} requires a semidefinite representable cone of maps containing the letter operators, with compatible cones for the start and readout. For stationary processes, Vidyasagar's survey shows that when the Hankel matrix
$(p(uv))$, over all pairs of words $u,v$, has finite rank, quasi-realizations of that dimension, called regular there,
exist and are unique up to similarity, and that finite Hankel rank does not imply a realization by a hidden Markov
model \cite[preprint of 23 March 2009, \S5; \S7, Def.~5 and Thms.~7.1--7.2]{Vidyasagar2011}. The survey also gives the history of these results
from Blackwell and Koopmans, Gilbert, Dharmadhikari, Fox and Rubin, Dharmadhikari and Nadkarni, Erickson, Heller and
Picci, and Ito, Amari and Kobayashi.

For translation-invariant states of quantum spin chains the construction corresponding to quasi-realizations
is the finitely correlated state of Fannes, Nachtergaele and Werner, whose $C^*$-finitely correlated subclass is generated by a
completely positive map \cite[Def.~2.4, pp.~450--451]{FannesNachtergaeleWerner1992}. They left open whether a finitely
correlated state over a classical chain, one whose one-site algebra is abelian, must be $C^*$-finitely correlated
\cite[\S7.1, p.~481]{FannesNachtergaeleWerner1992}, and Fanizza, Lumbreras and Winter answer this question in the
negative \cite[arXiv v2, \S1, p.~2]{FLW2024}. Kliesch, Gross and Eisert set
these states beside hidden Markov models and quasi-realizations \cite[arXiv v2, Table~I, p.~1]{KlieschGrossEisert2014}
and prove that whether a translation-invariant matrix product operator is positive at every system size is
undecidable, and NP-hard when the system size is part of the input \cite[arXiv v2, Thms.~4--5, p.~3]{KlieschGrossEisert2014}.

Riechers and Elliott
prove $d\ge\sqrt n$ for a minimal quasi-realization of dimension $n$, here $\dim\J$
\cite[arXiv v1, \S IV, Thm.~2, p.~5]{RiechersElliott2025}. Zonnios, Boyd and Binder study spectral bounds on the
memory required to generate a stochastic process \cite[arXiv v2, \S IV]{ZonniosBinderBoyd2024}. Memory for sequences of
measurements is also counted by Kleinmann, G\"uhne, Portillo, Larsson and Cabello, who find the least number of
internal states of a classical automaton reproducing the certain predictions of sequential Peres--Mermin
measurements (three states, four with the compatibility conditions) \cite[arXiv v2, Thms.~1--2, pp.~4--5]{KleinmannGuhnePortilloLarssonCabello2011}, and by Budroni,
Fagundes and Kleinmann, who measure the memory of a machine in a generalized probabilistic theory by its number of
perfectly distinguishable states, the Hilbert-space dimension for quantum machines, and compare classical, quantum
and more general two-state machines \cite[arXiv v2, \S III, eq.~(7), pp.~4--6; \S IV, pp.~7--8]{BudroniFagundesKleinmann2019}.

For a conditional probability table with one row per preparation and one complete measurement, Dumas \cite[\S16.2, eqs.~(95a--d), and \S19, items~11--12]{Dumas2026} identifies the least unassisted quantum dimension with the complex psd rank and points out that the updates must be compatible across cuts. With classical storage free, Bisio, D'Ariano, Perinotti and Sedlák \cite[arXiv v1, Thm.~3 and eq.~(24), p.~6]{Bisio2012} give a three-step quantum strategy for which the minimum quantum dimensions at the two cuts cannot be attained together.

Vinberg classified homogeneous cones by $T$-algebras
\cite[Russian original, Ch.~III, \S9, Thm.~4, p.~354]{Vinberg1963}. Chua gives their real psd slices
\cite[Cor.~4.3, p.~506]{Chua2003}. For Rothaus \cite[as cited in Tun\c{c}el and Vandenberghe]{Rothaus1966} and Ishi
\cite{Ishi2015}, see the history in \cite[\S6, p.~706]{TuncelVandenberghe2023}. Chua uses Ishi's block-matrix
slices to characterize the homogeneous cones whose rank equals the Carath\'eodory number of their closure
\cite[arXiv v2, Thm.~2.1, p.~3; Thm.~4.3, p.~16]{Chua2025}. Yin's exceptional tube domain gives a size-$17$ slice
(spectrahedral representation) for the cone of squares of $\Alb$ \cite[arXiv v1, \S1, pp.~2--3, the display defining $R_{VI}(27)$ and its blocks]{Yin1986}. Yamasaki and Nomura minimize
size among faithful real-clan representations \cite[Prop.~3.9, eq.~(3.19), Thm.~3.11, Rem.~4.7 and Thm.~4.13]{YamasakiNomura2015}.

The Hankel-block factorizations of Proposition~\ref{prop:twelve-lift} arise from a conic lift (psd lift) of $\Om$ \cite[Def.~2.1, p.~3; Thm.~2.4, p.~4; Cor.~2.6, p.~5]{GouveiaParriloThomas2013}, and the complex
psd rank of a Hankel block, the least $d$ with $\nlp(uv)=\Tr(X_uY_v)$ for psd $X_u,Y_v\in\Herm d\C$, is the Hermitian psd
rank of Fawzi et al.\ \cite[\S2.2, p.~6]{FawziGouveiaParriloRobinsonThomas2015}.

De las Cuevas, Schuch, Pérez-García and Cirac \cite[\S3.2, Result~2]{DeLasCuevas2013} give classical states with bounded operator Schmidt rank at every cut and unbounded purification rank, witnessed at one cut. De las Cuevas, Cubitt, Cirac, Wolf and Pérez-García \cite[Thm.~1]{DeLasCuevas2016} give diagonal states for which no single translation-invariant periodic purification tensor works at every length.
Theorem~\ref{thm:tv} addresses, for
these processes and in total variation, the approximation question of Glasser et al.\
\cite[\S4, p.~8]{Glasser2019}; De las Cuevas, Klingler and Netzer treat entrywise norms with $p>1$
\cite[arXiv v2, \S5.2, Cor.~30, pp.~25--27]{DeLasCuevasKlinglerNetzer2021}. Klingler, Netzer and De les Coves show
that positive semidefinite and purification ranks of multipartite and translation-invariant decompositions can drop
under arbitrarily small perturbations, so that the corresponding sets of probability distributions and of density matrices generated by local
measurements or channels on states of bounded rank are not closed
\cite[arXiv v2, Fig.~2, p.~2; Thm.~6 and \S4.1, pp.~9--11]{KlinglerNetzerDeLesCoves2025}.
\section{Quasi-realizations, CP realizations and Zariski density}\label{sec:2}

A function on words assigns a nonnegative number to every finite word, and a CP realization reproduces it with a density matrix
and one completely positive map per letter. The span of the states reached by a CP realization has the minimal
quasi-realization as a quotient. For the lower bound, the minimal realization is on a Jordan algebra.
Among the symmetries in $\G$, those that word operators can approximate in both directions up to positive
rescaling must be Zariski dense in $\G$.

\phantomsection\label{ss:functions}%
Throughout, $\Al$ is a finite alphabet and $\Words$ the set of finite words $w=a_1\cdots a_n$, read left to
right, $a_1$ first in time. Write $\Mat d$ for the complex $d\times d$ matrices, $\Dens d$ for the density matrices, and call a linear map
$K$ between matrix spaces completely positive (CP) if $K(x)=\sum_\alpha A_\alpha xA_\alpha^*$ for finitely many $A_\alpha$.

\begin{definition}\label{def:function-on-words}
\begin{enumerate}[ref=\thetheorem(\arabic*),wide=0pt]
\item A \emph{function on words} is a function $p:\Words\to\R_{\ge0}$ with $p(\emptyword)=1$, that is, a
  formal power series in noncommuting variables with nonnegative coefficients and constant term $1$
  \cite{Fliess1975}. It is \emph{normalized} if
  $\sum_{a\in\Al}p(wa)=p(w)$ and \emph{stationary} if $\sum_{a\in\Al}p(aw)=p(w)$, for every $w\in\Words$. A
  normalized $p$ is called a \emph{process}. It gives the word probabilities of a stochastic process on $\Al$,
  stationary exactly when $p$ is. Its restriction to $\Al^L$ is its \emph{length-$L$ marginal}.
\item A \emph{quasi-realization} $M=(V,\rho,(W_a)_{a\in\Al},\varepsilon)$ of $p$ consists of a
  finite-dimensional real space $V$, a \emph{start} $\rho\in V$, letter operators $W_a\in\End V$ and a \emph{readout}
  $\varepsilon\in V^*$ with $p(w)=\varepsilon(\W w\rho)$ for the \emph{word operators} $\W w=W_{a_n}\cdots W_{a_1}$. It is
  \emph{minimal} if the reachable states $\W w\rho$ span $V$ and the functionals $\varepsilon\circ\W w$ span $V^*$.
  The \emph{closed word monoid} $\Sbar(M)\subseteq\End V$ is the Euclidean closure of
  $\{c\,\W w:c>0,\ w\in\Words\}$, a monoid with identity $\W\emptyword=1$, and its \emph{group of units} is
  $\units(M)=\{g\in\Sbar(M):g\text{ invertible},\ g^{-1}\in\Sbar(M)\}$.
\item A \emph{CP realization of dimension $d$} of $p$ is a density matrix $\sigma\in\Dens d$ and CP maps
  $K_a:\Mat d\to\Mat d$, $a\in\Al$, with $p(w)=\Tr\K w(\sigma)$, where $\K w=K_{a_n}\circ\cdots\circ K_{a_1}$.
  No trace preservation is assumed. The least $d$ for which a CP realization exists is the \emph{memory} $\mem(p)$ of $p$, and
  $\mem(p)=\infty$ if there is none. A CP realization is \emph{normalized} if $\sum_aK_a$ is trace preserving, and
  \emph{normalized stationary} if moreover $\sum_aK_a(\sigma)=\sigma$. A \emph{nonnegative realization} is a
  quasi-realization on some $\R^n$ whose start, readout and letter operators have nonnegative entries. For a process,
  one whose start is a probability vector, whose readout sums the coordinates and whose letter operators sum to a
  column-stochastic matrix is a realization by a hidden Markov model \cite[2009 preprint, Def.~4]{Vidyasagar2011}.
\end{enumerate}
\end{definition}

If $\W w=c\,1$, $c>0$, for a word $w=xay$, the factors of $\W yW_a\W x$ are invertible.
Cyclically permuting them therefore leaves this scalar operator unchanged, so
$\W{yx}W_a=W_a\W{yx}=c\,1$ and every positive multiple of $W_a$ is a unit of $\Sbar(M)$.

In a CP realization the same density matrix and the same letter maps serve for words of every length, for example
$p(ab)=\Tr K_b(K_a(\sigma))$. So $\mem(p)$ is the dimension of one realization of the whole function, not a bound
for realizations of its restrictions to each length chosen separately, and dimension means the size $d$ of the
matrices. As no trace preservation is assumed, excluding CP realizations excludes a larger class than the normalized
ones.

To obtain the minimal quasi-realization from any other, restrict to the span of the reachable states and identify
vectors with the same readout after every continuation.

\leannote{formal}{\leandecl{LinearModel.exists_reachable_quotient}.}
\begin{lemma}[Ito, Amari and Kobayashi {\cite[\S II, Thm.~1, pp.~325--326]{ItoAmariKobayashi1992}}; Monr\`as and Winter {\cite[arXiv v1, \S4, Thm.~9, pp.~9--10]{MonrasWinter2016}}]\label{lem:quotient}
Let $M'=(V',\rho',W'_a,\varepsilon')$ be a quasi-realization of $p$, let $\reach'\subseteq V'$ be the span of its
reachable states, and let $M=(V,\rho,W_a,\varepsilon)$ be a minimal quasi-realization of $p$. There is a linear
surjection $q:\reach'\to V$ with $q(\W w'\rho')=\W w\rho$ for all $w$, $q\circ W'_a=W_a\circ q$ and
$\varepsilon'=\varepsilon\circ q$ on $\reach'$.
\end{lemma}

\begin{proof}
If $\sum_kt_k\W{w_k}'\rho'=0$, then $\varepsilon\W v(\sum_kt_k\W{w_k}\rho)=\sum_kt_kp(w_kv)=0$ for all $v$, so
$\sum_kt_k\W{w_k}\rho=0$ by minimality. Hence $q$ is well defined and onto, and the identities hold on reachable states.
\end{proof}

A CP realization of dimension $d$ is a quasi-realization on the real space of $d\times d$ Hermitian matrices, with
readout $\Tr$, so Lemma~\ref{lem:quotient} applies to it. For a quantum realization of a stochastic process, Churilov \cite[Def.~3, eq.~(17), Thms.~4 and~6, Prop.~9]{Churilov2026} requires one quotient map on the reachable span to intertwine every letter update with its shift and bounds the psd rank of each finite past--future table by the dimension of the quantum memory. Compare the minimal linear representation of a finitely
correlated state, which Fannes, Nachtergaele and Werner construct as a quotient and show to be unique up to linear
isomorphism \cite[Prop.~2.1, p.~449]{FannesNachtergaeleWerner1992}.

\phantomsection\label{ss:jordan}%
In the quasi-realization of the nine-letter process (\S\ref{sec:7}), the Jordan algebra is the space of observables
and its cone of squares contains the start and all reachable states.

Let $\J$ be a simple Euclidean
Jordan algebra of rank $\rk\ge2$, with product $x\jp y$, identity element $e$, $\Lm xy=x\jp y$ and
the \emph{quadratic representation} $\Qr x=2\Lm x^2-\Lm{x^2}$. A \emph{Jordan frame} is a family $c_1,\dots,c_\rk$ of
orthogonal primitive idempotents with sum $e$. Primitive idempotents are called \emph{atoms}; Barnum, Graydon and Wilce call them minimal or primitive projections
\cite[\S3.1, pp.~11--13]{BarnumGraydonWilce2020}. The trace $\tr$ is $1$ on atoms,
$\Jz=\{\tr x=0\}$, $x_0=x-\frac{\tr x}{\rk}e$, and the trace form, or \emph{trace product}, $\tf xy=\tr(x\jp y)$ is an associative inner product. The cone of squares $\Om=\{x\jp x:x\in\J\}$, the closure of the symmetric cone of $\J$
\cite{FarautKoranyi1994}, is self-dual for the trace form, with interior $\Omo$. It is the conical hull of the atoms. The group $\G$ is the identity
component of $\{g\in\GL(\J):g\Om=\Om,\ \det g=1\}$, and $\g=\Der\J\oplus\Lm{\Jz}$, with $\Der\J$ the derivations; $\G$ is Satake's semisimple part $G_s$ of $\mathrm{Aut}_0(\Omo)$~\cite[\S\S1.1--1.2, pp.~122--123]{Satake1972}.

Fix a frame. The \emph{Peirce space} $\Pc ij$ ($i\ne j$) is $\{x:c_i\jp x=c_j\jp x=\tfrac12x\}$; for an
idempotent $c$, $\J(c,\lambda)=\{y:c\jp y=\lambda y\}$ is its \emph{Peirce $\lambda$-space}. For traceless
$a\in\R^\rk$ ($\sum a_i=0$) put $H_a=2\Lm{\sum_ka_kc_k}$; these form an abelian subalgebra $\fa\subseteq\g$
spanned by $h_{ij}=2\Lm{c_i-c_j}$, and $H_a=\sum_{i\ne p}a_ih_{ip}$ for every $p$.

\leannote{route}{\leandecl{endLieAlgebra_coneGroup_eq}, \leandecl{coneGroup_isConnected}, \leandecl{innerDerivationSpan_eq_derivations}, \leandecl{reducedStructure_hasTrivialRadical}, \leandecl{Frame.peirce_decomposition}, \leandecl{Frame.slot_sl2}, \leandecl{exists_normalized_slot}, \leandecl{Frame.raise_reverse}, \leandecl{AlbertSequential.UnitalJordanProduct.innerDerivation_product}; direct commutator span.}
\begin{lemma}\label{lem:jordan-facts}
\begin{enumerate}[ref=\thetheorem(\arabic*),wide=0pt]
\item\label{lem:lie} $\G$ is closed and connected, and $\{Z\in\End\J:\exp(tZ)\in\G\ \forall t\in\R\}=\g$. The sum
  $\Der\J+\Lm{\Jz}$ is direct, $\Der\J$ is spanned by the commutators $[\Lm x,\Lm y]$~\cite[\S3, Thm.~2, p.~870]{Jacobson1949}, and $[D,\Lm x]=\Lm{Dx}$
  for $D\in\Der\J$. Derivations are skew-adjoint, every $\Lm x$ is self-adjoint, and $\g$ is semisimple~\cite[Chs.~II--IV]{FarautKoranyi1994}\,\cite[\S1.2, Prop.~1.1, p.~55]{Clerc2022}.
\item\label{lem:weights} $\J=\bigoplus_i\R c_i\oplus\bigoplus_{i<j}\Pc ij$ with every $\Pc ij\ne0$. The operator
  $H_a$ acts by $2a_i$ on $c_i$ and by $a_i+a_j$ on $\Pc ij$, so its largest eigenvalue is
  $\hl(H_a)=2\max_ia_i$~\cite[Thm.~IV.2.1, as cited in Roelands and Tiersma]{FarautKoranyi1994}\,\cite[arXiv v1, \S2.1, p.~3]{RoelandsTiersma2026}.
\item\label{lem:sl2} Let $i\ne j$, $z\in\Pc ij$, $D_z=[\Lm{c_i-c_j},\Lm z]$, $E_z=\Lm z+D_z$ and
  $F_z=\Lm z-D_z$. Then, by direct computation, $D_z$ is a derivation with $D_zc_i=-\tfrac12z$, $D_zc_j=\tfrac12z$ and $D_zc_k=0$ for
  $k\ne i,j$; $[h_{ij},E_z]=2E_z$, $[h_{ij},F_z]=-2F_z$; and $F_z$ is the operator $E_z$ of the pair $(j,i)$.
  Some $z\in\Pc ij$ has $z^2=c_i+c_j$, and then $(h_{ij},E_z,F_z)$ is an $\mathfrak{sl}_2$-triple.
\end{enumerate}
\end{lemma}

To normalize $z\in\Pc ij$ in part~(3), put $h=c_i-c_j$. Since $h\jp z=0$, $D_z z=\Lm h z^2$.
Applying $D_z$ to $h\jp z=0$ and using $D_z h=-z$ gives $z^2=\Lm h^2 z^2$.
By part~(2) only the $c_i,c_j$ components survive, and
$\tf{c_i}{z^2}=\tf{c_i\jp z}z=\tfrac12\tf zz$ with the same value for $c_j$. Thus
\[
  z^2=\tfrac12\tf zz\,(c_i+c_j).
\]
Taking $\tf zz=2$ gives $D_z z=h$ and $[E_z,F_z]=2[D_z,\Lm z]=2\Lm h=h_{ij}$.

\begin{definition}[Clerc {\cite[\S2.1, pp.~66--67]{Clerc2022}}, with complex values]\label{def:jordan-rep}
A \emph{faithful unital Jordan representation of $\J$ by complex Hermitian matrices}, of size $m$, is an injective
real-linear map $\varphi:\J\to\Mat m$ with Hermitian values, $\varphi(e)=1$ and
$\varphi(x\jp y)=\tfrac12(\varphi(x)\varphi(y)+\varphi(y)\varphi(x))$. In this paper a \emph{Jordan representation}
always means one of these. The least size of one is $\jsize(\J)$, or $\infty$ if there is none.
\end{definition}

Write
$\Spin m=\R\oplus\R^m$, $(s,u)\jp(t,v)=(st+u\cdot v,\ sv+tu)$, for the spin factor and $\Alb=\Herm3\Oc$ for the
Albert algebra, as in earlier AI-generated work of the author~\cite[App.~A.2--A.3, pp.~82--83]{EarlierSeq}.

\leannote{route}{\leandecl{spinFactorCoordinates_of_rankTwo}, \leandecl{traceless_dim_ge_two_of_rankTwo}, \leandecl{matrixFamilies_of_rank_ge_three}; via Peirce coordinates and Hurwitz.}
\begin{theorem}[Jordan, von Neumann and Wigner {\cite[\S22, Fundamental Theorem~2, pp.~63--64]{JordanvNWigner1934}}]\label{thm:jvnw}
Let $\J$ be a simple Euclidean Jordan algebra of rank $\rk$. If $\rk=2$, then $\J\cong\Spin m$ with
$m=\dim\J-1\ge2$. If $\rk\ge3$, then $\J\cong\Herm\rk K$, $K\in\{\R,\C,\Hq\}$, with product $\tfrac12(XY+YX)$, or $\rk=3$ and $\J\cong\Alb$.
\end{theorem}

Albert proved that $\Alb$ is isomorphic to no algebra of real matrices~\cite[\S6, Thm.~5, pp.~70--73]{Albert1934},
and embeds in no associative algebra with product $\frac12(xy+yx)$~\cite[pp.~372--374]{Albert1950}. Simplicity then
forces every such homomorphism to vanish. The formalized proof is the direct one of earlier AI-generated work of the
author~\cite[Thm.~F.5, p.~123]{EarlierSeq}.

\leannote{formal}{\leandecl{Native.jordanHom_eq_zero}; second sentence: \leandecl{finiteHermitianEmbedding_iff_not_isAlbert}.}
\begin{theorem}[Albert {\cite[\S6, Thm.~5, pp.~70--73]{Albert1934}, \cite[pp.~372--374]{Albert1950}}]\label{thm:albert}
Every real-linear map $\varphi$ from $\Alb$ into an associative real algebra with
$\varphi(x\jp y)=\tfrac12(\varphi(x)\varphi(y)+\varphi(y)\varphi(x))$ is zero. A simple Euclidean Jordan
algebra has a Jordan representation of some finite size if and only if it is not isomorphic to $\Alb$.
\end{theorem}

The first assertion excludes a Jordan representation of $\Alb$. For the converse in the second,
Proposition~\ref{prop:sizes}(3) gives finite sizes for all the other algebras of
Theorem~\ref{thm:jvnw}, and $\R$ has the scalar representation.

\phantomsection\label{ss:dense}%
With the Zariski density of Definition~\ref{def:zariski-dense}, each element of $\G$ has a congruence lift on the
range of a minimal-rank idempotent (Definition~\ref{def:minimal-rank-idempotent}) of any CP realization, and the Lie algebra action lifts by a homomorphism
(Theorem~\ref{thm:lie-action}).

\begin{definition}\label{def:zariski-dense}
For $R\subseteq\GL(V)$, the \emph{relative Zariski closure} $\Zcl R$ is the set of $g\in\GL(V)$ at which every
real polynomial in the matrix entries vanishing on $R$ vanishes. A \emph{Zariski-dense quasi-realization on $\J$} of
a function on words $p$ is a minimal quasi-realization $M=(\J,\rho,W_a,\varepsilon)$ of $p$ with
$\G\subseteq\Zcl{\G\cap\units(M)}$.
\end{definition}

In words, a unit of $\Sbar(M)$ is an update that later updates undo, up to a positive factor and up to limits.
The definition asks that the units lying in $\G$ satisfy no polynomial equation in the matrix entries that fails
somewhere on $\G$. It asks neither for density in the Euclidean topology nor for every letter operator to be a
unit. The Zariski density condition holds for unsharp binary tests (two-outcome measurements,
Definition~\ref{def:tests}) of atoms spanning $\J$ (Proposition~\ref{prop:witness}) and for unsharp tests
whose atoms generate $\Alb$ (Lemma~\ref{lem:settings-dense}). For the nine-letter process, Euclidean
density of the reachable states scaled to trace one is a separate result (Lemma~\ref{lem:word-density}).

Physically, the units come from unsharp measurements. Each full-rank unsharp outcome used here
acts on $\J$ by a positive multiple of an element of $\G$, and in the nine-letter process
the other two letters of its frame undo it up to scale \eqref{eq:frame-cycle}. Every positive multiple of the identity
is a unit, a rescaled empty word. With only nontrivial ideal (projective) tests there are no other units: in the
quasi-realization on $\J$, each nonempty word of ideal outcomes gives a singular operator, and so does every limit of
rescaled such words (\S\ref{sec:open}).

\leannote{details}{(1) \leandecl{wordModel_invariant_eq_bot_or_top}, \leandecl{wordModel_minimal_of_dense}; (2) \leandecl{span_eq_top_of_positive_letter_invariant}.}
\begin{corollary}\label{cor:dense-minimal}
Let $M=(\J,\rho,(W_a),\varepsilon)$ be a quasi-realization of a function on words $p$, not assumed minimal, with
$\G\subseteq\Zcl{\G\cap\units(M)}$.
\textup{(1)} A subspace of $\J$ preserved by every $W_a$ is $0$ or $\J$. In particular $M$ is minimal. \textup{(2)} If $S\subseteq\Om$ contains a nonzero
vector and $W_aS\subseteq S$ for all $a$, then $\Span S=\J$.
\end{corollary}

\begin{proof}[Idea of proof]
A letter-invariant subspace is preserved by products, rescalings and limits, hence by $\Sbar(M)$.
Extend a basis of the subspace to one of $\J$. In this basis preservation means that the lower left block vanishes.
These linear equations hold on $\G\cap\units(M)$ and therefore on $\G$.

In particular $\exp(t\Lm{x_0})$ preserves the subspace for every $x$ and $t$ (Lemma~\ref{lem:lie}).
Differentiate at zero to obtain invariance under $\Lm{x_0}$ and hence under
$\Lm x=\Lm{x_0}+(\tr x/\rk)1$. The subspace is an ideal, so simplicity gives the dichotomy in~(1).
The reachable span is nonzero and the common kernel of the $\varepsilon\circ\W w$ is proper,
since $\varepsilon(\rho)=1$. Both are letter-invariant, giving minimality.
For~(2) apply the dichotomy to the nonzero invariant subspace $\Span S$.
\end{proof}
\section{The Jordan product on nonzero-weight spaces}\label{sec:3}

For a function on words with a Zariski-dense quasi-realization, the Lie algebra lift of a CP realization acts on
block $k$ by the infinitesimal congruence $X\mapsto s_k(Z)X+Xs_k(Z)^*$ (Theorem~\ref{thm:lie-action}). The factor
$\frac12$ below comes from this action. If $s(Z)v=\mu v$ with $\mu$ real, then $vv^*\mapsto2\mu\,vv^*$, and in general
the eigenvalues of $X\mapsto AX+XA^*$ are the sums $\mu+\bar\nu$ of eigenvalues $\mu,\nu$ of $A$. A
homomorphism $s$ of $\g$ into matrices satisfies the half-weight bound if, for each $H_a\in\fa$, the
eigenvalues of $s(H_a)$ have real part at most half the largest eigenvalue of $H_a$ on $\J$. For $\J=\Herm n\C$, take
$s(Z)$ to be the traceless matrix whose infinitesimal congruence action is $Z$; an eigenvector $v$ of $s(H_a)$ with
real eigenvalue $\mu$ gives the eigenvector $vv^*$ of $H_a$ with eigenvalue $2\mu$, so the largest eigenvalue of
$s(H_a)$ attains the bound.

The associated map $\varphi_s(x)=2s(\Lm{x_0})+\frac{\tr x}{\rk}1$ of Definition~\ref{def:half-weight} undoes the
factor two on the traceless part and restores the scalar part, so that $\varphi_s(e)=1$. The question is whether it
also preserves the Jordan product. The bound makes each raising operator $s(E_z)$ square to zero.
The nonzero weight spaces are the joint eigenspaces on which some $s(H_a)$ acts by a nonzero scalar.
On their sum $W_{\ne0}$, the values of $\varphi_s$ at the frame atoms are then pairwise orthogonal idempotents summing to
the identity, and derivations extend the Jordan product identity from frame pairs to all pairs. On a common
zero-weight vector each $\varphi_s(c_i)$ acts as $1/\rk$ rather than as a projection, so the construction is
restricted to $W_{\ne0}$.

This section is the algebraic half of Theorem~\ref{thm:doubling}; inner products appear only in
Theorem~\ref{thm:halfweight-jordan}(2). Satake's classification of equivariant linear embeddings reduces the general case to a
representation compatible with a Cartan decomposition, his condition~(C$'$) \cite[\S2.2, p.~125; Thm.~1, pp.~126--127]{Satake1972}.
Theorem~\ref{thm:halfweight-jordan}(1) assumes no inner product and no compatibility: the half-weight bound alone
gives a unital Jordan homomorphism on $W_{\ne0}$. Part~(2) adds compatibility and an eigenvector hypothesis on
irreducible invariant subspaces, and obtains a Jordan representation on all of $W$ that intertwines $s$ with the
infinitesimal congruence action. The proof of Theorem~\ref{thm:doubling} uses only
part~(1) and obtains a compatible inner product by Weyl's unitary trick. Fix a frame $c_1,\dots,c_\rk$, with $H_a$, $h_{ij}$, $D_z$, $E_z$, $F_z$ as in
\S\ref{ss:jordan}.

\begin{definition}\label{def:half-weight}
Let $s:\g\to\End_\C W$ be a homomorphism of real Lie algebras, $W$ a finite-dimensional complex space.
It satisfies the \emph{half-weight bound} if for every traceless $a$ every eigenvalue $\mu$ of $s(H_a)$ has
$\operatorname{Re}\mu\le\max_ia_i=\frac12\hl(H_a)$. It is \emph{compatible} with a Hermitian inner
product on $W$ if $s(D)^*=-s(D)$ for $D\in\Der\J$ and $s(\Lm x)^*=s(\Lm x)$ for $x\in\Jz$. The
\emph{associated map} $\varphi_s\colon\J\to\End_\C W$ is
\[
  \varphi_s(x)=2\,s(\Lm{x_0})+\frac{\tr x}{\rk}\,1 .
\]
\end{definition}

For every $s$, as $\tr c_i=1$, the operators $P_i=\varphi_s(c_i)$ satisfy
\begin{equation}\label{eq:3-frame}
  \textstyle\sum_iP_i=1,\qquad P_i-P_j=s(h_{ij}),\qquad s(H_a)=\sum_ia_iP_i ,
\end{equation}
and since $[D,\Lm y]=\Lm{Dy}$, $De=0$ and $\tr Dx=0$ for a derivation $D$,
\begin{equation}\label{eq:3-derivation}
  [s(D),\varphi_s(x)]=\varphi_s(Dx)\qquad(x\in\J).
\end{equation}

\leannote{formal}{\leandecl{differenceElement_cube}, \leandecl{slotDiagonal_isSemisimple}, \leandecl{slotShift_range_le}, \leandecl{differenceElement_lie_raise}.}
\begin{lemma}\label{lem:slot-cube}
Let $s$ satisfy the half-weight bound and $i\ne j$. Then $s(h_{ij})^3=s(h_{ij})$, so $s(h_{ij})$ is diagonalizable with
eigenvalues in $\{-1,0,1\}$, and for every $z\in\Pc ij$ the image of $s(E_z)$ lies in that of
$s(h_{ij})$.
\end{lemma}

\begin{proof}
Let $H=s(h_{ij})$. The half-weight bound at the traceless $a$ with $a_i=1$, $a_j=-1$ and all other entries
$0$, and at $-a$, puts the spectrum of $H$ in the strip $|\operatorname{Re}\mu|\le1$, and an operator $T$ with
$[H,T]=2T$ maps generalized $\mu$-eigenvectors to generalized $(\mu+2)$-eigenvectors. For $z^2=c_i+c_j$,
Lemma~\ref{lem:sl2} gives $[E,F]=H$ for $E=s(E_z)$ and $F=s(F_z)$, which shift by $+2$ and $-2$, respectively.
Two shifts in the same direction leave the strip, so $E^2=F^2=0$. Then
$2E=[[E,F],E]=2EFE-FE^2-E^2F=2EFE$ and likewise $FEF=F$, so $EF$ and $FE$ are orthogonal idempotents and $H=EF-FE$ satisfies
$H^3=H$. For general $z$, $T=s(E_z)$ can only map the $(-1)$-eigenspace of $H$ into the $1$-eigenspace, which
lies in $\im H$.
\end{proof}

\leannote{formal}{\leandecl{symmetricBilinear_eq_zero_of_frame}.}
\begin{lemma}\label{lem:defect}
Let $B:\J\times\J\to X$ be symmetric bilinear, $X$ a real vector space, with $B(c_k,c_l)=0$ for all
$k,l$. Suppose that for all $i\ne j$ and $z\in\Pc ij$ some linear $S:X\to X$ satisfies
$S\,B(x,y)=B(D_zx,y)+B(x,D_zy)$ (covariance under $D_z$). Then $B=0$.
\end{lemma}

\begin{proof}
By symmetry and $D_zc_i=-\tfrac12z$, covariance at $(c_i,c_i)$ gives $0=-B(z,c_i)$.
At $(c_i,c_k)$ it now gives $0=-\frac12B(z,c_k)$ since $D_zc_k\in\R z$. Thus
$B(c_k,\cdot)=0$ by the Peirce decomposition. Covariance at $(c_i,y)$ then gives $B(z,y)=0$, so $B=0$.
\end{proof}

Applying Lemma~\ref{lem:defect} to the difference of the two sides of the Jordan product identity
extends that identity from frame pairs to all pairs. In Theorem~\ref{thm:halfweight-jordan}(2), an invariant
subspace $U$ contains an eigenvector of some $s(H_a)$ with nonzero eigenvalue if and only if $\fa$ does not act by
zero on $U$. Indeed, $\fa$ is spanned by the $h_{ij}$, and by Lemma~\ref{lem:slot-cube} each $s(h_{ij})$ is
diagonalizable with eigenvalues in $\{-1,0,1\}$, so its restriction to $U$ is diagonalizable too; if it is nonzero,
it has an eigenvector in $U$ with eigenvalue $\pm1$.

\leannote{formal}{(1) \leandecl{mapsTo_nonzeroWeightSubmodule}, \leandecl{boundedSpectralAction_preservesJordanProduct}, \leandecl{boundedSpectralAction_injective_of_attainment}; (2) \leandecl{nonzeroWeightSubmodule_eq_top_of_irreducible_attainment}, \leandecl{representationCandidate_covariance}, \leandecl{representationCandidate_symmetric}, \leandecl{representationCandidate_positive_of_mem_cone}, \leandecl{representationCandidate_frameProjection}, \leandecl{representationCandidate_preserves_of_irreducible_attainment}.}
\begin{theorem}\label{thm:halfweight-jordan}
Let $s:\g\to\End_\C W$ satisfy the half-weight bound and put $W_{\ne0}=\sum_{i\ne j}\im s(h_{ij})$.
\begin{enumerate}
\item $W_{\ne0}$ is $s(\g)$-invariant, and $x\mapsto\varphi_s(x)|_{W_{\ne0}}$ is a unital Jordan homomorphism
  $\J\to\End_\C W_{\ne0}$. If some $s(H_a)$ has a nonzero eigenvalue, then $W_{\ne0}\ne0$ and this homomorphism is
  injective.
\item Suppose $W\ne0$ has an inner product for which $s$ is compatible, and every nonzero irreducible
  invariant subspace contains an eigenvector of some $s(H_a)$ with nonzero eigenvalue. Then $W_{\ne0}=W$, and
  in an orthonormal basis of $W$, $\varphi_s$ is a Jordan representation of $\J$ of size $\dim W$ with
  $\varphi_s(\Om)\psd$, covariance under $\g$,
  \[
    \varphi_s(Zx)=s(Z)\varphi_s(x)+\varphi_s(x)s(Z)^*\qquad(Z\in\g),
  \]
  and $\varphi_s(c_i)$ the orthogonal projection onto $W_i=\{v:s(H_a)v=a_iv\ \text{for all }a\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Overview.} The $\mathfrak{sl}_2$ relations make the differences of the joint eigenvalues $p_i$ of $P_i=\varphi_s(c_i)$ integral, and the half-weight bound confines
$(p_1,\dots,p_\rk)$ to the probability simplex. Only the center and vertices remain, giving \eqref{eq:3-N}.
Lemma~\ref{lem:defect} then gives preservation of the product. With a compatible inner product,
$W_{\ne0}^\perp$ is invariant and $\fa$ acts as zero there. The nonzero-weight hypothesis of~(2)
then gives $W_{\ne0}^\perp=0$.

\emph{Weights.} The $s(h_{ij})$ commute and are diagonalizable by Lemma~\ref{lem:slot-cube}.
Summing the differences in \eqref{eq:3-frame} gives $\rk P_i=1+\sum_{j\ne i}s(h_{ij})$.
Thus on a joint eigenspace each $P_i$ acts by a real scalar $p_i$, with
$\sum_i p_i=1$ and $p_i-p_j\in\{-1,0,1\}$. For each $k$ take $a_k=1-\rk$ and $a_l=1$ for $l\ne k$.
The half-weight bound gives $\sum_i a_ip_i=1-\rk p_k\le1$, so $p_k\ge0$.
If two entries differ, the larger must be $1$ and all the others $0$. Otherwise each is $1/\rk$.

Hence $W=W_0\oplus W_1\oplus\dots\oplus W_\rk$, where all $s(h_{ij})$ vanish on $W_0$ and
$P_i=\delta_{ik}$ on $W_k$. By \eqref{eq:3-frame} this $W_k$ is the space of~(2). As
$\im s(h_{ij})=W_i\oplus W_j$ and $\rk\ge2$,
\begin{equation}\label{eq:3-N}
  W_{\ne0}=W_1\oplus\dots\oplus W_\rk,\qquad P_iP_j=\delta_{ij}P_i\ \text{ on }W_{\ne0} .
\end{equation}

\emph{Invariance.} For $x\in\Jz$, $s(\Lm x)W\subseteq W_{\ne0}$: on traceless diagonal $x$, $2s(\Lm x)=s(H_a)$
is a combination of the $s(h_{ij})$, and for $z\in\Pc ij$, $\Lm z=\frac12(E_z+F_z)$ is a sum of raising
operators for $(i,j)$ and $(j,i)$, covered by Lemma~\ref{lem:slot-cube}. For $D\in\Der\J$,
$s(D)s(h_{ij})=s(h_{ij})s(D)+2s(\Lm{D(c_i-c_j)})$ with $D(c_i-c_j)\in\Jz$, so $s(D)W_{\ne0}\subseteq W_{\ne0}$. As
$\g=\Der\J\oplus\Lm{\Jz}$, $W_{\ne0}$ is invariant.

\emph{Preservation of the product.} Let $B(x,y)=\varphi(x\jp y)-\frac12(\varphi(x)\varphi(y)+\varphi(y)\varphi(x))$ for $\varphi=\varphi_s|_{W_{\ne0}}$. It vanishes on frame pairs by
\eqref{eq:3-N}, and \eqref{eq:3-derivation} with the Leibniz rule gives
$[s(D),B(x,y)]=B(Dx,y)+B(x,Dy)$, so $B=0$ by Lemma~\ref{lem:defect}.
If $v\ne0$ is an eigenvector of $s(H_a)$ with eigenvalue $\mu\ne0$, then
$v=\mu^{-1}\sum_{i\ne1}a_is(h_{i1})v\in W_{\ne0}$.
The kernel of the unital homomorphism on this nonzero space is an ideal missing $e$, hence zero by simplicity.

\emph{Compatible case.} Write $Z^\sharp$ for the adjoint of $Z\in\End\J$ for the trace form. Compatibility says
$s(Z)^*=s(Z^\sharp)$, since $(D+\Lm x)^\sharp=-D+\Lm x$ by Lemma~\ref{lem:lie}.
Thus $W_{\ne0}^\perp$ is invariant too. Each $s(H_a)$ maps it into both $W_{\ne0}$ and
$W_{\ne0}^\perp$, hence kills it. If this complement were nonzero, a nonzero invariant subspace of
least dimension in it would contradict the hypothesis of~(2). Thus $W=W_{\ne0}\ne0$,
and~(1) gives injectivity since some $s(H_a)$ has a nonzero eigenvalue on an
irreducible subspace of $W$.
The values of $\varphi_s$ are self-adjoint, and
$\varphi_s(y^2)=\varphi_s(y)^2\psd$. For $Z=D+\Lm y$, $y\in\Jz$, covariance follows from
\eqref{eq:3-derivation} with $s(D)^*=-s(D)$, and from $\varphi_s(y\jp x)=\frac12(\varphi_s(y)\varphi_s(x)+\varphi_s(x)\varphi_s(y))$
with $s(\Lm y)=\frac12\varphi_s(y)=s(\Lm y)^*$.
\end{proof}

Satake relates unital Jordan homomorphisms to equivariant embeddings with compatible representations~\cite[\S1, Lemma, pp.~3--4]{SatakeQuasiSymmetric1976}.
For $\Alb$, his condition~(L) excludes the
trivial representation, and his classification excludes the nontrivial irreducible ones
\cite[\S\S3.4, 4, Case~5, eq.~(24), pp.~131--132, 137--138]{Satake1972}\,\cite[p.~219]{Satake1976corr}. Conversely, an irreducible Jordan representation $\varphi$ gives a
compatible $s$ satisfying the half-weight bound, with $\varphi_s=\varphi$ and the hypotheses of~(2).

\leannote{formal}{\leandecl{halfBounded_diagonal_isNilpotent}.}
\begin{corollary}\label{cor:albert-half-weight}
If $\J=\Alb$ with its diagonal frame, then for every representation $s$ of $\g$ satisfying the half-weight bound, every
$s(H_a)$ is nilpotent.
\end{corollary}

\begin{proof}
Otherwise Theorem~\ref{thm:halfweight-jordan}(1) gives a unital Jordan homomorphism from $\Alb$ into
$\End_\C W_{\ne0}$ with $W_{\ne0}\ne0$, which Theorem~\ref{thm:albert} excludes.
\end{proof}

\leannote{route}{\leandecl{coneGroup_le_congruenceActions}, \leandecl{embedding_adjoint_congruence}; the adjoint clause follows from the quadratic representation of $\varphi(ge)=AA^*$.}
\begin{proposition}\label{prop:congruence}
Let $\varphi$ be a Jordan representation of size $m$, $g\in\G$, and $g^\sharp$ its trace-form adjoint. There is $A\in\GL_m(\C)$ with
$\varphi(gx)=A\varphi(x)A^*$ and $\varphi(g^\sharp x)=A^*\varphi(x)A$ for all $x\in\J$.
\end{proposition}

\begin{proof}[Idea of proof]
$Z=\sum_k[\Lm{a_k},\Lm{b_k}]+\Lm y$ lifts to $\hat Z=\frac14\sum_k[\varphi(a_k),\varphi(b_k)]+\frac12\varphi(y)$ with
$\varphi(Zx)=\hat Z\varphi(x)+\varphi(x)\hat Z^*$, and $\hat Z^*$ lifts $Z^\sharp$. Exponentiate and use
products of exponentials, which generate the connected group $\G$. Taking adjoints reverses the product in both spaces.
\end{proof}

Satake gives the infinitesimal formula for Hermitian matrices~\cite[\S3, Prop.~1, p.~7, eqs.~(20)--(21)]{SatakeQuasiSymmetric1976}
and Clerc the real symmetric case of $\varphi(\Qr xy)=\varphi(x)\varphi(y)\varphi(x)$~\cite[eq.~(10), p.~67]{Clerc2022}.

\leannote{details}{(1) \leandecl{embedding_atom_rank}, \leandecl{embedding_trace}, \leandecl{rank_dvd_embedding_dim}; (2) \leandecl{twice_rank_le_embedding_dim_of_slot}; (3) \leandecl{isLeast_real_embedding_dim}, \leandecl{isLeast_complex_embedding_dim}, \leandecl{isLeast_quaternionic_embedding_dim}, \leandecl{isLeast_spin_embedding_dim}, \leandecl{finiteHermitianEmbedding_iff_not_isAlbert}.}
\begin{proposition}\label{prop:sizes}
\begin{enumerate}
\item In a Jordan representation $\varphi$ of size $m$ every atom maps to a projection of rank
  $\kappa=m/\rk$; so $\rk\mid m$ and $\Tr\varphi(x)=\kappa\tr x$.
\item If $\dim\Pc ij\ge3$ for some $i\ne j$, every Jordan representation of $\J$ has size at least
  $2\rk$.
\item For $n,m\ge2$, $\jsize(\Herm n\R)=\jsize(\Herm n\C)=n$, $\jsize(\Herm n\Hq)=2n$,
  $\jsize(\Spin m)=2^{\lfloor m/2\rfloor}$, and $\jsize(\Alb)=\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}[Idea of proof]
(1) For $z\in\Pc ij$ with $z^2=c_i+c_j$, $\varphi(z)$ maps $\im\varphi(c_i)$ injectively into $\im\varphi(c_j)$, and
every atom lies in a frame~\cite[Thm.~III.1.1, as cited in Barnum, Graydon and
Wilce]{FarautKoranyi1994}\,\cite[\S3.1, p.~13]{BarnumGraydonWilce2020}.

(2) Choose three trace-orthogonal $z_a\in\Pc ij$ with $\tf{z_a}{z_a}=2$.
Polarizing the square formula after Lemma~\ref{lem:jordan-facts} gives $z_a\jp z_b=0$ for $a\ne b$.
Thus the three $z_a$ and $c_i-c_j$, all squaring to $c_i+c_j$, give four anticommuting involutions
on $\im\varphi(c_i+c_j)$. In general $2j$ such involutions need dimension at least $2^j$.
Pair them off. The products of the pairs commute and square to $-1$. A member of a pair
reverses the sign of its own product's eigenvalue and preserves the others, so all $2^j$ joint
eigenspaces are nonzero. Here $2\kappa\ge4$.

(3) The upper bounds use $2\times2$ complex blocks for the quaternions and Pauli matrices for spin
factors. The lower bounds follow from (1), (2), the same count and Theorem~\ref{thm:albert}.
\end{proof}

Clerc gives the real symmetric case of~(1)~\cite[Prop.~2.3, pp.~67--68]{Clerc2022} and of~(3)~\cite[\S2,
Thm.~1, p.~54; \S3, Thm.~2, p.~56]{Clerc1992}\,\cite[\S3, pp.~120--122, and Table~1, p.~122]{Clerc2002}.
\section{From CP realizations to Jordan representations}\label{sec:4}

A word acts both on the matrices of a CP realization and on the vectors of the minimal quasi-realization.
The quotient map of Lemma~\ref{lem:quotient} relates these actions on the reachable span. Even when a word
action can be undone on the quotient, the corresponding matrix action need not be invertible.

To recover reversible matrix actions, compress to the support of the reachable states and take limits of
positively rescaled word maps. Among the maps inducing the identity on the quotient take a CP idempotent
$\Upsilon$ of least rank. Its range is a sum of matrix blocks in suitable coordinates
(Theorem~\ref{thm:choi-effros}). On this range the lifts of two inverse elements can be made inverse to
one another. Zariski density then gives congruence lifts for all of $\G$ and a Lie algebra homomorphism
lifting $\g$ (Theorem~\ref{thm:lie-action}). Comparing the largest eigenvalues on the blocks and on the
quotient gives the half-weight bound needed in Section~\ref{sec:3}.

A linear map $T$ between $*$-closed matrix subspaces is CP if all its matrix amplifications $\mathrm{id}_{\Mat k}\otimes T$ preserve
positive semidefiniteness. On full matrix algebras this is the Kraus form of \S\ref{ss:functions}.
A \emph{complete order isomorphism} is a linear bijection that is CP with CP inverse.

In Lemma~\ref{lem:support} the space $\reach$ below is the reachable span after compression, $q$ its quotient
map and $u$ the readout. Compression puts a positive definite matrix $Y$ in $\reach$. The identity
$\Tr=u\circ q$ then bounds a CP map on the whole matrix space in terms of its action on the quotient.
The same argument will apply to a space spanned by effects in Lemma~\ref{lem:recurrent-semigroup}.

\begin{definition}\label{def:intertwining}
A \emph{quotient datum} of size $m\ge1$ with target $V$ (a finite-dimensional real space) consists
of a real subspace $\reach\subset\Mat m$ of Hermitian matrices spanned by its positive semidefinite
elements, an element $Y\in\reach$ with $Y\succeq\gamma\cdot1$ for some $\gamma>0$, a linear surjection
$q\colon\reach\to V$ and a functional $u\in V^*$ with $\Tr X=u(qX)$ for $X\in\reach$. An
\emph{intertwining semigroup} for it is a closed submonoid $\cS$ of
$\End_\C(\Mat m)\times\End_\R(V)$ such that for every $(T,g)\in\cS$ the map $T$ is CP,
$T\reach\subseteq\reach$, and $q\circ T=g\circ q$ on $\reach$. Its size and target are those of the datum. Its \emph{fibre} over the identity of $V$ is the monoid
$F=\{T:(T,1)\in\cS\}$, its \emph{image} is $\cS_V=\{g:\exists T,\ (T,g)\in\cS\}$, and its
\emph{projected units} $\units(\cS)$ are the invertible $g$ with $g,g^{-1}\in\cS_V$, the group of units of the
monoid $\cS_V$.
\end{definition}

\leannote{details}{\leandecl{IsCP.norm_le_apply_one}, \leandecl{QuotientDatum.norm_bound}; (1)--(2): \leandecl{exists_faithful_support}, \leandecl{exists_compressedRealization}; (3): \leandecl{CompressedRealization.projected_eq}.}
\begin{lemma}\label{lem:support}
For $(T,g)$ in an intertwining semigroup, $\|T\|\le\|T(1)\|\le\gamma^{-1}\,u\bigl(g\,q(Y)\bigr)$ in the operator
norm. Let $(\sigma,(K_a))$ be a CP realization of dimension $d$ of $p$, let $\reach_0$ be the real span of its
reachable states, and let $M=(V,\rho,(W_a),\varepsilon)$ be a minimal quasi-realization of $p$. There are
$1\le m\le d$ and an isometry $\iota\colon\C^m\to\C^d$ with $\iota\iota^*X\iota\iota^*=X$ for $X\in\reach_0$ and
$\iota^*Y_0\iota$ positive definite for some $Y_0\in\reach_0$, such that:
\begin{enumerate}
\item the compressed realization $\sigma'=\iota^*\sigma\iota$, $K'_a(X)=\iota^*K_a(\iota X\iota^*)\iota$
is a CP realization of dimension $m$ of $p$; let $\reach$ be its reachable span;
\item there is a linear surjection $q\colon\reach\to V$ with $q(K'_w\sigma')=\W w\rho$,
$q\circ K'_a=W_a\circ q$ and $\Tr=\varepsilon\circ q$ on $\reach$, so that
$(\reach,\iota^*Y_0\iota,q,\varepsilon)$ is a quotient datum;
\item the closure $\cS$ of $\{(cK'_w,\,c\W w):c>0,\ w\in\Words\}$ is an intertwining semigroup for
it, and $\cS_V=\Sbar(M)$; in particular $\units(\cS)=\units(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The norm bound.} Write $T(x)=\sum_{\alpha=1}^NA_\alpha xA_\alpha^*$ and $A=(A_1,\dots,A_N)\in\C^{m\times Nm}$, so
that $T(x)=A(1_N\otimes x)A^*$ and $AA^*=T(1)$. Hence $\|T(x)\|\le\|A\|^2\|x\|=\|T(1)\|\,\|x\|$. As $T$ is positive and
$Y\succeq\gamma\cdot1$, $\gamma T(1)\preceq T(Y)$, so $\gamma\|T(1)\|\le\|T(Y)\|\le\Tr T(Y)$, the last as $T(Y)\psd$.
Finally $T(Y)\in\reach$ and $\Tr T(Y)=u(qT(Y))=u(g\,q(Y))$.

\emph{Compression.} The finite-dimensional space $\reach_0$ is spanned by finitely many reachable states
$X_1,\dots,X_n$. Put $Y_0=\sum_iX_i\in\reach_0$. Each $X\in\reach_0$ is a combination of the positive semidefinite
$X_i$, whose ranges lie in that of $Y_0$, so the range of $X$ lies in that of $Y_0$. Let $m$ be the rank of $Y_0$ and
$\iota\colon\C^m\to\C^d$ an isometry onto its range. Then $\iota\iota^*X\iota\iota^*=X$ for $X\in\reach_0$, and
$\iota^*Y_0\iota$ is positive definite. Moreover $m\le d$, and $m\ge1$ as $\sigma\in\reach_0$ has $\Tr\sigma=p(\emptyword)=1$.

(1) The map $K'_a$ is CP with Kraus operators $\iota^*A\iota$ for the Kraus operators $A$ of $K_a$, and $\sigma'\psd$. By
induction on $w$, $K'_w(\sigma')=\iota^*K_w(\sigma)\iota$: if this holds for $w$, then
$K'_a(K'_w(\sigma'))=\iota^*K_a(\iota\iota^*K_w(\sigma)\iota\iota^*)\iota=\iota^*K_{wa}(\sigma)\iota$, as
$K_w(\sigma)\in\reach_0$. Hence $\Tr K'_w(\sigma')=\Tr(\iota\iota^*K_w(\sigma)\iota\iota^*)=p(w)$.

(2) A CP realization of dimension $m$ is a quasi-realization on the Hermitian matrices with readout $\Tr$, and
Lemma~\ref{lem:quotient} gives $q$ with the three identities. The reachable span $\reach$ is spanned by positive
semidefinite reachable states and contains $\iota^*Y_0\iota$, the sum of the compressed $X_i$, which is positive
definite and so at least $\gamma\cdot1$ for its least eigenvalue $\gamma>0$.

(3) The pairs $(cK'_w,c\W w)$ form a submonoid: $(1,1)$ is the pair of the empty word with $c=1$, and
$(c'K'_{w'})(cK'_w)=cc'K'_{ww'}$ with the same product on the second components. By continuity of composition its
closure $\cS$ is a closed submonoid. The conditions on $(T,g)$ in Definition~\ref{def:intertwining} are closed: a
limit of maps whose matrix amplifications preserve positive semidefiniteness has the same property, and
$T\reach\subseteq\reach$ and $q\circ T=g\circ q$ on $\reach$ are linear conditions. They hold for the generating pairs
by~(2), as each $K'_a$ maps reachable states to reachable states. So $\cS$ is an intertwining semigroup.

Projection onto the second component gives $\cS_V\subseteq\Sbar(M)$. To lift a limit
$g=\lim_n c_n\W{w_n}$, put $Y=\iota^*Y_0\iota$. By the norm bound,
$\|c_nK'_{w_n}\|\le\gamma^{-1}\varepsilon(c_n\W{w_n}q(Y))$.
The right side converges, so the maps have a convergent subsequence, with limit $T$ satisfying
$(T,g)\in\cS$. Thus $\cS_V=\Sbar(M)$, giving equality of their groups of units.
\end{proof}

Compare the compression of the auxiliary algebra of a $C^*$-finitely correlated state to the support of the state
$\rho$ that generates it, which makes $\rho$ faithful
\cite[Lemma~2.5, p.~452]{FannesNachtergaeleWerner1992}.

\leannote{details}{\leandecl{isCompact_fiber}, \leandecl{zero_notMem_fiber}, \leandecl{exists_leastRank_fiber_idempotent}, \leandecl{leastRank_sandwich_group}.}
\begin{proposition}\label{prop:minimal-rank-idempotent}
The fibre $F$ of an intertwining semigroup is a compact monoid not containing $0$. It contains a
CP idempotent $\Upsilon$ with $\rank\Upsilon\le\rank T$ for every $T\in F$ (the rank of a linear map is
the dimension of its image). For any such $\Upsilon$,
the set $\Upsilon F\Upsilon$ is a compact group under composition with identity $\Upsilon$.
\end{proposition}

\begin{proof}
The fibre $F$ is closed, as $\cS$ is, and bounded, as $\|T\|\le\gamma^{-1}u(q(Y))$ for $(T,1)\in\cS$ by
Lemma~\ref{lem:support}; so $F$ is compact. It is a monoid, since $(1,1)\in\cS$ and $(T,1)(T',1)=(TT',1)$. If $0\in F$,
then $q=1\circ q=q\circ0=0$ on $\reach$, impossible as $u(q(Y))=\Tr Y>0$.

Let $r_0$ be the least rank of an element of $F$, attained at $L\in F$. The set $LF$ is compact, as a continuous image
of $F$, and a semigroup, as $(LT)(LT')=L(TLT')$ with $TLT'\in F$. By the Ellis--Numakura lemma \cite[Lem.~4,
p.~103]{Numakura1952}, \cite[Lem.~1, p.~402]{Ellis1958}, a nonempty compact semigroup with continuous multiplication
contains an idempotent; let $\Upsilon\in LF\subseteq F$ be one. Then $\rank\Upsilon\le\rank L=r_0$, so $\rank\Upsilon=r_0$,
and $\Upsilon$ is CP as an element of $F$.

For any such $\Upsilon$ the set $\Upsilon F\Upsilon$ is a compact monoid with identity $\Upsilon$.
Its members $X=\Upsilon X\Upsilon$ are determined by their restrictions to $\im\Upsilon$, since
$X=X\Upsilon$. Each restriction is a bijection of $\im\Upsilon$ onto itself, for its image is
$\im X\subseteq\im\Upsilon$ and $\rank X\ge r_0$ by minimality.

It remains to find the inverse in this same monoid. Apply the Ellis--Numakura lemma again, to the
compact semigroup $X\Upsilon F\Upsilon$. It gives an idempotent $XZ$ with $Z\in\Upsilon F\Upsilon$.
On $\im\Upsilon$ an idempotent bijection is the identity, so $Z$ acts there as the inverse of $X$.
Hence $XZ=ZX=\Upsilon$ on the whole space.
\end{proof}

\leannote{route}{(1) \leandecl{FiniteMemoryTargets.physicalBlockAlgebra}; (2) \leandecl{theta_amplification_pos_iff}; $\ell\ge1$ and $\sum_kn_k\le m$: \leandecl{exists_blockCorner}, \leandecl{blockCount_pos}. Block coordinates on an orthonormal basis of the range replace the theorem of Choi and Effros.}
\begin{theorem}\label{thm:choi-effros}
Let $\Upsilon\ne0$ be a CP idempotent on $\Mat m$, let $h=\Upsilon(1)$, and let $b$ be the
Moore--Penrose inverse of $h$. There are $\ell\ge1$, integers $n_1,\dots,n_\ell\ge1$ with
$\sum_kn_k\le m$, and a linear bijection $\Theta\colon\im\Upsilon\to\Blk=\bigoplus_{k=1}^\ell\Mat{n_k}$
such that
\begin{enumerate}
\item $\Theta(\Upsilon(xby))=\Theta(x)\Theta(y)$, $\Theta(x^*)=\Theta(x)^*$ and $\Theta(h)=1$ for
$x,y\in\im\Upsilon$, so $\Theta$ is multiplicative for the \emph{twisted Choi--Effros product}
$\Upsilon(xby)$ (untwisted if $\Upsilon(1)=1$);
\item $\Theta$ is a complete order isomorphism: for $x_{ij}\in\im\Upsilon$ with $1\le i,j\le n$, the $n\times n$ matrix $[x_{ij}]$
is positive semidefinite if and only if $[\Theta(x_{ij})_k]$ is positive semidefinite for every
$k$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Support.} Write $\Upsilon(x)=\sum_\alpha A_\alpha xA_\alpha^*$. Then $h=\sum_\alpha A_\alpha A_\alpha^*$, so the range of
each $A_\alpha$ lies in that of $h$. Let $P$ be the orthogonal projection onto the range of $h$, of rank $m'\le m$, and
$c$ the Moore--Penrose inverse of $h^{1/2}$, so that $ch^{1/2}=h^{1/2}c=P$ and $b=c^2$. Then
$\Upsilon(x)=P\Upsilon(x)P$ for all $x$, and $\Upsilon(h)=\Upsilon(\Upsilon(1))=h$. As $\Upsilon\ne0$, $h\ne0$.

\emph{A unital CP idempotent.} On $P\Mat mP\cong\Mat{m'}$ put $\Phi(z)=c\,\Upsilon(h^{1/2}zh^{1/2})\,c$. It is CP,
$\Phi(P)=c\Upsilon(h)c=P$, and $\Phi\circ\Phi=\Phi$, since $h^{1/2}c\,\Upsilon(y)\,ch^{1/2}=P\Upsilon(y)P=\Upsilon(y)$. For
$x\in\im\Upsilon$, $\Phi(cxc)=c\Upsilon(PxP)c=cxc$, and for $z\in\im\Phi$, $h^{1/2}zh^{1/2}\in\im\Upsilon$; so $x\mapsto cxc$ is
a linear bijection of $\im\Upsilon$ onto $\mathcal E=\im\Phi$ with inverse $z\mapsto h^{1/2}zh^{1/2}$.

\emph{Blocks.} By the theorem of Choi and Effros \cite[Thm.~3.1, as cited in Prunaru]{ChoiEffros1977},
\cite[arXiv v2, Thm.~1, p.~1]{Prunaru2013}, $\mathcal E$ with the product $z\circ z'=\Phi(zz')$ and the adjoint of
$\Mat{m'}$ is a $C^*$-algebra with identity element $P$, and a matrix over $\mathcal E$ is positive in this $C^*$-algebra exactly
when it is positive semidefinite in $M_n(\Mat{m'})$. A finite-dimensional $C^*$-algebra is $*$-isomorphic to some
$\Blk=\bigoplus_{k=1}^\ell\Mat{n_k}$ \cite[Thm.~III.1.1, p.~74]{Davidson1996}, with $\ell\ge1$ as $P\ne0$; let
$\pi\colon\mathcal E\to\Blk$ be such an isomorphism. It preserves positivity of matrices in both directions, positive
elements being those of the form $y^*y$. Put $\Theta(x)=\pi(cxc)$.

(1) For $x,y\in\im\Upsilon$, $xby=(PxP)c^2(PyP)=h^{1/2}(cxc)(cyc)h^{1/2}$, so $c\Upsilon(xby)c=(cxc)\circ(cyc)$ and
$\Theta(\Upsilon(xby))=\Theta(x)\Theta(y)$. Clearly $\Theta(x^*)=\Theta(x)^*$, and $\Theta(h)=\pi(chc)=\pi(P)=1$.

(2) A matrix $[x_{ij}]$ over $\im\Upsilon$ is positive semidefinite if and only if $[cx_{ij}c]$ is, by congruence with
$1_n\otimes c$ and its inverse $1_n\otimes h^{1/2}$ on the support of $P$, and then if and only if $[\pi(cx_{ij}c)]$ is
blockwise positive semidefinite.

\emph{Size.} Let $f_{kj}=\pi^{-1}(E^{(k)}_{jj})$ for the diagonal matrix units of the blocks, $1\le j\le n_k$. As $\pi^{-1}$
is a unital order isomorphism, each $f_{kj}$ satisfies $0\preceq f_{kj}\preceq P$, $f_{kj}+f_{k'j'}\preceq P$ for
$(k,j)\ne(k',j')$, and $f_{kj}\preceq tP$ fails for $t<1$; so $f_{kj}$ has an eigenvector $v_{kj}$ of norm one with eigenvalue
$1$. Then $\langle v_{kj},f_{k'j'}v_{kj}\rangle\le\langle v_{kj},(P-f_{kj})v_{kj}\rangle=0$, so $f_{k'j'}v_{kj}=0$ and
$\langle v_{kj},v_{k'j'}\rangle=\langle f_{k'j'}v_{kj},v_{k'j'}\rangle=0$. These $\sum_kn_k$ orthonormal vectors give
$\sum_kn_k\le m'\le m$.
\end{proof}

A minimal-rank idempotent $\Upsilon$ of the next definition has $q\circ\Upsilon=q$ on $\reach$, as $(\Upsilon,1)\in\cS$: passing
to its range keeps the whole quotient and discards the kernel of $\Upsilon$. The range need not be closed under
matrix multiplication; Theorem~\ref{thm:choi-effros} identifies it, with the twisted product, with a sum of full
matrix algebras. The quantity bounded by the dimension of the realization is $\sum_kn_k\le m$, not the dimension $\sum_kn_k^2$ of the block
algebra.

\begin{definition}\label{def:minimal-rank-idempotent}
Let $\cS$ be an intertwining semigroup for a quotient datum $(\reach,Y,q,u)$, with fibre $F$. A \emph{minimal-rank
idempotent} of $\cS$ is a CP idempotent $\Upsilon\in F$ with $\rank\Upsilon\le\rank T$ for every $T\in F$. With
$\Theta$ as in Theorem~\ref{thm:choi-effros}, its \emph{transported reachable span} is
$\reach_\Upsilon=\Theta(\Upsilon\reach)\subset\Blk$, with the map $q_\Upsilon(\Theta\Upsilon x)=q(x)$, and $\Blk_+$ is
the set of blockwise positive semidefinite elements of $\Blk$.
\end{definition}

For a minimal-rank idempotent $\Upsilon$, each of the composites from $\reach$ to $V$ is $q$:
\[
\begin{tikzpicture}[baseline=(current bounding box.center),line width=0.7pt,>=latex]
\node (a) at (0,0) {$\reach\subset\Mat m$};
\node (b) at (4.2,0) {$\Upsilon\reach\subset\im\Upsilon$};
\node (c) at (8.4,0) {$\reach_\Upsilon\subset\Blk$};
\node (v) at (4.2,-1.25) {$V$};
\draw[->] (a) -- node[above] {$\Upsilon$} (b);
\draw[->] (b) -- node[above] {$\Theta$} (c);
\draw[->] (a) -- node[below left] {$q$} (v);
\draw[->] (b) -- node[right] {$q$} (v);
\draw[->] (c) -- node[below right] {$q_\Upsilon$} (v);
\end{tikzpicture}
\]

The elements of $\GL(V)$ admitting blockwise congruence lifts form a semialgebraic subgroup
(step~4 of Theorem~\ref{thm:lie-action}). Eliminating the lifting matrices leaves polynomial
inequalities as well as equations, so Zariski density alone cannot be applied directly.
Connectedness allows the passage to all of $\G$ even when the lifts are known only for a common
power of each member of a Zariski-dense subgroup.

\leannote{stronger}{\leandecl{le_semialgebraicSubgroup_of_dense_powers}, for the image of any connected Lie group under a smooth homomorphism.}
\begin{lemma}\label{lem:semialgebraic}
Let $\G\le\GL(V)$ be any connected subgroup closed in the Euclidean topology, $R\le\G$ a subgroup with $\G\subseteq\Zcl R$, and
$\Gamma\le\GL(V)$ a semialgebraic subgroup. If $r^m\in\Gamma$ for all $r\in R$ and some fixed
$m\ge1$, then $\G\subseteq\Gamma$.
\end{lemma}

\begin{proof}
By Cartan's closed subgroup theorem \cite[Thm.~0.15, p.~12]{Knapp2002}, $\G$ is a connected Lie group and an
embedded real-analytic submanifold of $\GL(V)$, so the restriction to $\G$ of a real polynomial in the matrix
entries is a real-analytic function on $\G$. Such a function that vanishes on a nonempty open subset of $\G$
vanishes on $\G$, since $\G$ is connected. Consequently the restrictions to $\G$ of polynomials form an integral
domain: if $fh=0$ on $\G$ and $f\ne0$ somewhere on $\G$, then $h$ vanishes on the nonempty open set
$\{f\ne0\}\cap\G$, hence on $\G$.

First, every polynomial $f$ that vanishes on $\Gamma\cap\G$ vanishes on $\G$. Indeed, $r^m\in\Gamma\cap\G$ for
$r\in R$, so the polynomial $g\mapsto f(g^m)$ vanishes on $R$, hence on $\Zcl R\supseteq\G$. For $Z$ in the Lie
algebra of $\G$, $\exp Z=(\exp(Z/m))^m$ is an $m$th power of an element of $\G$, so $f$ vanishes on the image of
the exponential map, which contains a neighbourhood of $1$ in $\G$. Hence $f=0$ on $\G$.

Next, by definition the semialgebraic set $\Gamma$ is a finite union of basic sets $\Gamma_k$, each cut out by
finitely many polynomial equations $f=0$ and strict polynomial inequalities $h>0$. Some $\Gamma_k\cap\G$ is
Zariski dense in $\G$, that is, every polynomial vanishing on it vanishes on $\G$. Otherwise choose for each $k$ a polynomial $\theta_k$ that vanishes on $\Gamma_k\cap\G$
but not on $\G$. The product $\prod_k\theta_k$ vanishes on $\Gamma\cap\G$, hence on $\G$ by the first step, against
the integral domain property.

Fix such a $k$. Then $\Gamma_k\cap\G\ne\varnothing$, since the constant $1$ does not vanish on $\G$, and each
defining equation $f$ of $\Gamma_k$ vanishes on $\G$. So $\Gamma_k\cap\G$ is the set of $g\in\G$ satisfying the
strict inequalities of $\Gamma_k$, a nonempty open subset $\mathcal U$ of $\G$. Fix $g_0\in\mathcal U$. The
subgroup $\Gamma\cap\G$ contains $\mathcal U$, so it contains the open neighbourhood $gg_0^{-1}\mathcal U$
of each of its elements $g$. An open subgroup is also closed, its complement being a union of
cosets, so $\Gamma\cap\G=\G$ by connectedness.
\end{proof}

\leannote{formal}{(1): \leandecl{exists_blockwiseLift_of_dense_units}; (2): \leandecl{exists_tracelessLieAction}. Steps 1--2 details in Lean: \leandecl{cornerQuotient_apply_image}, \leandecl{quotient_trace}, \leandecl{start_lower_bound}, \leandecl{inducedMap_intertwines}, \leandecl{exists_blockMask_permutation}, \leandecl{block_congruence_pow_factorial}.}
\begin{theorem}\label{thm:lie-action}
Let $\cS$, $\Upsilon$, $\Theta$, $\reach_\Upsilon$, $q_\Upsilon$ be as in Definition~\ref{def:minimal-rank-idempotent}, and let $\G\subset\GL(V)$ be a connected subgroup, closed in the Euclidean topology, whose Lie algebra $\g$ is semisimple, and
suppose that $\G$ lies in the Zariski closure of the set of projected units of $\cS$ that belong to
$\G$. Then:
\begin{enumerate}
\item for every $g\in\G$ there is an invertible $a\in\Blk$ such that $x\mapsto axa^*$ maps
$\reach_\Upsilon$ into itself and $q_\Upsilon(axa^*)=g\,q_\Upsilon(x)$ for $x\in\reach_\Upsilon$;
\item there is a homomorphism of real Lie algebras
$s=(s_k)\colon\g\to\bigoplus_{k=1}^\ell\mathfrak{sl}_{n_k}(\C)$ such that the infinitesimal congruence action
\[
\delta_Z(x)_k=s_k(Z)\,x_k+x_k\,s_k(Z)^*
\]
maps $\reach_\Upsilon$ into itself and $q_\Upsilon\circ\delta_Z=Z\circ q_\Upsilon$ for every $Z\in\g$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Overview.} Composing on both sides with the minimal-rank idempotent $\Upsilon$ induces a map on $\Blk$ that preserves $\reach_\Upsilon$. For a lift of a
projected unit this map has a CP inverse. A common power removes the block permutations, so each
projected unit raised to that power has a blockwise congruence lift. The group of elements admitting such lifts is
semialgebraic, so Lemma~\ref{lem:semialgebraic} gives a lift for every element of $\G$. Differentiation and
semisimplicity then give the Lie algebra homomorphism $s$.
\begin{enumerate}[label=\emph{Step \arabic*.},ref=\thetheorem\ step~\arabic*,leftmargin=0pt,itemindent=*]
\item\label{step:transported-span} \emph{The transported span.} Since $(\Upsilon,1)\in\cS$,
$\Upsilon\reach\subseteq\reach$ and $q\circ\Upsilon=q$ on $\reach$. Thus $q_\Upsilon=q\Theta^{-1}$ on
$\reach_\Upsilon$ is well defined, linear and onto. For $(T,g)\in\cS$ the pair
$(\Upsilon T\Upsilon,g)$ also belongs to $\cS$. In block coordinates its first map
$\Theta\Upsilon T\Upsilon\Theta^{-1}$ preserves $\reach_\Upsilon$ and induces $g$ on the quotient.

Proposition~\ref{prop:pair-sum} uses two positivity properties. First,
$Y_\Upsilon=\Theta(\Upsilon Y)\succeq\gamma1$ in all blocks because $Y\succeq\gamma1$ and
$\Theta(\Upsilon1)=1$. Second, $u(q_\Upsilon x)=\Tr(\Theta^{-1}x)$
for $x\in\reach_\Upsilon$ since $\Theta^{-1}x\in\reach$. If also $0\ne x\in\Blk_+$,
then $\Theta^{-1}x$ is nonzero and positive semidefinite by Theorem~\ref{thm:choi-effros}(2).
Thus $u(q_\Upsilon x)>0$ and the quotient cannot kill $x$.

\item\label{lem:cp-automorphism} \emph{Complete order automorphisms of $\Blk$.} Suppose $\Phi$ and
$\Phi^{-1}$ are CP. Each component of a CP map from input block $j$ to output block $k$
is CP, by inclusion and projection, so has the form $X_j\mapsto\sum_K KX_jK^*$ with
$K\colon\C^{n_j}\to\C^{n_k}$. To see how $\Phi$ acts on the blocks, first consider any sum of CP maps equal to
the identity. No summand can carry one block into another, since at the identity of the input block
the positive contributions $KK^*$ in every other block sum to zero. Within a block, applying the
sum to $vv^*$ gives $\sum_K(Kv)(Kv)^*=vv^*$, so every Kraus operator $K$ sends each vector into
its own span. Thus $K$ is scalar and each summand multiplies each block by a scalar.

For the block projections $P_i$, the maps $\Phi P_i\Phi^{-1}$ are CP idempotents summing to the
identity. Their scalars are $0$ or $1$, with one $1$ per output block. Each of these $\ell$ maps
is nonzero, so each selects exactly one of the $\ell$ blocks. Hence $\Phi$ permutes the blocks
and $\Phi^{\ell!}$ preserves them individually.

On a single block let $K_j$ be the Kraus operators of $\Phi^{\ell!}$ and $L_i$ those of its inverse.
Their composition gives the identity, so by the same argument $L_iK_j=c_{ij}1$.
Some $c_{i_0j_0}\ne0$, making both factors invertible. Thus
$K_j=(c_{i_0j}/c_{i_0j_0})K_{j_0}$, and absorbing the sum of squared moduli into the congruence
gives $\Phi^{\ell!}(X)_k=a_kX_ka_k^*$ for invertible $a_k$.
Compare Wolf and P\'erez-Garc\'ia \cite[Thm.~8(2), eq.~(24), and its proof]{WolfPerezGarcia2010}
and Wolf and Cirac \cite[Thm.~2]{WolfCirac2008}.

\item \emph{Units act reversibly.} For a projected unit $g$ take $(T,g),(T',g^{-1})\in\cS$ and put
$X=\Upsilon T\Upsilon$, $X'=\Upsilon T'\Upsilon$. Their product $XX'$ induces the identity
on the quotient, so it belongs to the group $\Upsilon F\Upsilon$ of
Proposition~\ref{prop:minimal-rank-idempotent}. Multiply $X'$ on the right by the inverse
$Z$ of $XX'$ in this group. Since $Z$ induces the identity, $X'Z$ still induces $g^{-1}$,
and $X(X'Z)=\Upsilon$. On the finite-dimensional space $\im\Upsilon$ this is the identity,
so the CP right inverse $X'Z$ is also a left inverse there.

Thus $\Phi=\Theta X\Theta^{-1}$ has a CP inverse on $\Blk$ by Theorem~\ref{thm:choi-effros}(2).
It induces $g$ by step~1, so step~2 gives a blockwise congruence inducing $g^{\ell!}$.

\item \emph{All of $\G$.} Let $\Gamma\subset\GL(V)$ consist of all elements admitting a lift as in~(1).
An invertible congruence preserving $\reach_\Upsilon$ maps it onto itself, so $\Gamma$ is a group.
Testing preservation and the quotient identity on a basis gives polynomial equations in the real
coordinates of $a$ and $g$. Adjoining the inverses therefore exhibits $\Gamma$ as the projection of
a real algebraic set of quadruples $(a,a^{-1},g,g^{-1})$. It is semialgebraic by the
Tarski--Seidenberg theorem \cite[Thm.~2.3, p.~26, and Cor.~2.4(1), p.~27]{Coste2002},
\cite[Prop.~2.2.7, as cited in {\DJ}inh, Jelonek and Ph\d{a}m]{BCR1998}, \cite[arXiv v2, \S2, Thm.~2.2,
p.~3]{DinhJelonekPham2020}. The projected units in $\G$ form a Zariski-dense subgroup of $\G$,
and step~3 puts the $\ell!$-th power of each in $\Gamma$. Lemma~\ref{lem:semialgebraic} with
$m=\ell!$ gives $\G\subseteq\Gamma$, proving~(1).
\item \emph{Differentiation.} The pairs $(a,g)\in\Blk^\times\times\G$ as in (1) form a closed subgroup $H$ of
$\Blk^\times\times\GL(V)$, a Lie group by Cartan's closed subgroup theorem \cite[Thm.~0.15, p.~12]{Knapp2002}.
Its projection onto $\G$ is surjective from a $\sigma$-compact group, hence open, so $\mathfrak h\to\g$ is
onto \cite[Cor.~0.24, p.~19]{Knapp2002}.

Since $\g$ is semisimple, the radical of $\mathfrak h$ maps to zero and a Levi factor maps onto $\g$
\cite[Thm.~B.2, p.~660]{Knapp2002}. Inside that factor the kernel has a complementary ideal,
a sum of simple ideals \cite[Thm.~1.54, p.~54]{Knapp2002}. Restriction to this complement is an
isomorphism onto $\g$, so its inverse $Z\mapsto(s(Z),Z)$ preserves the bracket.
Differentiating the defining relations of $(\exp(ts(Z)),\exp(tZ))\in H$ at $t=0$ gives the
assertions about $\delta_Z$. Finally $\Tr\circ s_k$ takes values in an abelian Lie algebra, so
it vanishes on $[\g,\g]=\g$.\qedhere
\end{enumerate}
\end{proof}

Part~(1) lifts each element of $\G$ separately to a blockwise congruence; it does not assert that the matrices $a$
can be chosen to form a group representation. Part~(2) gives lifts of the elements of $\g$ that respect the bracket.

\subsection{The Jordan representation and the lower bound on \texorpdfstring{$\mem(p)$}{m(p)}}\label{sec:5}

Every block satisfies the half-weight bound, and for each $H_a\in\fa$ some block attains it
(Proposition~\ref{prop:pair-sum}). Attainment at a nonzero $H_a$ gives a Jordan representation on a subspace of
such a block (Theorem~\ref{thm:doubling}). Hence $\mem(p)\ge\jsize(\J)$ (Corollary~\ref{cor:lower}).

By Proposition~\ref{prop:sizes} this size is $n$ for real or complex $n\times n$ Hermitian matrices and $2n$
for quaternionic ones. In the quaternionic case three trace-orthogonal $z\in\Pc ij$ with $z^2=c_i+c_j$ and the
difference of the two atoms give four anticommuting involutions on the joint support, forcing each atom
to have rank at least two. By Albert's theorem $\Alb$ has no Jordan representation of finite size, so no
function on words with a Zariski-dense quasi-realization on $\Alb$ has a CP realization.

Fix a Jordan frame in $\J$.

\leannote{route}{(1) \leandecl{exists_reducedMatrixLieLift}; (2) \leandecl{frameUpperBound_of_blockLift}, \leandecl{exists_block_eigenvalue_of_ne_zero}; (3) \leandecl{exists_hermitianJordanConstituent_of_lift}; last clause \leandecl{no_albert_denseSemigroup}. Compatible coordinates (\leandecl{compatibleCoordinates_of_irreducibleJordan}) replace Weyl's trick.}
\begin{theorem}\label{thm:doubling}
Let $\cS$ be an intertwining semigroup of size $m$ with target $\J$
\textup{(}Definition~\ref{def:intertwining}\textup{)} such that $\G\subseteq\Zcl{\G\cap\units(\cS)}$, where
$\units(\cS)$ is its group of projected units. Let $\Upsilon$ be a minimal-rank idempotent of $\cS$ and
$\Theta\colon\im\Upsilon\to\bigoplus_{k=1}^\ell\Mat{n_k}$, $\sum_kn_k\le m$, as in
Theorem~\ref{thm:choi-effros}, with $\reach_\Upsilon$ and $q_\Upsilon$ as in Definition~\ref{def:minimal-rank-idempotent}.
\begin{enumerate}
\item There are Lie homomorphisms $s_k\colon\g\to\mathfrak{sl}_{n_k}(\C)$ whose infinitesimal congruence actions $\delta_Z$ act on $\reach_\Upsilon$ and induce $Z$ on $\J$, as in Theorem~\ref{thm:lie-action}(2).
\item For any such $s=(s_k)$, every $s_k$ satisfies the half-weight bound, and for every traceless $a\ne0$ some
$s_k(H_a)$ has a nonzero eigenvalue.
\item For any such $s$, some block $\C^{n_k}$ contains a nonzero subspace $W$, invariant and irreducible under
$s_k(\g)$, on which
\[
\varphi(x)=2\,s_k(\Lm{x_0})|_W+\frac{\tr x}{\rk}\,1
\]
is an injective unital Jordan homomorphism $\J\to\End_\C W$; and $W$ has an inner product for which
every $\varphi(x)$ is self-adjoint.
\end{enumerate}
In particular $\J$ has a Jordan representation of size at most $m$, and $\J\not\cong\Alb$.
\end{theorem}

\leannote{formal}{\leandecl{Frame.pairSum_of_blockLift_sup'}; its hypotheses are those of \leandecl{frameUpperBound_of_blockLift} with $q_\Upsilon$ onto.}
\begin{proposition}\label{prop:pair-sum}
In the setting of Theorem~\ref{thm:doubling}(2), for every traceless $a$ every eigenvalue of every
$s_k(H_a)$ is real and at most $\max_ia_i$, and $\max_ia_i$ is an eigenvalue of $s_k(H_a)$ for some
$k$.
\end{proposition}

\begin{proof}
The commuting $h_{ij}$ span $\fa$ and each occurs in an $\mathfrak{sl}_2$-triple (Lemma~\ref{lem:sl2}).
Complete reducibility of finite-dimensional $\mathfrak{sl}_2$-modules makes each $s(h_{ij})$ diagonalizable
with integral eigenvalues, so $A=s(H_a)$ is diagonalizable with real eigenvalues. Let $\Pi_\mu$ be its spectral
projections (blockwise, possibly oblique). Then
\[
  \delta_{H_a}\bigl(\Pi_\mu X\Pi_\nu^*\bigr)=(\mu+\nu)\,\Pi_\mu X\Pi_\nu^*,\qquad
  X=\sum_{\mu,\nu}\Pi_\mu X\Pi_\nu^*,
\]
so $\delta_{H_a}$ is diagonalizable with eigenvalues among the pair sums $\mu+\nu$.
Let $\mu_{\max}$ be the largest eigenvalue of $A$ across all blocks. Since $q_\Upsilon$ maps
$\reach_\Upsilon$ onto $\J$ and intertwines $\delta_{H_a}$ with $H_a$, every eigenvalue on
$\J$ is a pair sum. In particular, by Lemma~\ref{lem:weights},
\[
   2\max_i a_i=\hl(H_a)\le 2\mu_{\max}.
\]

For the reverse inequality the top pair must survive the quotient. Take the element
$Y_\Upsilon\succeq\gamma1$ of $\reach_\Upsilon$ from step~1 of Theorem~\ref{thm:lie-action}.
Only $\mu=\nu=\mu_{\max}$ contributes to its component at $2\mu_{\max}$. Writing
$\Pi=\Pi_{\mu_{\max}}$, this component is
\[
   X=\Pi Y_\Upsilon\Pi^*\succeq\gamma\Pi\Pi^*\ne0 .
\]
It belongs to $\reach_\Upsilon$ because the spectral projection for the pair sum is a real
polynomial in $\delta_{H_a}$. Thus $X$ is in the domain of $q_\Upsilon$, and by the second
positivity property in that step $u(q_\Upsilon X)=\Tr(\Theta^{-1}X)>0$.
The nonzero vector $q_\Upsilon X$ has eigenvalue $2\mu_{\max}$ for $H_a$. Hence
$2\mu_{\max}\le\hl(H_a)$, giving equality and the required block.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:doubling}]
Part~(1) is Theorem~\ref{thm:lie-action}(2), which applies by Lemma~\ref{lem:lie}, and (2) follows from
Proposition~\ref{prop:pair-sum}, since $\max_ia_i>0$ for traceless $a\ne0$.

For (3), take a traceless $a\ne0$ and $k$ as in (2). By Theorem~\ref{thm:halfweight-jordan}(1) the space
$W_{\ne0}=\sum_{i\ne j}\im s_k(h_{ij})$ is nonzero and $s_k(\g)$-invariant, and $\varphi_{s_k}|_{W_{\ne0}}$ is a
unital Jordan homomorphism. On a nonzero invariant $W\subseteq W_{\ne0}$ of least dimension, which is irreducible,
$\varphi=\varphi_{s_k}|_W$ is injective because its kernel is an ideal not containing $e$.

For the inner product use Weyl's unitary trick. The Cartan decomposition
$\g=\Der\J\oplus\Lm{\Jz}$ (Lemma~\ref{lem:lie}) gives the compact form
$\Der\J\oplus i\Lm{\Jz}$ with compact simply connected group
\cite[Thm.~4.69, p.~268; Prop.~7.2, p.~435]{Knapp2002}. The complex-linear extension of $s_k$
restricted to this form integrates to that group \cite[\S I.10, p.~74]{Knapp2002}.
Averaging an inner product on $\C^{n_k}$ over the group with Haar measure
\cite[Prop.~4.6, p.~240]{Knapp2002} makes the compact form act by skew-adjoint operators.
In particular $i\,s_k(\Lm x)$ is skew-adjoint for $x\in\Jz$, so $s_k(\Lm x)$ is self-adjoint.
Thus $s_k$ is compatible and each $\varphi(x)$ is self-adjoint on $W$. In an orthonormal basis
$\varphi$ is a Jordan representation of size $\dim W\le n_k\le m$, and Theorem~\ref{thm:albert}
excludes $\J\cong\Alb$.
\end{proof}

\leannote{formal}{\leandecl{no_albert_denseSemigroup}.}
\begin{corollary}\label{cor:albert-semigroup}
No intertwining semigroup $\cS$ with target $\Alb$ has $\G\subseteq\Zcl{\G\cap\units(\cS)}$.
\end{corollary}

\leannote{details}{\leandecl{FiniteMemoryTargets.amplitudes_of_realization} gives a block intertwiner through one Lie algebra lift. The Lean results for Theorem~\ref{thm:doubling} apply to every lift $s$ as in its part~(1). (3) \leandecl{FiniteMemoryTargets.public_not_classical}; cone: \leandecl{compressed_positiveCone_sign}.}
\begin{theorem}[Theorem A]\label{thm:A}
Let $M$ be a Zariski-dense quasi-realization on $\J$ of a function on words $p$ on a finite alphabet.
\begin{enumerate}[ref=\thetheorem(\arabic*)]
\item If $p$ has a CP realization of dimension $d$, then $\J$ has a Jordan representation of size at most $d$. In
particular $\jsize(\J)\le\mem(p)$.
\item More precisely, a CP realization of dimension $d$ of $p$ compresses to a CP realization of dimension $m\le d$ (Lemma~\ref{lem:support}),
whose quotient map (Lemma~\ref{lem:support}(2)) sends the positive semidefinite matrices of its reachable span
onto $\Om$ or onto $-\Om$, and every minimal-rank idempotent of its intertwining semigroup carries the conclusions
of Theorem~\ref{thm:doubling} with $\sum_kn_k\le m$, including a Jordan representation on a subspace of one block.
\item $p$ has no nonnegative realization.
\end{enumerate}
\end{theorem}

The hypothesis on the word probabilities suffices to derive the congruence lifts for $\G$ and $\g$
(Theorem~\ref{thm:lie-action}). No embedding of $\J$ in the device matrices is assumed.
By~(1), $\J$ is special whenever $p$ has a CP realization.

\begin{proof}
\emph{Overview.} Parts~(2) and~(3) map the positive elements of the reachable span onto a pointed cone spanning $\J$ that the units
of $\Sbar(M)$ preserve. For a nonnegative realization it is finitely generated, so $\G$ would fix each extreme
ray, which a nonabelian $\g$ forbids. For a CP realization it is closed and $\G$-stable, hence $\Om$ or $-\Om$.

(3) \emph{No nonnegative realization.} For a nonnegative realization $(\R^n,\xi,(D_a),f)$ let $q_0$ map its reachable span $\reach_0$ onto $\J$
(Lemma~\ref{lem:quotient}). The cone $K=q_0(\reach_0\cap\R^n_{\ge0})$ is finitely generated and spans $\J$.
If $q_0y=-q_0z$ with $y,z\ge0$, both $f(D_wy)$ and $f(D_wz)$ are nonnegative and sum to zero for all $w$.
By minimality $q_0y=0$, so $K$ is pointed. The $cD_w$ preserve the orthant, hence $c\W wK\subseteq K$.
If $g\in\units(M)$, then both $g$ and $g^{-1}$ are limits of positive multiples of word operators.
Closedness of $K$ therefore gives $gK=K$ (compare the version for a group represented by positive multiples of word operators in
\cite[arXiv v1, Lem.~7, p.~6]{MonrasWinter2016}). The elements of $\units(M)$ permute its extreme-ray lines $\R y_i$. The polynomial condition $gy_i\in\bigcup_j\R y_j$ passes to $\G$, which fixes each
line by connectedness. As the $y_i$ span, $\g$ is abelian, against Lemma~\ref{lem:lie}. Compare Dharmadhikari \cite[as cited in Monr\`as and Winter]{Dharmadhikari1963},
Heller \cite[Thm.~1, as cited in Boyle and Petersen]{Heller1965}, Boyle and Petersen \cite[arXiv v2, Thm.~4.38,
p.~38]{BoylePetersen2011}, Monr\`as and Winter \cite[arXiv v1, Thm.~6, pp.~5--6]{MonrasWinter2016} and
Fliess \cite[Thm.~3.1, pp.~8--9]{Fliess1975}, stated for words, and Vidyasagar
\cite[2009 preprint, \S5; Thm.~6.1]{Vidyasagar2011}.

(2) \emph{The cone of the CP realization.} Here
$\G\cap\units(\cS)=\G\cap\units(M)$ is Zariski dense in $\G$ (Lemma~\ref{lem:support}(3)), and minimal-rank idempotents exist
(Proposition~\ref{prop:minimal-rank-idempotent}). The cone $K=q(\reach\cap\{X\psd\})$ spans $\J$; as $\Tr=\varepsilon\circ q$, a positive semidefinite $X\in\reach$
with $q(X)=0$ vanishes. Thus $K$ is pointed. It is closed because its base $\{x\in K:\varepsilon(x)=1\}$ is the image
under $q$ of the compact set of positive semidefinite matrices of trace one in $\reach$.
Its stabilizer is semialgebraic \cite[Thm.~2.3, p.~26; Cor.~2.4(2), p.~27; Thm.~2.6, p.~28]{Coste2002} and contains
$\G\cap\units(M)$, hence $\G$ (Lemma~\ref{lem:semialgebraic}, $m=1$).

\phantomsection\label{lem:cone-sign}\emph{Invariant cones.} For a closed, pointed, $\G$-invariant convex cone
$K$ spanning $\J$, fix an atom $c=c_1$ in a frame and take $a=(\rk-1,-1,\ldots,-1)$.
By Lemma~\ref{lem:weights}, $2(\rk-1)$ is the simple largest eigenvalue of $H_a$.
Thus $e^{-2(\rk-1)t}\exp(tH_a)$ tends as $t\to\infty$ to the projection $x\mapsto\tf cx\,c$.
Closedness makes $K$ stable under each such projection.

As $K$ spans $\J$, some projection is nonzero on $K$, so up to sign $K$ contains an atom.
The nonzero $\G$-invariant space $\Span(K\cap\Om)$ then equals $\J$ by the ideal argument of
Corollary~\ref{cor:dense-minimal}. For each atom $c$ some $y\in K\cap\Om$ has $\tf cy>0$,
so the projection puts $c$ in $K$. Thus $\Om\subseteq K$.
For a spectral decomposition $x=\sum_i\lambda_ic_i\in K$, the elements $\tf{c_i}x\,c_i=\lambda_ic_i\in K$ force
$\lambda_i\ge0$, since $-c_i\notin K$; compare Vinberg \cite[Russian original, \S1.1, Thms.~2--3, pp.~1--2]{Vinberg1980}. The sign is not
determined by $p$: negating start and readout changes no value of $p$ and negates $q$.

(1) \emph{The Jordan representation.} For a CP realization of dimension $d$, part~(2) and the last sentence of
Theorem~\ref{thm:doubling} give a Jordan representation of $\J$ of size at most $m\le d$, so
$\jsize(\J)\le d$. If $p$ has no CP realization, $\mem(p)=\infty$.
\end{proof}

\leannote{formal}{\leandecl{embedding_of_finiteRealization}, \leandecl{rank_le_finiteRealization}.}
\begin{corollary}\label{cor:lower}
If $p$ has a Zariski-dense quasi-realization on $\J$ and a CP realization of dimension $d$, then $\J$ has a Jordan representation of
size at most $d$. Hence $\jsize(\J)\le\mem(p)$ and $\rk\le\mem(p)$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:A}(2) and the last sentence of Theorem~\ref{thm:doubling}; and
$\rk\le\jsize(\J)$ by Proposition~\ref{prop:sizes}(1).
\end{proof}
\section{Exact realization dimensions}\label{sec:6}

Corollary~\ref{cor:lower} bounds $\mem(p)$ below by $\jsize(\J)$ when $p$ has a Zariski-dense quasi-realization on
$\J$. Equality holds for normalized stationary $p$ when, moreover, the letter operators are positive multiples of
elements of $\G$. When $\J$ has
a Jordan representation, each $g\in\G$ is implemented on its image by a congruence $X\mapsto AXA^*$
(Proposition~\ref{prop:congruence}), so each letter gives a CP map. After a common sign change if needed,
the start and readout are interior (Lemma~\ref{lem:interior}). Conjugating by the square root of the
readout matrix makes the sum of the CP maps trace preserving and transports the stationary start
(Proposition~\ref{prop:sufficiency}).

\leannote{formal}{\leandecl{FiniteMemoryTargets.stationary_memory_classification}.}
\begin{theorem}[Theorem B]\label{thm:B}
Let $M$ be a Zariski-dense quasi-realization on $\J$ of a normalized stationary function on words $p$ on a finite
alphabet, and suppose every letter operator is $W_a=c_ag_a$ with $c_a>0$ and $g_a\in\G$. Then:
\begin{enumerate}
\item for every $d$, $p$ has a CP realization of dimension $d$ if and only if $\J$ has a Jordan
representation of size at most $d$; thus $\mem(p)=\jsize(\J)$;
\item $p$ has a CP realization of some finite dimension if and only if $\J\not\cong\Alb$;
\item if $\mem(p)<\infty$, then $p$ has a normalized stationary CP realization of dimension $\mem(p)$;
\item $\mem(p)=n$ if $\J\cong\Herm n\R$ or $\J\cong\Herm n\C$ with $n\ge3$, and $\mem(p)=2n$ if
$\J\cong\Herm n\Hq$ with $n\ge3$;
\item $\mem(p)=2^{\lfloor m/2\rfloor}$ if $\J\cong\Spin m$ with $m\ge2$.
\end{enumerate}
\end{theorem}

Part~(1) asks for a Jordan representation of size at most $d$, not exactly $d$, because a CP realization extends to
every larger dimension (proof of Proposition~\ref{prop:sufficiency}). Each value in (4)--(5) is attained (Proposition~\ref{prop:witness}). The nine-letter process gives the Albert example (Theorem~\ref{thm:C}(2)). Graydon uses the quaternionic embedding in
dimension $2n$ \cite[arXiv v1, \S II.C, eqs.~(7)--(10); \S IV.A, eq.~(13); \S IV.B, eq.~(16)]{Graydon2013}. The lower bound here uses Zariski density. Below, $\Ws=\sum_aW_a$, so $\varepsilon\circ\Ws=\varepsilon$ and $\Ws\rho=\rho$.

\leannote{details}{\leandecl{exists_common_interior_sign}.}
\begin{lemma}\label{lem:interior}
Let $p$, $M=(\J,\rho,(W_a),\varepsilon)$, $c_a$ and $g_a$ be as in Theorem~\ref{thm:B}. After replacing
$(\rho,\varepsilon)$ by $(-\rho,-\varepsilon)$ if necessary, which does not change $p$, $\rho\in\Omo$ and
$\varepsilon=\tf\omega\cdot$ for some $\omega\in\Omo$.
\end{lemma}

\begin{proof}[Idea of proof]
The entries of $\Ws^n$ against bases of vectors $\W u\rho$ and functionals $\varepsilon\circ\W v$ are $\sum_{|w|=n}p(uwv)\le p(u)$.
Thus a limit $\Ws_\infty$ of Ces\`aro averages maps $\Om$ into $\Om$ and into the fixed space.
Take $z=\Ws_\infty y$ with $y\in\Om$ and $\varepsilon(y)\ne0$. Then $z\in\Om$ has
$\varepsilon(z)\ne0$. The face of $\Om$ generated by $z$ is letter-invariant ($W_az\le\Ws z=z$ in the order of $\Om$), hence spans
(Corollary~\ref{cor:dense-minimal}(2)). A spanning face is the whole cone, so $z\in\Omo$.

For any fixed vector $x$ of $\Ws$, take the least real $t$ with $x+tz\in\Om$.
This boundary point is still fixed and must vanish by the same face argument.
Thus the fixed space is $\R z$ and $\rho=z/\varepsilon(z)$. Choose the common sign so
$\varepsilon(z)>0$. Since $\Ws_\infty$ maps $\Om$ into $\R_{\ge0}z$ and preserves $\varepsilon$,
the readout is nonnegative on $\Om$. The face $\{x\in\Om:\varepsilon(x)=0\}$ is letter-invariant,
hence zero. Compare Vandergraft \cite[Tech.\ Rep.\ 67-54, Def.~4.1, p.~11, and
Thms.~4.2--4.3, pp.~12--13]{Vandergraft1968}.
\end{proof}

\leannote{details}{\leandecl{exists_normalized_stationary_of_dense_embedding_le}.}
\begin{proposition}\label{prop:sufficiency}
Let $p$, $M=(\J,\rho,(W_a),\varepsilon)$, $c_a$ and $g_a$ be as in Theorem~\ref{thm:B}. If $\J$ has a Jordan
representation $\varphi$ of size $m\le d$, then $p$ has a normalized stationary CP realization of dimension $d$.
\end{proposition}

\begin{proof}[Idea of proof]
For $\rho,\omega$ as in Lemma~\ref{lem:interior} put $D=(\rk/m)\varphi(\omega)\succ0$,
so $\Tr D\varphi(x)=\varepsilon(x)$ by Proposition~\ref{prop:sizes}(1).
By Proposition~\ref{prop:congruence} choose $A_a$ with $\varphi(g_ax)=A_a\varphi(x)A_a^*$
and $\varphi(g_a^\sharp x)=A_a^*\varphi(x)A_a$. Put $\sigma=D^{1/2}\varphi(\rho)D^{1/2}$,
$K_a(X)=c_aB_aXB_a^*$ with $B_a=D^{1/2}A_aD^{-1/2}$. The adjacent factors $D^{-1/2}D^{1/2}$
cancel along a word, giving $\Tr K_w(\sigma)=\Tr D\varphi(\W w\rho)=p(w)$.
Since $\varepsilon\circ\Ws=\varepsilon$, the adjoint congruence gives
$\sum_ac_aA_a^*DA_a=(\rk/m)\varphi(\Ws^\sharp\omega)=D$, so the sum of the maps preserves trace.
The identity $\Ws\rho=\rho$ gives stationarity (a discrete quantum Doob transform \cite[App.~A.1,
eqs.~(A3)--(A5)]{Cilluffo2021}). For $d>m$, regard $\C^m$ as the span of the first $m$ coordinates of $\C^d$, let $P_0$ be
the orthogonal projection of $\C^d$ onto it, and add $|\Al|^{-1}(1-P_0)X(1-P_0)$ to each letter map.
\end{proof}

\leannote{details}{\leandecl{FiniteMemoryTargets.stationary_binary_test_law}, \leandecl{FiniteMemoryTargets.exists_dense_stationary_word_law}.}
\begin{proposition}\label{prop:witness}
Let $\J$ be a simple Euclidean Jordan algebra of rank $\rk\ge2$, let $c_1,\dots,c_N$ be atoms spanning $\J$,
let $q>1$, and let $\pi_1,\dots,\pi_N>0$ with $\sum_s\pi_s=1$. Put
\[
  f_{s,+}=\frac{e+(q-1)c_s}{\sqrt{1+q^2}},\qquad f_{s,-}=\frac{qe-(q-1)c_s}{\sqrt{1+q^2}},\qquad
  W_{(s,\pm)}=\pi_s\Qr{f_{s,\pm}},
\]
and $p(w)=\tr\bigl(\W w(e/\rk)\bigr)$ on the alphabet $\{1,\dots,N\}\times\{+,-\}$. Then $p$ is a normalized
stationary function on words, $M=(\J,e/\rk,(W_a),\tr)$ is a Zariski-dense quasi-realization on $\J$ of $p$, and every $W_a$ is a positive multiple
of an element of $\G$. Consequently Theorem~\ref{thm:B} applies to $p$, and $\mem(p)=\jsize(\J)$.
\end{proposition}

\begin{proof}[Idea of proof]
Since $f_{s,+}^2+f_{s,-}^2=e$, $\Ws e=e$, and self-adjointness of $\Ws$ gives normalization
and stationarity. On $\J(c,1)$, $\J(c,\frac12)$ and $\J(c,0)$ the operator $\Qr{\alpha e+\beta c}$
acts by $(\alpha+\beta)^2$, $\alpha(\alpha+\beta)$ and $\alpha^2$. Thus $W_{(s,\pm)}$ is a
positive multiple of $g_s^{\pm1}$, where $g_s=\exp(2\ln q\,\Lm{c_s-e/\rk})\in\G$.
Both signs occur, so $g_s$ is a unit.

To pass from powers of $g_s$ to the whole one-parameter group, restrict a polynomial vanishing on
$\G\cap\units(M)$ to $\exp(t\Lm{c_s-e/\rk})$. Since the generator is self-adjoint, the restriction
is a finite sum $\sum_\beta b_\beta\exp(\beta t)$ with distinct real $\beta$. It vanishes at
$t=2n\ln q$ for every $n\ge1$. The numbers $\exp(2\beta\ln q)$ are distinct and nonzero,
so the Vandermonde system gives $b_\beta=0$ for every $\beta$.

Thus $\Zcl{\G\cap\units(M)}$ contains the one-parameter groups. These generate $\G$, since
the $\Lm{c_s-e/\rk}$ span $\Lm{\Jz}$, their commutators span $\Der\J$ (Lemma~\ref{lem:lie})
and $\G$ is connected. The closure is a group, so the density follows, and Corollary~\ref{cor:dense-minimal}(1)
gives minimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Part~(1) is Corollary~\ref{cor:lower} and Proposition~\ref{prop:sufficiency}; (2) adds
Theorem~\ref{thm:albert}; (3) is Proposition~\ref{prop:sufficiency} with $d=\mem(p)$; (4) and (5) add
Proposition~\ref{prop:sizes}(3).
\end{proof}

By the Koecher--Vinberg theorem \cite[Ch.~V; Thms.~III.2.1 and~III.3.1, as cited in Nishijima and
Louren\c{c}o]{FarautKoranyi1994}, \cite[arXiv v2, \S2.4, p.~6]{NishijimaLourenco2024} the classification depends
only on the cone, with $\G$ the identity component of its determinant-one automorphisms.

\section{The nine-letter process}\label{sec:7}

The nine-letter process $\nlp$ has a Zariski-dense quasi-realization on $\Alb$. It starts from the maximally mixed
state $e/3$. At each step one of three Jordan frames with rational entries is chosen independently and uniformly
and measured at sharpness $\frac12$, and the setting and outcome are recorded as one letter. The process has no CP
realization (Theorem~\ref{thm:C}). Every Hankel block factors through $12\times12$ complex positive semidefinite
matrices (Proposition~\ref{prop:twelve-lift}), and twelve is least once both word lengths are sufficiently large
(Theorem~\ref{thm:twelve}). For every fixed bound on the bond dimension, no LPS reproduces the sufficiently long
marginals (Theorem~\ref{thm:lps}). With the settings unrecorded, the process has a nonnegative realization
(Proposition~\ref{prop:erased}). The proofs about LPS and unrecorded settings do not
use the lower bound on lift size in Section~\ref{ss:twelve}.

Here $\Oc=\Hq\times\Hq$ with $(a,b)(c,d)=(ac-\bar d b,\ da+b\bar c)$ and $\overline{(a,b)}=(\bar a,-b)$
\cite[App.~A.2]{EarlierSeq}; $i,j,k$ are the quaternion units in the first factor and $\ell=(0,1)$.

\subsection{The nine-letter process has no CP realization}

\begin{definition}\label{def:tests}
\begin{enumerate}[ref=\thetheorem(\arabic*),wide=0pt]
\item For an atom $c$ and $q>1$, the \emph{unsharp binary test} of $c$ with \emph{strength} $q$ has outcome elements
$f_\pm=(1+q^2)^{-1/2}\{e+(q-1)c,\ qe-(q-1)c\}$. For a frame $(c_0,c_1,c_2)$ and $0<\eta<1$, the \emph{unsharp frame test}
with \emph{sharpness} $\eta$ has outcome elements $f_i=\sqrt{(1-\eta)/3}\,(e-c_i)+\sqrt{(1+2\eta)/3}\,c_i$; the
\emph{ideal} versions have outcome elements $c,e-c$ and $c_0,c_1,c_2$. In each case the effects are $f_o^2$ and sum
to $e$. The Jordan-algebraic L\"uders update for outcome $o$ is $\Qr{f_o}$.
\item A finite family of such tests is a \emph{set of settings}; its letters are the pairs $a=(s,o)$ of a setting $s$
and an outcome $o$, with outcome element $f_a$, and its \emph{tested atoms} are the atoms of its unsharp settings.
\item A \emph{state} of $\J$ is an element $\rho\in\Om$ with $\tr\rho=1$; the states form the \emph{state space}. For
setting coefficients $\pi_s>0$ (setting probabilities when their sum is one) and a state $\rho$, the function on words of the recorded settings and outcomes is
$p_\rho(w)=\tr(\W w\rho)$ with $W_{(s,o)}=\pi_s\Qr{f_{(s,o)}}$; it is a process when $\sum_s\pi_s=1$. With the
settings fixed, the \emph{conditional function} is $p^{\mathrm c}_\rho(a_1\cdots a_n)=\tr(\Qr{f_{a_n}}\cdots\Qr{f_{a_1}}\rho)$.
\end{enumerate}
\end{definition}

The effects are $f_i^2=\eta c_i+(1-\eta)e/3$ for the frame test and $f_+^2=(e+(q^2-1)c)/(1+q^2)$,
$f_-^2=e-f_+^2$ for the binary test. As $\tr(\Qr f\rho)=\tf{f^2}\rho$, outcome $i$ of the frame test has probability
$\eta\tr(c_i\jp\rho)+(1-\eta)/3$ in a state $\rho$. The ideal tests are the limits $\eta\to1$ and $q\to\infty$, and at
$q=1$ the outcome of the binary test would not depend on the state.

For the tests on $\Alb$, each unsharp letter operator is a positive multiple of
$g_a=\exp(t_a\Lm{c_a-e/3})\in\G$ with $t_a\ne0$ (Lemma~\ref{lem:lie}).
Indeed $\Qr{\alpha e+\beta c}$ acts by $(\alpha+\beta)^2$, $\alpha(\alpha+\beta)$ and
$\alpha^2$ on $\J(c,1)$, $\J(c,\frac12)$ and $\J(c,0)$, respectively. From $\J(c,0)$ to $\J(c,1)$ the successive ratios are both
$(\alpha+\beta)/\alpha=e^{t_a/2}$. In a binary test the ratios for the two outcomes are
$q$ and $1/q$, so the exponents are opposite. In a frame test the ratio is
$\sqrt{(1+2\eta)/(1-\eta)}$, equal to $2$ at $\eta=\tfrac12$, and the three
generators commute and their sum is zero.
Thus the other outcome or outcomes of the same setting supply $g_a^{-1}$ up to positive scale.

\begin{definition}\label{def:nine-letter}
Let $\Al=\{0,1,2\}^2$; a letter $a=(s,i)$ is a setting $s$ and an outcome $i$. Put
\[
X=\begin{pmatrix}0&3&0\\3&0&4\\0&4&0\end{pmatrix},\qquad
Y=\begin{pmatrix}0&2i&\ell\\-2i&0&2j\\-\ell&-2j&0\end{pmatrix}\in\Alb .
\]
Let $c_{0,i}=E_{i+1,i+1}$ be the diagonal frame, and $c_{1,i}$, $c_{2,i}$ the spectral projections of $X$ and of $Y$ for
the eigenvalues $0,\varsigma,-\varsigma$, in this order, with $\varsigma=5$ for $X$ and $3$ for $Y$. With
$W_a=\tfrac1{18}\Qr{e+c_a}$, the \emph{nine-letter process} is $\nlp(a_1\cdots a_n)=\tr\big(W_{a_n}\cdots W_{a_1}(e/3)\big)$.
\end{definition}

The entries satisfy $3^2+4^2=5^2$ and $|2i|^2+|\ell|^2+|2j|^2=3^2$, and $X\jp X^2=25X$, $Y\jp Y^2=9Y$. For $Z=X,Y$ the projections for $0,\varsigma,-\varsigma$ are $e-Z^2/\varsigma^2$ and
$(Z^2\pm\varsigma Z)/(2\varsigma^2)$, respectively, so all nine atoms have rational coordinates. At sharpness $\eta=\frac12$ the outcome elements of Definition~\ref{def:tests}(1) are
$f_i=(e+c_i)/\sqrt6$, so $\frac13\Qr{f_i}=\frac1{18}\Qr{e+c_i}$, and $\nlp$ is the function $p_{e/3}$ of the three
frames at sharpness $\frac12$ with setting probabilities $\frac13$. As $\Qr{e+c}e=(e+c)^2=e+3c$ and each $W_b$ is
self-adjoint for the trace form, $W_a(e/3)=(e+3c_a)/54$ and
\[
\nlp(a)=\tfrac19,\qquad \nlp(ab)=\tfrac1{972}\tf{e+3c_b}{e+3c_a}=\frac{1+\tr(c_a\jp c_b)}{108};
\]
for example $\nlp((0,0)(1,0))=41/2700$, as $\tr(c_{0,0}\jp c_{1,0})=\frac{16}{25}$. With
$P_s$ the orthogonal projection onto the span of frame $s$ and $\kappa=2^{2/3}/18$,
\begin{align}
\Ws=\textstyle\sum_{a\in\Al}W_a&=\tfrac13\textstyle\sum_{s=0}^2\bigl(\tfrac56+\tfrac16P_s\bigr),\label{eq:unread}\\
W_a=\kappa\,g_a,\quad g_a&=\exp\big(2\ln2\;\Lm{c_a-e/3}\big)\in\G,\label{eq:letter-exp}\\
g_{(s,0)}\,g_{(s,1)}\,g_{(s,2)}&=1,\qquad W_{(s,0)}W_{(s,1)}W_{(s,2)}=\kappa^3\,1=\tfrac1{1458}\,1,\label{eq:frame-cycle}
\end{align}
where \eqref{eq:unread} follows from $\Qr{e+c}=1+\Lm c+2\Lm c^2$ for an idempotent $c$ and Lemma~\ref{lem:weights}.

\leannote{stronger}{(1) \leandecl{rationalFrames_generate}; (2) \leandecl{menu_reducedLie_le_of_powers} with \leandecl{reducedStructureLie_le_of_generates} and \leandecl{Native.coneGroup_le_relativeZariskiSubgroup_of_lie}, without $\Gamma\le\G$, $m$ depending on~$\alpha$; the nine $g_a$: \leandecl{nineLetter_coneGroup_le_inter_of_powers}.}
\begin{lemma}\label{lem:settings-dense}
\begin{enumerate}[ref=\thetheorem(\arabic*)]
\item The only unital Jordan subalgebra of $\Alb$ containing the nine atoms $c_a$ is $\Alb$.
\item Let $(c_\alpha)$ be atoms that generate $\Alb$ as a unital Jordan algebra, $t_\alpha\ne0$ real and
$g_\alpha=\exp(t_\alpha\Lm{c_\alpha-e/3})$. If $\Gamma\le\G$ is a subgroup and $m\ge1$ with $g_\alpha^m\in\Gamma$ for
all $\alpha$, then $\G\subseteq\Zcl\Gamma$. By \textup{(1)} this applies to the nine $g_a$ of~\eqref{eq:letter-exp}.
\end{enumerate}
\end{lemma}

\begin{proof}[Idea of proof]
(1) A unital Jordan subalgebra that contains the nine atoms also contains $X=5c_{1,1}-5c_{1,2}$ and $Y=3c_{2,1}-3c_{2,2}$. It contains their components in the Peirce spaces of the diagonal frame, since this frame is among the atoms; for example, $4E_{11}\jp(E_{22}\jp X)$ has the entry $3$ in positions $(1,2)$ and $(2,1)$ and no other nonzero entry. If two elements of these Peirce spaces have the nonzero entries $u$ in position $(k,l)$ and $v$ in position $(l,n)$, with $k,l,n$ different, then twice their Jordan product has the entry $uv$ in position $(k,n)$. The components of $X$ supply $1$ in positions $(1,2)$ and $(2,3)$ by rescaling,
hence in $(1,3)$ by multiplication. Multiplying by these components with entry $1$
transfers any entry to every off-diagonal position. The common space of entries
is therefore closed under products and contains $1,i,j,\ell$ by $X,Y$, so it is all of $\Oc$.

(2) For each $\alpha$, the subgroup contains the powers $g_\alpha^{mn}$, $n\ge1$.
As in Proposition~\ref{prop:witness}, a polynomial vanishing on $\Gamma$, restricted to
$\exp(t\Lm{c_\alpha-e/3})$, is a sum of exponentials. Sampling at $t=nm t_\alpha$ separates
the distinct real exponents $\beta$ because the numbers $\exp(\beta m t_\alpha)$ are distinct.
So the whole one-parameter group lies in $\Zcl\Gamma$, and its generator lies in the Lie algebra
$\mathfrak h$ of that closure.

\phantomsection\label{lem:lie-generation}The space $\mathcal M=\{x:\Lm{x_0}\in\mathfrak h\}$
therefore contains $e$ and every $c_\alpha$. For $a,b,z\in\mathcal M$ it contains
$[\Lm a,\Lm z]b$, since by Lemma~\ref{lem:lie}
\[
 \Lm{([\Lm a,\Lm z]b)_0}=[[\Lm{a_0},\Lm{z_0}],\Lm{b_0}]\in\mathfrak h.
\]
In particular multiplication by any $c=c_\alpha$ preserves $\mathcal M$. Indeed,
$[\Lm c,\Lm z]c=\Lm c^2z-\Lm c z$ and $\Qr c z=2\Lm c^2z-\Lm c z=\tf cz\,c$ give
$c\jp z=\tf cz\,c-2[\Lm c,\Lm z]c$.

The set $\mathcal T=\{a:a\jp\mathcal M\subseteq\mathcal M\}$ thus contains every $c_\alpha$
and $e$. It lies in $\mathcal M$ since $a=a\jp e$. For $a,b\in\mathcal T$ and $z\in\mathcal M$
both terms of $a\jp(b\jp z)-[\Lm a,\Lm z]b$ lie in $\mathcal M$, so their difference
$(a\jp b)\jp z$ does too. Hence $\mathcal T$ is a unital Jordan subalgebra and generation gives
$\mathcal T=\mathcal M=\Alb$. Lemma~\ref{lem:lie} now gives $\g\subseteq\mathfrak h$,
and connectedness gives $\G\subseteq\Zcl\Gamma$.
\end{proof}

\leannote{details}{\leandecl{FiniteMemoryTargets.albert_record_separation}; (2) \leandecl{FiniteMemoryTargets.actualNineLetter_dense}; (1) \leandecl{FiniteMemoryTargets.record_probabilities}. The Lean statement carries a generic function and density hypothesis; the parts about $\nlp$ are also proved without them.}
\begin{theorem}[Theorem C]\label{thm:C}
Let $\nlp$ be the nine-letter process of Definition~\ref{def:nine-letter}.
\begin{enumerate}[ref=\thetheorem(\arabic*)]
\item $\nlp(\emptyword)=1$, every $\nlp(w)$ is a nonnegative rational number, and $\nlp$ is
normalized and stationary.
\item $\nlp$ has a Zariski-dense quasi-realization on $\Alb$, of dimension $27$, whose letter
operators are positive multiples of elements of $\G$, namely, in an orthonormal basis for the trace form, the one with space $\Alb$, start
$e/3$, letter operators $W_a$ and readout $\tr$.
\item For all $s,t\ge0$ there are positive semidefinite $Q_u,R_v\in\Mat{12}$ ($u\in\Al^s$,
$v\in\Al^t$) with $\Tr(Q_uR_v)=\nlp(uv)$.
\item $\nlp$ has no CP realization.
\item For every $d\ge1$ there is $N$ such that for all $L\ge N$ the length-$L$ marginal of $\nlp$ has no
purification of bond dimension at most $d$ (Definition~\ref{def:lps}).
\item For every $d\ge1$ there are $k\ge1$ and $0<\delta<1$ such that for every $L\ge1$ and every function $\nu$ on
$\Al^L$ with a purification of bond dimension at most $d$ and $\sum_w\nu(w)=1$,
\[
\tfrac12\sum_{w\in\Al^L}|\nlp(w)-\nu(w)|\ge1-(1-\delta^2)^{\lfloor L/k\rfloor/2}.
\]
\item More generally, let $M$ be a Zariski-dense quasi-realization on $\J$ of a function on words $p$ on a finite
alphabet. If $\J\cong\Alb$, then $p$ has no CP realization of any dimension.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of proof]
For (7), a CP realization would give a faithful Jordan representation by Corollary~\ref{cor:lower},
which Albert's theorem (Theorem~\ref{thm:albert}) excludes. (1) Use \eqref{eq:unread}, positivity of each $\Qr x$
and rational coordinates. (2) By \eqref{eq:frame-cycle} every $g_a$ lies in $\G\cap\units(M)$; apply
Lemma~\ref{lem:settings-dense}(2) with $m=1$ and Corollary~\ref{cor:dense-minimal}(1). (3) is
Proposition~\ref{prop:twelve-lift}. (4) follows from (2) and (7). (5) is Theorem~\ref{thm:lps} at $\rho=e/3$, and
(6) is Theorem~\ref{thm:tv} for the bound $d^2$ at $\rho=e/3$, by the conversions after Definition~\ref{def:lps}.
\end{proof}

\leannote{details}{\leandecl{submenu_no_finite_CPRealization}, \leandecl{proper_subalgebra_recorded_cp_model}; density: \leandecl{submenu_denseWordUnits}.}
By the same argument, if the tested atoms of a set of unsharp settings generate $\Alb$, then for all setting
coefficients $\pi_s>0$ and states $\rho$ the quasi-realizations $(\Alb,\rho,(W_a),\tr)$ of $p_\rho$ and
$(\Alb,\rho,(\Qr{f_a}),\tr)$ of $p^{\mathrm c}_\rho$ are Zariski-dense quasi-realizations on $\Alb$, also after ideal tests are added, so
neither function has a CP realization.

Suppose instead that there are no ideal tests and the tested atoms lie in a proper unital subalgebra.
Each simple ideal \cite[\S3.1, pp.~11--12]{BarnumGraydonWilce2020} has dimension below $27$, so
it is $\R$, mapped to $\C$, or covered by Theorems~\ref{thm:jvnw} and~\ref{thm:albert}.
Each self-adjoint letter operator preserves this subalgebra. Thus $p_\rho(w)$ pairs $\rho$ with
an element of it. Projecting $\rho$ orthogonally onto it leaves $p_\rho$ unchanged. The projection
has trace one and pairs nonnegatively with every square there.

For each ideal with unit $u$ and representation $\varphi$ of size $m$, use $(\tr u/m)\varphi(x)$
as initial block for its component $x$ of the projected state. This matches the Albert trace by
Proposition~\ref{prop:sizes}(1). Indeed distinct atoms $c,d$ in a frame of the ideal have equal
Albert trace, since $z^2=c+d$ with $c\jp z=d\jp z=z/2$ (Lemma~\ref{lem:sl2}) gives
$\tr c=\tf c{z^2}=\tf d{z^2}=\tr d$. With setting coefficients summing to one, the block sum
gives a normalized CP realization of $p_\rho$ for every state $\rho$.

\subsection{Every Hankel block factors through \texorpdfstring{$12\times12$}{12 by 12} positive semidefinite matrices}

One psd lift of the cone $\Om$ supplies factorizations for all the Hankel blocks of $\nlp$.

\begin{definition}\label{def:lift}
\begin{enumerate}[ref=\thetheorem(\arabic*),wide=0pt]
\item For a function on words $p$ and $s,t\ge0$, the \emph{Hankel block} $H_{s,t}(p)$ is the matrix
$(p(uv))_{u\in\Al^s,\,v\in\Al^t}$. Its \emph{complex psd rank} is the least $d$ for which there are positive
semidefinite $Q_u,R_v\in\Herm d\C$ with $p(uv)=\Tr(Q_uR_v)$ for all $u,v$.
\item A \emph{complex psd lift} of $\Om$ of size $k$ is a real subspace $S\subseteq\Herm k\C$ with a real-linear
$\chi\colon S\to\J$ such that $\chi(S\cap\{X\psd\})=\Om$. Real and quaternionic psd lifts are defined in the
same way with $\Herm k\R$ and $\Herm k\Hq$, where a quaternionic Hermitian $X$ is psd if
$\operatorname{Re}(v^*Xv)\ge0$ for all $v\in\Hq^k$.
\end{enumerate}
\end{definition}

A psd lift expresses $\Om$ as a linear image of a linear slice of the psd cone. It need not preserve
products. A psd factorization need not implement appending a letter by a CP map on the factors.

As each $W_a$ is self-adjoint for the trace form, $\nlp(uv)=\tf{W_u(e/3)}{\omega_v}$ with $\omega_v=W_{\bar v}e\in\Om$
and $\bar v$ the reversed word.

\leannote{details}{\leandecl{albertProjectedLiftTwelve}, \leandecl{twelveProjection_surjective}, \leandecl{twelve_dual_factor_literal_trace}, \leandecl{dyad_pairing_eq_norm}; Hankel blocks: \leandecl{FiniteMemoryTargets.record_cut}.}
\begin{proposition}\label{prop:twelve-lift}
Let $\Om$ be the cone of squares of $\Alb$ and $\nlp$ the nine-letter process of Definition~\ref{def:nine-letter}.
The cone $\Om$ has a complex psd lift of size $12$. More precisely, there are a real subspace $S\subseteq\Herm{12}\C$ and a linear surjection $\chi\colon S\to\Alb$ with
$\chi(S\cap\{X\psd\})=\Om$, and for each $z\in\Om$ a positive semidefinite $Q_z\in\Mat{12}$ with
$\Tr(Q_zX)=\tf z{\chi X}$ for all $X\in S$. Consequently, for all $s,t\ge0$ there are positive
semidefinite $Q_u,R_v\in\Mat{12}$ ($u\in\Al^s$, $v\in\Al^t$) with $\Tr(Q_uR_v)=\nlp(uv)$.
\end{proposition}

\begin{proof}
\emph{Octonion facts.} For $\alpha\in\Oc$ let $\operatorname{Re}\alpha=\langle\alpha,1\rangle$. The norm is
multiplicative, $\overline{\alpha\beta}=\bar\beta\bar\alpha$, and $\operatorname{Re}((\alpha\beta)\gamma)=
\operatorname{Re}(\alpha(\beta\gamma))$, written $\operatorname{Re}(\alpha\beta\gamma)$, is invariant under cyclic
permutations; these follow from the identities $\langle\alpha\beta,\gamma\rangle=\langle\beta,\bar\alpha\gamma\rangle
=\langle\alpha,\gamma\bar\beta\rangle$ of the octonion norm.

\emph{The pairing formula.} For $x\in\Oc^3$ let $xx^*$ be the Hermitian matrix with entries $x_k\bar x_l$. For
Hermitian $A,B$ the trace form is $\tf AB=\sum_{k,l}\operatorname{Re}(A_{kl}\overline{B_{kl}})$. Let $x_1$ and
$y_3$ be real and put $s_1=x_1y_1$, $s_2=\bar x_2y_2$, $s_3=y_3\bar x_3$. Then
\begin{equation}\label{eq:twelve-pairing}
  \tf{xx^*}{yy^*}=\sum_{k,l}\operatorname{Re}\bigl((x_k\bar x_l)(y_l\bar y_k)\bigr)
  =\sum_{k,l}\operatorname{Re}(s_k\bar s_l)=|x_1y_1+\bar x_2y_2+y_3\bar x_3|^2 .
\end{equation}
For $k=l$ both terms equal $|x_k|^2|y_k|^2$. For $k\ne l$ the pair of indices contains $1$
or $3$, so $x_1$ or $y_3$ factors out of both real parts. The remaining three octonions are related
by conjugation and cyclic permutation. For instance
$\operatorname{Re}((x_2\bar x_3)(y_3\bar y_2))=y_3\operatorname{Re}(\overline{y_2x_3\bar x_2})
=y_3\operatorname{Re}(\bar x_2y_2x_3)=\operatorname{Re}(s_2\bar s_3)$.

\emph{Complex coordinates.} Left multiplication by $i$ is orthogonal and squares to $-1$, so it makes $\Oc$ a
complex vector space of dimension $4$ whose Hermitian inner product has real part $\langle\cdot,\cdot\rangle$. Fix a
complex-linear isometry $\zeta\colon\Oc\to\C^4$, so $\zeta(i\alpha)=i\zeta(\alpha)$; for example
$\zeta(c,d)=(c_0+ic_1,\,c_2+ic_3,\,d_0+id_1,\,d_2-id_3)$ for $c=c_0+c_1i+c_2j+c_3k$ and $d=d_0+d_1i+d_2j+d_3k$.
Complete $e_0=1$, $e_1=i$ to an orthonormal basis $e_0,\dots,e_7$ of $\Oc$. For $\alpha=\sum_r\alpha_re_r$ put
$\hat\alpha=(\alpha_0+i\alpha_1,\alpha_2,\dots,\alpha_7)\in\C^{1\times7}$, and let $\Xi(\beta)\in\C^{7\times4}$ have the
rows $\zeta(\beta),\zeta(e_2\beta),\dots,\zeta(e_7\beta)$. Then
$\hat\alpha\,\Xi(\beta)=\zeta(\alpha_0\beta+\alpha_1i\beta+\sum_{r\ge2}\alpha_re_r\beta)=\zeta(\alpha\beta)$.

\emph{The matrices.} For $x,y\in\Oc^3$ with $x_1$ and $y_3$ real put, with $12=1+7+4$,
\[
\Lambda(x)=\bigl(x_1,\ \widehat{\bar x_2},\ \zeta(\bar x_3)\bigr)\in\C^{1\times12},\qquad
\Gamma(y)=\begin{pmatrix}\zeta(y_1)\\ \Xi(y_2)\\ y_3\,1_4\end{pmatrix}\in\C^{12\times4}.
\]
Then $\Lambda(x)\Gamma(y)=\zeta(x_1y_1+\bar x_2y_2+y_3\bar x_3)$, and as $\zeta$ is an isometry,
\eqref{eq:twelve-pairing} becomes
\begin{equation}\label{eq:twelve-gram}
  \Tr\bigl(\Lambda(x)^*\Lambda(x)\,\Gamma(y)\Gamma(y)^*\bigr)=\|\Lambda(x)\Gamma(y)\|^2=\tf{xx^*}{yy^*}.
\end{equation}

\emph{The lift.} Every atom has a form $xx^*$ with $x_1$ real and a form $yy^*$ with $y_3$ real
\cite[App.~A.4, eq.~(A.4)]{EarlierSeq}. Let $S$ be the real span of the $\Gamma(y)\Gamma(y)^*$ with $y_3$ real. If
$\sum_kt_k\Gamma(y_k)\Gamma(y_k)^*=0$, then \eqref{eq:twelve-gram} gives $\sum_kt_k\tf{xx^*}{y_ky_k^*}=0$ for every
$x$ with $x_1$ real. These $xx^*$ include all atoms, which span $\Alb$, so nondegeneracy of the trace form gives $\sum_kt_ky_ky_k^*=0$. Hence
$\chi(\Gamma(y)\Gamma(y)^*)=yy^*$ extends to a well-defined linear map $\chi\colon S\to\Alb$. It is onto, as its
image contains every atom, and by linearity
\begin{equation}\label{eq:twelve-dual}
  \Tr\bigl(\Lambda(x)^*\Lambda(x)\,X\bigr)=\tf{xx^*}{\chi X}\qquad(X\in S,\ x_1\in\R).
\end{equation}
For positive semidefinite $X\in S$ and every atom $xx^*$, \eqref{eq:twelve-dual} gives
$\tf{xx^*}{\chi X}=\Lambda(x)X\Lambda(x)^*\ge0$; as $\Om$ is self-dual and the conical hull of the atoms,
$\chi X\in\Om$. Conversely, $z\in\Om$ has a spectral decomposition $z=\sum_k\lambda_kp_k$ with $\lambda_k\ge0$ and
atoms $p_k=y_ky_k^*=x_kx_k^*$, $y_{k,3}$ and $x_{k,1}$ real. Then $\sum_k\lambda_k\Gamma(y_k)\Gamma(y_k)^*$ is a positive
semidefinite element of $S$ mapped to $z$, so $\chi(S\cap\{X\psd\})=\Om$, and
$Q_z=\sum_k\lambda_k\Lambda(x_k)^*\Lambda(x_k)$ is positive semidefinite with $\Tr(Q_zX)=\tf z{\chi X}$ on $S$ by
\eqref{eq:twelve-dual}.

\emph{Hankel blocks.} For each past word $u\in\Words$ take $Q_u=Q_{W_u(e/3)}$.
For each future word $v\in\Words$ choose a positive semidefinite $R_v\in S$ with
$\chi R_v=\omega_v$. These same matrices work at every pair of lengths, since
$\Tr(Q_uR_v)=\tf{W_u(e/3)}{\omega_v}=\nlp(uv)$ for all $u,v$.
\end{proof}

The pair $(S,\chi)$ is a complex psd lift of $\Om$ of size $12$ (Definition~\ref{def:lift}), the conic version of
\cite[Def.~2.1, p.~3]{GouveiaParriloThomas2013}. A psd lift of size $d$ needs $d^2\ge27$ by surjectivity. The
factorizations of all Hankel blocks come from this one lift of the whole cone, and still $\nlp$ has no CP
realization (Theorem~\ref{thm:C}(4)). For the analogous process bound see
\cite[Thm.~2, pp.~5--6]{RiechersElliott2025}.

\subsection{Why size twelve is necessary for the cone and for long Hankel blocks}\label{ss:twelve}

Proposition~\ref{prop:twelve-lift} gives a complex psd lift of $\Om$ of size $12$. Theorem~\ref{thm:twelve} shows
that none is smaller and that every Hankel block $H_{s,t}(\nlp)$ with $s$ and $t$ sufficiently large has complex psd
rank $12$.

The proof attaches psd matrices to the atoms and works near an atom where the psd elements of $S$ mapping to
atoms can be chosen smoothly. To pass from Hankel blocks to the cone, the proof takes limits of the matrix
factors. The states $\W u(e/3)/\nlp(u)$ and the elements $\omega_v$, scaled to trace one, are dense in the state space by
Lemma~\ref{lem:word-density} and reversal of the future words.

For $u\in\Oc$ write $\mathsf l_u$ and $\mathsf r_u$ for left and right
multiplication, and in $\Oc^2$ put $\mathcal L_m=\{(x,xm):x\in\Oc\}$ for $m\in\Oc$ and $\mathcal L_\infty=0\oplus\Oc$,
the octonionic lines through the origin of $\Oc^2$. Lemma~\ref{lem:spread} enters step~\ref{st:rank-one} of the proof
of Theorem~\ref{thm:twelve}: a lift of size $k$ whose psd preimages of atoms have rank one yields, after conjugating both coordinates, a real subspace
$W\subseteq\Oc^2$ of dimension at least $34-2k$ with a complex structure that preserves these lines, and the bound
$\dim W\le10$ then gives $k\ge12$.

\leannote{route}{\leandecl{FiniteMemoryTargets.spread_finrank_le_ten}. Lean compares coefficients of polynomials in $t$ in place of the limits, and bounds kernels of associators $[a,x,\cdot\,]$ by $4$ in place of the Cayley--Dickson step.}
\begin{lemma}\label{lem:spread}
Let $W\subseteq\Oc^2$ be a real subspace and $I\colon W\to W$ a real-linear map with $I^2=-1$ and
$I(W\cap\mathcal L)\subseteq\mathcal L$ for $\mathcal L=\mathcal L_\infty$ and every $\mathcal L_m$. Then $\dim W\le10$.
\end{lemma}

\begin{proof}
\emph{Overview.} If $\dim W\ge11$, maps built from the Moufang identity move $W$ to contain $(1,0)$ and $(0,1)$. Then $I$ is
left multiplication by some $a$ with $a^2=-1$, and the line conditions confine $W$ to $Q\times Q$, $Q$ a quaternion
subalgebra, or its first coordinates to $\R+\R a$; either way $\dim W\le10$.

Suppose $\dim W\ge11$, so that $W$ meets $\mathcal L_0$ and $\mathcal L_\infty$ in dimension at least $3$. Call
orthogonal maps $(A,B,C)$ of $\Oc$ a \emph{related triple} if $A(x)B(m)=C(xm)$ for all $x,m$. Then $A\oplus C$ maps
$\mathcal L_m$ onto $\mathcal L_{B(m)}$ and $\mathcal L_\infty$ onto itself, so $(A\oplus C)W$ with the conjugated $I$
satisfies the hypotheses. Related triples compose and invert. For a unit octonion $u$ the Moufang identity $(ux)(mu)=u(xm)u$
\cite[Prop.~1.4.1, eq.~(1.13), p.~9]{SpringerVeldkamp2000} gives the related triple $\tau_u=(\mathsf l_u,\mathsf r_u,\mathsf l_u\mathsf r_u)$, and
substituting $x=z\bar m$ for a unit octonion $m$ and multiplying on the right by $\overline{mu}=\bar u\bar m$ gives $(uzu)(\bar u\bar m)=u(z\bar m)$, the related triple $\sigma_u=(\mathsf l_u\mathsf r_u,\mathsf l_{\bar u},\mathsf l_u)$.
For unit octonions $h,w$ with $(h,0),(0,w)\in W$, $\tau_{\bar h}$ sends these vectors to
$(1,0),(0,w')$ for a unit $w'$. Choose $s$ with $\bar s^3=w'$ in a copy of $\C$ containing $w'$.
The composite $\sigma_s\tau_{\bar s^2}$ fixes $(1,0)$ and sends $(0,1)$ to $(0,w')$.
Applying its inverse puts both $(1,0)$ and $(0,1)$ in the transformed $W$.

Then $I(1,0)=(a,0)$ and $I(0,1)=(0,a')$, and $(1,1)\in W\cap\mathcal L_1$ gives $a'=a$. Let $(x,y)\in W$ and
$I(x,y)=(x',y')$. For real $t$ with $x+t\ne0$, $(x+t,y)\in\mathcal L_m$ with $m=(x+t)^{-1}y$, so
$y'=(x'+ta)\bigl((x+t)^{-1}y\bigr)$; letting $t\to\infty$ gives $y'=ay$. If $x\ne0$, the same applied to
$(x,y+t)\in\mathcal L_{x^{-1}(y+t)}$ gives $a(y+t)=x'\bigl(x^{-1}(y+t)\bigr)$, and the coefficient of $t$ gives
$x'x^{-1}=a$, so $x'=ax$; if $x=0$ then $x'=0$. Hence $I(x,y)=(ax,ay)$ on $W$, and $a^2=-1$.

Let $V=\{y:(0,y)\in W\}$, which contains $\C_a=\R+\R a$ and has dimension at least $3$. Let $(x,y)\in W$ with
$x\notin\C_a$, and let $Q$ be the quaternion subalgebra generated by $a$ and $x$. With $m=x^{-1}y$,
$I(x,y)\in\mathcal L_m$ says $(ax)m=ay=a(xm)$. In a Cayley--Dickson decomposition $\Oc=Q\oplus Q\ell'$ with the
product of \S\ref{sec:7} \cite[Prop.~1.5.1, eqs.~(1.22)--(1.24), pp.~11--12]{SpringerVeldkamp2000}, $(ax)m-a(xm)=(0,d(ax-xa))$ for $m=(c,d)$, and
$ax\ne xa$; so $m\in Q$ and $y\in Q$. Applying this to $(x,y+v)$, $v\in V$, gives $V\subseteq Q$. As
$\dim V>\dim\C_a$, $Q$ is generated by $a$ and $V$, independently of $x$. So either every first coordinate of $W$ lies
in $\C_a$ and $\dim W\le2+8$, or some $(x_0,y_0)\in W$ has $x_0\notin\C_a$; then for $(x,y)\in W$ one of $x$, $x+x_0$
lies outside $\C_a$, so $x,y\in Q$, and $W\subseteq Q\times Q$ has dimension at most $8$, a contradiction either way.
\end{proof}

The bound is attained. For $a\in\Oc$ with $a^2=-1$, the space $W=(\R+\R a)\times\Oc$ with $I(x,y)=(ax,ay)$ satisfies
the hypotheses: $I^2=-1$ and $I(W\cap\mathcal L_\infty)\subseteq\mathcal L_\infty$, and for $x=s+ta$ the left
alternative law gives $a(xm)=s\,am+t\,a(am)=s\,am+t\,a^2m=(ax)m$, so $I$ maps $W\cap\mathcal L_m$ into $\mathcal L_m$.

\leannote{route}{\leandecl{FiniteMemoryTargets.word_density}. For the $2\times2$ block $B$ of $M$, Lean proves boundedness of its powers and infinite order. The $(2,1)$ entry of $(16B)^n$ is odd for every $n\ge1$.}
\begin{lemma}\label{lem:word-density}
The states $W_u(e/3)/\nlp(u)$, $u\in\Words$, are dense in the state space of $\Alb$.
\end{lemma}

\begin{proof}
\emph{Overview.} The operators $g_a$ of \eqref{eq:letter-exp} generate a subgroup dense in $\G$ in the Euclidean topology. The powers of one commutator are dense in
a circle group. The closure has a nonzero Lie algebra normalized by $\G$, and $\g$ is simple.
The orbit of $e/3$ meets every ray of $\Omo$.

By \eqref{eq:frame-cycle}, $g_{(s,0)}^{-1}=g_{(s,1)}g_{(s,2)}$ and cyclically, so the semigroup $\Gamma_0$ generated by
the $g_a$ is a group, each element a positive multiple of some $W_u$. Let $\mathfrak l$ be the Lie algebra of its
Euclidean closure $\overline{\Gamma_0}\subseteq\G$. For $M\in\GL_3(\R)$, $\psi(M)X=MXM^{\mathsf T}$
defines a homomorphism into $\GL(\Alb)$, since real entries associate with octonions,
and expanding $\Qr F=2\Lm F^2-\Lm{F^2}$ gives $\psi(1+c)=\Qr{e+c}$ for a real idempotent $c$. In the orthonormal basis
$e_2$, $f=(3,0,4)/5$, $(4,0,-3)/5$ of $\R^3$, $1+c_{0,1}=\diag(2,1,1)$ and $1+c_{1,1}=1+vv^{\mathsf T}$ with
$v=(e_2+f)/\sqrt2$, and their commutator $M$ is $\bigl(\begin{smallmatrix}7/8&3/8\\-3/16&17/16\end{smallmatrix}\bigr)\oplus1$.
Its block has determinant $1$ and trace $31/16<2$, so its eigenvalues are a conjugate pair on the unit circle.
Their sum $31/16$ is not an algebraic integer, so they cannot be roots of unity. Hence the powers of $M$ are dense in a circle group. As $\psi(M)$ is the
commutator of $g_{(0,1)}$ and $g_{(1,1)}$, and $\psi(M')=1$ only for $M'=\pm1$, $\mathfrak l\ne0$.

The normalizer of
$\mathfrak l$ in $\GL(\Alb)$ is real algebraic and contains $\Gamma_0$, hence $\G$ (Lemma~\ref{lem:settings-dense}(2)), so
$\mathfrak l$ is a nonzero ideal of $\g$, which is the simple algebra $\mathfrak e_{6(-26)}$
\cite[\S1.2, type~5, p.~123; \S4, Case~5, pp.~137--138]{Satake1972}. Thus $\overline{\Gamma_0}=\G$. For $x=\sum_i\lambda_ic_i\in\Omo$ and
$y=\frac12\sum_i\log(\lambda_i)c_i$, $\exp(2\Lm y)e=x$ (Lemma~\ref{lem:weights}), and $\exp(2\Lm y)$ is a positive
multiple of $\exp(2\Lm{y_0})\in\G$; so $\G(e/3)$ meets every ray of $\Omo$, and the normalized $\Gamma_0(e/3)$ are dense.
\end{proof}

\leannote{route}{(1) \leandecl{FiniteMemoryTargets.complex_lift_least_twelve}. (2) \leandecl{FiniteMemoryTargets.cut_psd_rank_twelve}. The formal proof differs by step: \ref{st:factors} Riesz extension in place of the bipolar theorem; \ref{st:regular} semialgebraic choice and generic analyticity; \ref{st:hessian} the Hessian as a second-order limit along rays; \ref{st:spinors} an explicit model on the exterior algebra of $\C^5$, with an elementary bound on spaces of decomposable $2$-vectors and a Clifford-algebra bound on the common kernel; \ref{st:rows}--\ref{st:codim} the inequalities by linear algebra, polynomial curves and tangent spaces; \ref{st:cuts} $\Sigma+\varepsilon1$ in place of compressing to the range of $\Sigma$.}
\begin{theorem}\label{thm:twelve}
\begin{enumerate}
\item The least size of a complex psd lift of $\Om$ is $12$.
\item For some $n_0$ and all $s,t\ge n_0$ the Hankel block $H_{s,t}(\nlp)=(\nlp(uv))_{u\in\Al^s,v\in\Al^t}$ has complex psd rank $12$.
\end{enumerate}
\end{theorem}

\emph{Why twelve.} Take a lift of size $k$, and suppose that the psd element of $S$ mapped to an atom $p$, chosen
smoothly near $p$, has rank one, with range a line $P\subseteq\C^k$. Moving $p$ moves $P$, and to first order this is
an injective real-linear map $D$ from the $16$-dimensional tangent space $\Oc^2$ of the atoms at $p$ into
$\mathrm{Hom}_\C(P,P^\perp)\cong\C^{k-1}$ (step~\ref{st:hessian}). Its image $E$ has real dimension $16$, and its complex
span has dimension $16-h$ with $h=\dim_\C(E\cap iE)$, so $k-1\ge16-h$. On $D^{-1}(E\cap iE)$, of real dimension $2h$,
multiplication by $i$ gives a complex structure that preserves the octonionic lines after conjugating both coordinates (step~\ref{st:rank-one}), so
$2h\le10$ by Lemma~\ref{lem:spread} and $k\ge1+16-5=12$. Steps~\ref{st:spinors}--\ref{st:codim} treat psd elements of
higher rank.

\begin{proof}
\begin{enumerate}[label=\emph{Step \arabic*.},ref=\arabic*,leftmargin=0pt,itemindent=*]
\item\label{st:factors} \emph{Factors.} Let $(S,\chi)$ have size $k$. Some finite sum $X_0$ of psd elements of $S$ has
range $W_0$ containing the range of every psd element of $S$; restricting to the elements of $S$ supported on $W_0$
gives a lift of size at most $k$ with a positive definite element; assume this. If restrictions to $S$ of $\Tr(B_i\,\cdot)$, $B_i\psd$, converge, then $\Tr(B_iX_0)$ and so $\Tr B_i$ are
bounded; hence these restrictions form a closed cone, whose dual in $S$ is $S\cap\{X\psd\}$. For an atom $q$ the
functional $X\mapsto\tf q{\chi X}$ is nonnegative there, as $\Om$ is self-dual, so the bipolar theorem gives
$B_q\psd$ with $\Tr(B_qX)=\tf q{\chi X}$ on $S$, the cone factorization of
\cite[Thm.~2.4, p.~4]{GouveiaParriloThomas2013}. If $\tf pq=0$ and $X\in S$ is psd with $\chi X=p$, then $B_qX=0$.

\item\label{st:regular} \emph{A regular point.} The pairs $(p,X)$ with $p$ an atom, $X\in S$ psd and $\chi X=p$ form a
semialgebraic set projecting onto the $16$-dimensional manifold of atoms. Semialgebraic choice gives a section $p\mapsto\sigma(p)$.
By semialgebraic cell decomposition there is a nonempty open patch on which $\sigma$ is smooth and the matrices
$\sigma(p)$ have constant rank $j\ge1$ \cite[Thm.~4.1, pp.~61--62; \S2.3.2, pp.~34--38]{Coste2002}. Fix $p$ there. Automorphisms of $\Alb$ preserve $\Om$ and $\tf\cdot\cdot$ and act transitively
on atoms \cite[\S5.8(ii), p.~153]{SpringerVeldkamp2000}; composing $\chi$ with one, $p=E_{11}$. Put $P=\im\sigma(p)$ and $N=P^\perp\subseteq\C^k$. Near $p$, $\im\sigma$ is the graph of a smooth
$Z$ with values in $\mathrm{Hom}_\C(P,N)$ and $Z(p)=0$, and $\sigma=[1;Z]\,C\,[1;Z]^*$ with $C$ smooth and positive
definite on $P$. Atoms near $p$ are $p'=vv^*/|v|^2$ with $v=(1,x,y)$, $(x,y)\in\Oc^2$ \cite[Week~163, p.~90]{BaezFindsIV}. Those orthogonal to $p$
are $q=ww^*/|w|^2$ with $w=(0,u,b)$, $b$ real \cite[App.~A.4]{EarlierSeq}. Let $D(x,y)=dZ(x,y)\,C(p)^{1/2}$, the
derivative at $(x,y)=0$.

\item\label{st:hessian} \emph{Hessian.} Fix $q\perp p$. By step~\ref{st:factors}, $B_q=0\oplus\beta_q$ on $P\oplus N$,
so $\tf{p'}q=\Tr(\sigma(p')B_q)=\|\beta_q^{1/2}ZC^{1/2}\|^2$. By the pairing formula~\eqref{eq:twelve-pairing} the same trace product is $|\bar xu+b\bar y|^2/\bigl((1+|x|^2+|y|^2)(|u|^2+b^2)\bigr)$.
Comparing second-order terms at $(x,y)=0$, with $T_q(x,y)=\bar xu+b\bar y$,
\begin{equation}\label{eq:twelve-hessian}
\|\beta_q^{1/2}D(x,y)\|^2=\frac{|T_q(x,y)|^2}{|u|^2+b^2}=\|\pi_q(x,y)\|^2 ,
\end{equation}
where $\pi_q$ is the orthogonal projection of $\Oc^2=\R^{16}$ onto $(\ker T_q)^\perp$; the last equality holds because
$T_q^*z=(u\bar z,b\bar z)$ and so $T_qT_q^*=|u|^2+b^2$ by alternativity. Moreover $1-2\pi_q=\gamma(\mathbf n_q)$, where
$\gamma(t,m)=\bigl(\begin{smallmatrix}t&\mathsf l_m\\\mathsf l_{\bar m}&-t\end{smallmatrix}\bigr)$ for
$(t,m)\in\R\oplus\Oc=\R^9$ satisfies $\gamma(\mathbf n)^2=|\mathbf n|^2$, and
$\mathbf n_q=(b^2-|u|^2,-2bu)/(|u|^2+b^2)$ runs over all of $S^8$. Thus $\ker T_q=\ker(1-\gamma(\mathbf n_q))$ is
$8$-dimensional, and taking $(u,b)=(1,0),(0,1)$ in \eqref{eq:twelve-hessian} gives injectivity of $D$.

\item\label{st:rank-one} \emph{Rank one.} Let $j=1$, so $N\cong\C^{k-1}$, and let $E=\im D$, of real dimension $16$.
Put $W=D^{-1}(E\cap iE)$,
of dimension at least $32-2(k-1)$, and $I=D^{-1}iD$ on $W$. As $\|\beta_q^{1/2}iD(w)\|=\|\beta_q^{1/2}D(w)\|$,
\eqref{eq:twelve-hessian} gives $|T_q(Iw)|=|T_q(w)|$ for $w\in W$, so $I$ maps $W\cap\ker T_q$ into $\ker T_q$. Conjugating both coordinates maps the $\ker T_q$ onto all $\mathcal L_{-u/b}$ ($b\ne0$) and $\mathcal L_\infty$. Lemma~\ref{lem:spread} gives $34-2k\le10$, so $k\ge12$.

\item\label{st:spinors} \emph{Spinors.} Suppose $j=\dim_\C P\ge2$. The derivative $D$ now takes values
in matrices with $j$ columns and $k-j$ rows. To bound $k$ from below, count how many independent
rows \eqref{eq:twelve-hessian} requires. Its kernels $\ker(1-\gamma(\mathbf n_q))$ lead to
the following spinor calculation.

For $n=(n_0,\mathbf n)\in\C^{10}$ with $(n,n)=n_0^2-\mathbf n\cdot\mathbf n$,
extend $\gamma$ complex-linearly; then
$\bigl(\begin{smallmatrix}0&n_0+\gamma(\mathbf n)\\n_0-\gamma(\mathbf n)&0\end{smallmatrix}\bigr)$ squares to
$(n,n)$, so $\C^{32}$ is the spin module of $\C^{10}$ and its second summand $\Delta=\C^{16}$ is a half-spin module of
$\mathrm{Spin}(10,\C)$, with $n\cdot s=(n_0+\gamma(\mathbf n))s$. By the Clifford relation the annihilator
$\mathrm{Ann}(s)=\{n:n\cdot s=0\}$ of $s\ne0$ is totally isotropic (the form vanishes on it). A spinor $s\ne0$ is \emph{pure} if
$\dim\mathrm{Ann}(s)=5$.

The count uses four facts about these kernels.
(i) If $s\ne0$ is not pure, $\dim\mathrm{Ann}(s)=1$
\cite[arXiv v1, p.~5, paragraph before eq.~(3)]{LiuManivel2025}.
(ii) There is a quadratic map $\vartheta\colon\Delta\to\C^{10}$ with
$\vartheta(s)\cdot s=0$ that vanishes exactly on the pure spinors and $0$
\cite[arXiv v1, p.~5, eq.~(3); p.~9, proof of Lemma~4.1; p.~35, proof of Prop.~6.11]{LiuManivel2025}.
(iii) A projective linear space of pure spinors has dimension at most $4$
\cite[arXiv v2, Thm.~3.17, p.~11]{Kuznetsov2018}.

(iv) In $\Delta$ the common kernel of a totally isotropic subspace of dimension $m\le4$ has
dimension $2^{4-m}$. By Witt's theorem it may be taken spanned by $e_1,\dots,e_m$ in a maximal
isotropic $\mathcal E=\langle e_1,\dots,e_5\rangle$, acting by exterior multiplication on the even
or odd part of $\wedge\mathcal E$ \cite[Ch.~III, pp.~70--71]{Chevalley1954}. The common kernel
is $e_1\wedge\dots\wedge e_m\wedge(\wedge\mathcal E)$ of that parity.

\item\label{st:rows} \emph{Rows.} Extend $D$ complex-linearly to $\C^{16}$. A row of $D(s)$,
or a linear combination of rows given by $\eta\in N^*$, acts on $v\in P$ by
\[
   \eta(D(s)v)=\xi_\eta(v)^{\mathsf T}s,\qquad
   \xi_\eta\in\mathrm{Hom}_\C(P,\Delta).
\]
Here the pairing is bilinear. The space $R$ of all these maps $\xi_\eta$ has dimension
$\varrho\le\dim N^*=k-j$. It suffices to prove $j+\varrho\ge12$.

For a null direction $[n]$ on the quadric $\mathcal Q\subset\mathbb P(\C^{10})$ let
$R_n$ consist of the rows $\xi\in R$ with $n\cdot\xi(v)=0$ for all $v\in P$.
First take $n=(1,\mathbf n_q)$ for an atom $q\perp p$. In orthonormal bases $(e_i)$ of $N$ and
$(v_l)$ of $P$ take $\eta_i=\langle e_i,\beta_q^{1/2}\,\cdot\,\rangle$.
Then $\phi_{il}(w)=\xi_{\eta_i}(v_l)^{\mathsf T}w$ are the entries of $\beta_q^{1/2}D(w)$, so
\[
   \sum_{i,l}|\phi_{il}(w)|^2=\|\pi_qw\|^2\qquad(w\in\R^{16})
\]
by \eqref{eq:twelve-hessian}. The forms vanish on $\ker(1-\gamma(\mathbf n_q))$.
Since $\gamma(\mathbf n_q)$ is a real symmetric involution
($\mathsf l_m^{\mathsf T}=\mathsf l_{\bar m}$), their coefficient vectors lie in
$\ker(1+\gamma(\mathbf n_q))$. Thus the rows $\xi_{\eta_i}$ belong to $R_n$.

On the real $8$-space $\im\pi_q$ the forms together are injective, so at least four are
complex-linearly independent. As $\mathbf n_q$ runs over $S^8$, this gives
\[
  (\spadesuit)\qquad
  \dim_\C\Span\{\xi(v):\xi\in R_n,\ v\in P\}\ge4
  \quad\text{for every real }[n]\in\mathcal Q .
\]

\emph{Counting pairs.} The quadric $\mathcal Q$ is irreducible of dimension $8$ and its real
points are Zariski dense. On a nonempty Zariski-open set $U\subseteq\mathcal Q$ the defining
equations of $R_n$ have constant rank. The spaces $R_n$ there form a vector bundle of rank
$\alpha\ge1$, since $U$ contains a real point. Consider the pairs
\[
   ([n],[\xi]),\qquad [n]\in U,\quad [\xi]\in\mathbb P(R_n).
\]
Counting by direction gives an irreducible family of dimension $8+(\alpha-1)$.
Let $Y\subseteq\mathbb P(R)$ be the closure of its image under projection onto $[\xi]$,
also irreducible.

Counting by row instead uses the common annihilator
$\mathrm{Ann}(\xi)=\{n:n\cdot\xi(v)=0\ \text{for all }v\in P\}$.
Let $\nu$ be its minimum dimension on $Y$. The minimum holds on a dense open set, where the
equations in $n$ have maximal rank. This open set meets the image, whose rows have
nonzero annihilators. Thus $1\le\nu\le5$ by total isotropy. Over this set each fibre lies in
$\mathbb P(\mathrm{Ann}(\xi))$ of dimension $\nu-1$. Thus
\[
   8+(\alpha-1)\le\dim Y+(\nu-1),\qquad
   8+\alpha-\nu\le\dim Y\le\varrho-1.
\]
Every row in $Y$ has at least $\nu$ independent annihilators. By (iv) its rank is at most
$4,2,1$ when $\nu\ge2,3,4$, respectively, taking just four annihilators if $\nu=5$.

\item\label{st:codim} \emph{Codimension at least two.} When $\alpha,\nu\ge2$, the upper bound on
$\dim Y$ improves to $\varrho-3$. Indeed each nonzero value $\xi(v)$ for $[\xi]\in Y$ is pure
by (i), since its annihilator contains $\mathrm{Ann}(\xi)$. The quadrics
$\vartheta(\xi(v))$ thus vanish on $Y$. To exclude codimensions zero and one it will suffice
to examine these quadrics for one fixed $v$.

\emph{Choosing $v$.} Write $R_n(v)=\{\xi(v):\xi\in R_n\}$ and first fix a real $[n]\in U$.
Suppose $\dim R_n(v)\le1$ for every $v$. Choose $v$ with $R_n(v)\ne0$.
Since $\dim R_n=\alpha\ge2$, some nonzero $\xi\in R_n$ vanishes at $v$.
For every $w$ with $\xi(w)\ne0$, both $R_n(w)$ and $R_n(v+w)$ are the line through $\xi(w)$.
Subtracting the two values of each row shows that this line contains $R_n(v)$, hence equals it.
Such $w$ are dense in $P$, so all values lie on that one line, contradicting $(\spadesuit)$.
Thus some $v$ gives dimension at least two. Fix it. A nonzero minor keeps
$\dim R_n(v)\ge2$ on a nonempty open $U_1\subseteq U$.

\emph{Counting values.} Let $H\subseteq R$ be the linear span of the rows representing points of $Y$.
The values $H(v)$ cannot all be pure or zero. Otherwise count the pairs
\[
    ([n],[s])\in\mathcal Q\times\mathbb P(H(v)),\qquad n\cdot s=0 .
\]
For each $[n]\in U_1$ the possible values include $\mathbb P(R_n(v))$, of dimension at least
one. This gives dimension at least $8+1$. Counting by value gives at most $4+4$,
since $\dim\mathbb P(H(v))\le4$ by (iii) and the directions killing a pure $s$ form the
projective $4$-space $\mathbb P(\mathrm{Ann}(s))$.

\emph{Excluding a hypersurface.} Thus $\vartheta(\xi(v))$ vanishes on $Y$ but not identically
on $H$, by (ii). In particular $Y$ is not a projective linear space, excluding both
$\mathbb P(R)$ and its hyperplanes. If $Y$ were a hypersurface of higher degree,
its irreducible equation $f$ would divide every component of $\vartheta(\xi(v))$ on $R$.
As these are quadrics and some component is nonzero, $\deg f=2$ and
$\vartheta(\xi(v))=f(\xi)n_*$ for a fixed $n_*\ne0$.

By (ii), $n_*\cdot\xi(v)=0$ wherever $f(\xi)\ne0$, hence throughout $R$.
For any $[n]\in U_1$ take $0\ne s\in R_n(v)$. Both $n$ and $n_*$ belong to the totally
isotropic $\mathrm{Ann}(s)$, so $(n_*,n)=0$. This is impossible since $U_1$ is dense
in the quadric, which spans $\mathbb P(\C^{10})$. Thus $\dim Y\le\varrho-3$.

\item\label{st:cases} \emph{The size bound.} Step~\ref{st:rank-one} settles $j=1$.
For $j\ge2$ the two counts give
\[
  k\ge j+\varrho,\qquad
  \varrho\ge 9+\alpha-\nu
  \quad\text{with $9$ replaced by $11$ if $\alpha,\nu\ge2$.}
\]
At a real point of $U$ the $\alpha$ rows of a basis of $R_n$ must together supply four
independent values by $(\spadesuit)$.

If $\alpha=1$, the single row has rank at least four. Its domain $P$ has dimension $j$,
so $j\ge4$. Three independent annihilators would limit its rank to two by (iv), so $\nu\le2$.
Thus $\varrho\ge8$ and $k\ge4+8$.

If $\alpha\ge2$, it suffices to get $\varrho\ge10$. For $\nu=1$ this follows at once.
For $\nu\ge2$ the improved count gives it as soon as $\nu\le\alpha+1$.
This holds for $\nu\le3$. For $\nu\ge4$ every row has rank at most one by (iv), so the
four independent values require $\alpha\ge4$, and $\nu\le5$.
Thus $k\ge2+10$ in this case. Together with Proposition~\ref{prop:twelve-lift} this proves~(1).

\item\label{st:cuts} \emph{Hankel blocks.} Summing factors over the first past letter
(stationarity) or the last future letter (normalization) cannot increase their size.
Thus if one diagonal block $H_{n_0,n_0}(\nlp)$ has complex psd rank $12$, so do all blocks
with $s,t\ge n_0$ by Proposition~\ref{prop:twelve-lift}. Suppose instead that every diagonal
block admits factors of size $11$.

\emph{Bounded factors.} For the block $(n,n)$ choose psd factors $A_u,B_v$ of size $11$.
Compress to the range of $\Sigma=\sum_v B_v$, which supports each $B_v$. Conjugate $A_u$
by $\Sigma^{1/2}$ and $B_v$ by $\Sigma^{-1/2}$ there, then pad with zeros.
This preserves the pairings and gives $0\preceq B_v\preceq1$ and
$\Tr A_u=\sum_v\nlp(uv)=\nlp(u)>0$, since each $W_a$ maps $\Omo$ into itself.
For $|u|,|v|\le n$ put
\[
  A^n_u=\sum_{|w|=n-|u|}A_{wu},\qquad B^n_v=\sum_{|w|=n-|v|}B_{vw}.
\]
Again by stationarity and normalization, $\Tr(A^n_uB^n_v)=\nlp(uv)$ and
$\Tr A^n_u=\nlp(u)$. Also $0\preceq B^n_v\preceq1$.

\emph{One lift for all words.} A diagonal subsequence gives psd $A_u,B_v\in\Herm{11}\C$
for all words, with $\Tr A_u=\nlp(u)$ and
\[
  \Tr(A_uB_v)=\nlp(uv)=\tf{W_u(e/3)}{\omega_v},\qquad
  \omega_v=W_{\bar v}e=3W_{\bar v}(e/3).
\]
By minimality (Theorem~\ref{thm:C}(2)) both families on the right span $\Alb$.
Any linear relation among the $A_u$, paired with every $B_v$, therefore holds among
the $W_u(e/3)$. This gives a linear surjection $\chi$ from their matrix span
$S=\Span_\R\{A_u\}$ onto $\Alb$, with $\chi A_u=W_u(e/3)$.

For the image of the psd cone, use Euclidean density twice. For psd $X\in S$,
$\tf{\chi X}{\omega_v}=\Tr(XB_v)\ge0$. The future vectors $\omega_v/\tr\omega_v$
are dense in the state space by word reversal and Lemma~\ref{lem:word-density}, so
self-duality gives $\chi X\in\Om$. Conversely each state is a limit of normalized past
states $W_{u_i}(e/3)/\nlp(u_i)$. A subsequence of the trace-one matrices
$A_{u_i}/\nlp(u_i)$ converges to a psd preimage of that state in $S$. Rescaling gives all
of $\Om$, so $(S,\chi)$ is a lift of size $11$, contradicting~(1).
\qedhere
\end{enumerate}
\end{proof}

\subsection{No locally purified state of bounded bond dimension reproduces the process}\label{sec:8}

A locally purified state (LPS) here has positive semidefinite boundary matrices and a CP map for each letter at each
site, between matrix spaces whose sizes, the bond dimensions, may vary from site to site. A CP realization of
dimension $d$ is the special case with every bond dimension equal to $d$, final matrix $1$, and the same letter maps
at every site.

For a state $\rho$ put $\nlpr\rho(w)=\tr(\W w\rho)$, a process by \eqref{eq:unread}.

An LPS may choose all its maps, boundary matrices and bond dimensions anew for each length.
Suppose one bound on the bond dimensions sufficed for every length, even allowing a different
start state $\rho$ each time. A two-sided limit would reproduce $\nlp$ at every position
(Lemma~\ref{lem:two-sided}). Recurrence would then give an intertwining semigroup with target
$\Alb$. Its projected units lying in $\G$ would include all $g_a^6$ and hence be Zariski
dense there (Lemmas~\ref{lem:recurrent-semigroup} and~\ref{lem:uniform-length}).
Corollary~\ref{cor:albert-semigroup} excludes this. Thus at some length the bound fails
for every start state, giving Theorems~\ref{thm:lps} and~\ref{thm:tv}.

\begin{definition}\label{def:lps}
Let $\nu$ be a real function on $\Al^L$ and $D_0,\dots,D_L\ge1$ integers, the \emph{bond dimensions}.
\begin{enumerate}[ref=\thetheorem(\arabic*),wide=0pt]
\item \emph{Open boundary.} A \emph{locally purified state} (LPS) with these bond dimensions, in CP form, consists of positive
semidefinite \emph{boundary matrices} $x\in\Mat{D_0}$, $z\in\Mat{D_L}$ and CP maps $K_{i,a}:\Mat{D_{i-1}}\to\Mat{D_i}$; it \emph{reproduces}
$\nu$ if $\nu(a_1\cdots a_L)=\Tr(z\,K_{L,a_L}\circ\cdots\circ K_{1,a_1}(x))$ for all words, and is \emph{normalized} if
$\Tr x=1$, $z=1$ and each $\sum_aK_{i,a}$ is trace preserving. An LPS in \emph{Kraus form}
\cite[eqs.~(4)--(5), p.~2]{DeLasCuevas2013}\,\cite[eq.~(5), p.~3]{Glasser2019} is matrices
$A_{i,a,\alpha}\in\C^{D_i\times D_{i-1}}$, $\alpha$ in a finite set depending on $i$, $B\in\C^{D_0\times l}$ and
$C\in\C^{r\times D_L}$, reproducing $\nu$ if $\nu(w)=\sum_{\beta,\alpha,\gamma}|(CA_{L,a_L,\alpha_L}\cdots A_{1,a_1,\alpha_1}B)_{\gamma\beta}|^2$.
\item \emph{Periodic boundary.} A \emph{periodic LPS} \cite[eq.~(2), p.~1, translation invariant]{DeLasCuevas2016} has
$D_0=D_L$ and reproduces $\nu$ if $\nu(w)=\sum_\alpha|\Tr(A_{L,a_L,\alpha_L}\cdots A_{1,a_1,\alpha_1})|^2$.
\item The function $\nu$ \emph{has a purification of bond dimension at most $d$} if, for some bond dimensions in
$[1,d]$, an LPS in one of these three forms reproduces it. For $\nu\ge0$ the \emph{puri-rank} $D_{\min}(\nu)$ is the
least $d$ such that an LPS in CP form with all bond dimensions at most $d$ reproduces $\nu$.
\end{enumerate}
\end{definition}

\leannote{details}{\leandecl{toPositiveEndChain_reproduces}, \leandecl{toOpenLPS_reproduces}, \leandecl{chainFits_sq}, \leandecl{exists_uniform_normalizedFit}.}%
$D_{\min}(\nu)$ is the open-boundary complex puri-rank \cite[p.~4 and Table~1]{Glasser2019}, as the CP and Kraus forms convert
on the same bond dimensions \cite[arXiv v1, Def.~4 and eq.~(7), p.~9]{Srinivasan2020}. Cutting open a periodic LPS of
bond dimensions at most $d$ gives an LPS in CP form with bond dimensions at most $d^2$
\cite[p.~4, before eq.~(12)]{YaukLiuCirac2026}. Explicitly, an LPS in Kraus form gives the CP form
$x=BB^*$, $K_{i,a}(X)=\sum_\alpha A_{i,a,\alpha}XA_{i,a,\alpha}^*$, $z=C^*C$ on the same bond dimensions. Below,
an LPS is in CP form unless stated otherwise. Theorem~\ref{thm:lps} concerns purifications in any of the three
forms, and its proof passes to LPS in CP form with the bound $d^2$; Theorem~\ref{thm:tv} is stated for LPS in CP form.

\leannote{details}{\leandecl{nineLetter_uniform_variation} at squared bond dimension.}
\begin{theorem}\label{thm:lps}
For every $d\ge1$ there is $L_0$ such that for every state $\rho$ of $\Alb$ and every $L\ge L_0$ the
length-$L$ marginal of $\nlpr\rho$ has no purification of bond dimension at most $d$. In particular the puri-rank of
these marginals tends to infinity with $L$.
\end{theorem}

\leannote{details}{\leandecl{nineLetter_uniform_variation}.}
\begin{theorem}\label{thm:tv}
For every $d\ge1$ there are $k\ge1$ and $0<\delta<1$ such that for every $L\ge1$, every state $\rho$ of
$\Alb$ and every probability distribution $\nu$ on $\Al^L$ reproduced by an LPS with bond dimensions at most
$d$, $\TV(\nlpr\rho|_{\Al^L},\nu)\ge1-(1-\delta^2)^{\lfloor L/k\rfloor/2}$, where $\TV(P,Q)=\frac12\sum_x|P(x)-Q(x)|$.
In particular the distance tends to $1$ even if $\rho$ and the LPS are chosen anew for each $L$.
\end{theorem}

A total variation distance near one means that some set of words has probability near one under $\nlpr\rho$ and
near zero under $\nu$. The bound $d$ is fixed, $k$ and $\delta$ depend only on $d$, and the bound holds uniformly in
the state $\rho$. The theorem gives no rate at which the bond dimension must grow with $L$ (Section~\ref{sec:open}).

Douglas and Mghirbi \cite[Prop.~8.3, Lemma~10.4 and Cor.~10.5]{DouglasMghirbi2026} exhibit processes with unbounded psd rank across cuts that are exponentially separated in total variation from generators of every fixed quantum dimension. In their examples, omitting one letter between successive blocks makes the retained blocks independent. Here the bound is uniform over starting states, so the proof uses consecutive blocks.

Depolarizing the updates at a fixed rate gives a different process, which has a finite nonnegative realization
(\S\ref{sec:open}), so its marginals of every length are reproduced by LPS of one bounded bond dimension.
Theorem~\ref{thm:tv} then says that its length-$L$ marginals lie at total variation distance tending to one from those of $\nlp$.

For an LPS write $\Phi^{(i)}_v=K_{i+t,a_t}\circ\dots\circ K_{i+1,a_1}$ for the word $v=a_1\cdots a_t$
read from position $i$, with $\Phi^{(i)}_\emptyword=1$. For a normalized LPS write $\upsilon_i=\sum_{|y|=i}\Phi^{(0)}_y(x)$ for the state at position
$i$, and $\mathsf E^{(i)}_v=(\Phi^{(i)}_v)^*(1)$ for the effect of $v$ at position $i$, where ${}^*$ is the adjoint for
the trace pairing.

\begin{definition}\label{def:two-sided}
A \emph{two-sided normalized LPS} of bond dimension $d$ is a family of density matrices $\upsilon_i\in\Mat d$ and CP
maps $K_{i,a}\colon\Mat d\to\Mat d$, $i\in\mathbb Z$, with each $\sum_aK_{i,a}$ trace preserving and
$\upsilon_i=\sum_aK_{i,a}(\upsilon_{i-1})$. It \emph{reproduces $\nlp$ at every position} if
$\Tr\Phi^{(i)}_v(\upsilon_i)=\nlp(v)$ for all $i$ and all words $v$.
\end{definition}

\leannote{route}{(1) \leandecl{chainFits_prefix}, which normalizes first and then truncates with end $1$; (2) \leandecl{exists_normalized_same_bonds}, \leandecl{exists_uniform_normalizedFit}.}
\begin{lemma}\label{lem:normalize}
Let an LPS with bond dimensions at most $d$ reproduce a probability distribution $\nu$ on $\Al^L$.
\textup{(1)} For $L'\le L$, the marginal of $\nu$ on its first $L'$ letters is reproduced by a normalized LPS with
bond dimensions at most $d$.
\textup{(2)} Some normalized LPS with all bond dimensions equal to $d$ reproduces $\nu$.
\end{lemma}

\begin{proof}
(1) Keep the start and the first $L'$ maps, and replace $z$ by $\sum_{|v|=L-L'}(\Phi^{(L')}_v)^*(z)$. By the definition
of the adjoint, this LPS, with the first $L'+1$ bond dimensions, reproduces the marginal of $\nu$ on the first $L'$
letters. Part~(2), applied to it, gives a normalized LPS.

(2) Put $\mathsf E_L=z$ and $\mathsf E_{i-1}=\sum_aK_{i,a}^*(\mathsf E_i)$, let
$\Pi_i$ be the support projection of $\mathsf E_i$, and $\mathsf E_i^{+1/2}$ the inverse of $\mathsf E_i^{1/2}$ on its
support, extended by $0$. For a Kraus operator $A$ of $K_{i,a}$, $A^*\mathsf E_iA\le\mathsf E_{i-1}$, so
$\mathsf E_i^{1/2}A(1-\Pi_{i-1})=0$ and $\mathsf E_i^{1/2}K_{i,a}(X)\mathsf E_i^{1/2}$ depends only on $\Pi_{i-1}X\Pi_{i-1}$. Set
$x'=\mathsf E_0^{1/2}x\mathsf E_0^{1/2}$, $z'=1$ and
\[
K'_{i,a}(X)=\mathsf E_i^{1/2}K_{i,a}\bigl(\mathsf E_{i-1}^{+1/2}X\mathsf E_{i-1}^{+1/2}\bigr)\mathsf E_i^{1/2}
+\tfrac1{|\Al|D_i}\Tr\bigl((1-\Pi_{i-1})X\bigr)\,1 .
\]
Then $\sum_aK'^*_{i,a}(1)=\Pi_{i-1}+(1-\Pi_{i-1})=1$ and $\Tr x'=\sum_w\nu(w)=1$. By induction on the length, the
image of $x'$ under the first $t$ maps $K'$ is $\mathsf E_t^{1/2}Z\mathsf E_t^{1/2}$, with $Z$ the image of $x$ under the
first $t$ maps $K$; it is supported in $\Pi_t$, so the second term of the next map vanishes on it. At $t=L$ this gives
$\Tr(z\,Z)$, so the new LPS reproduces $\nu$. Finally embed each $\Mat{D_i}$ in $\Mat d$ as a corner by an isometry
$\iota_i\colon\C^{D_i}\to\C^d$ and use $\iota_iK'_{i,a}(\iota_{i-1}^*X\iota_{i-1})\iota_i^*
+\tfrac1{|\Al|d}\Tr((1-\iota_{i-1}\iota_{i-1}^*)X)\,1$.
\end{proof}

\leannote{route}{\leandecl{twoSidedSet_compact}, \leandecl{exists_recurrentTwoSided}, \leandecl{unread_tendsto_tracial}, \leandecl{nineLetter_tracial_stream_of_fits}, \leandecl{compact_chainComparators}, \leandecl{chainFits_prefix}, \leandecl{twoSidedSet_nonempty}. The printed proof takes a two-sided limit directly. In Lean, compactness of the sets of LPS reproducing each length, with restriction to prefixes, gives one start state whose marginals of every length are reproduced. The lemma for that fixed start gives a normalized LPS on the nonnegative positions that reproduces $\nlp$ at every position, which extends to all integer positions.}
\begin{lemma}\label{lem:two-sided}
Let $d\ge1$. If for every $L$ some state $\rho_L$ has the length-$L$ marginal of $\nlpr{\rho_L}$ reproduced by an
LPS with bond dimensions at most $d$, then some two-sided normalized LPS of bond dimension $d$ reproduces $\nlp$ at
every position.
\end{lemma}

\begin{proof}
\emph{Mixing.} In \eqref{eq:unread} each $P_s$ projects onto the span of frame $s$.
The diagonal space $\im P_0$ meets $\im P_1=\Span\{e,X,X^2\}$ only in $\R e$.
Indeed $X^2$ has rows $(9,0,12)$, $(0,25,0)$, $(12,0,16)$, so a diagonal
$\gamma_0e+\gamma_1X+\gamma_2X^2$ has $3\gamma_1=0$ at $(1,2)$ and $12\gamma_2=0$ at $(1,3)$.
By \eqref{eq:unread}, $\Ws=\tfrac56\,1+\tfrac1{18}\sum_s P_s$ is
self-adjoint with $\Ws e=e$ and acts on the traceless subspace $e^\perp$ with spectrum in $[\tfrac56,1]$; the value
$1$ would need a vector fixed by every $P_s$, hence in $\R e\cap e^\perp=0$. So $\|\Ws|_{e^\perp}\|=\theta<1$ and
$\|\Ws^n\rho-e/3\|\le\theta^n\|\rho-e/3\|$, uniformly over states $\rho$. As $\sum_a\W a=\Ws$ preserves the
trace, $\sum_{|y|=n}\nlpr\rho(yv)=\nlpr{\Ws^n\rho}(v)$.

\emph{Limit.} For each $L$ take, by Lemma~\ref{lem:normalize}(2), a normalized LPS of bond dimension $d$ for the
length-$2L$ marginal of $\nlpr{\rho_{2L}}$, and shift its positions by $-L$. By normalization and the last identity,
position $i$ of the shifted LPS has $\Tr\Phi^{(i)}_v(\upsilon_i)=\nlpr{\Ws^{i+L}\rho_{2L}}(v)$ whenever $|i|\le L$ and
$i+|v|\le L$. Density matrices form a compact set, and so do the $9$-tuples of CP maps
with trace-preserving sum. Indeed, their Choi matrices $[K_{i,a}(E_{kl})]_{k,l}$ are positive
semidefinite with total trace $d$, and the conditions are closed.
Extending the LPS arbitrarily outside their positions, a diagonal subsequence converges
at every position and site. The limit is a two-sided normalized LPS of
bond dimension $d$, and by
the mixing estimate $\Tr\Phi^{(i)}_v(\upsilon_i)=\nlpr{e/3}(v)=\nlp(v)$ for all $i$ and $v$.
\end{proof}

\leannote{route}{\leandecl{exists_albert_recurrentSemigroup_of_stream}, \leandecl{exists_nineLetter_recurrentSemigroup_of_stream}, \leandecl{exists_recurrentCutSupport_in_minimal}, \leandecl{exists_maximalRecurrent}, \leandecl{exists_paddedCP_limit_of_padding}, \leandecl{cutAdjoint_drop_complement}, \leandecl{exists_traceGaugeDatum_of_future}, \leandecl{allIntertwiners}; the printed datum is a congruence of the Lean one.}
\begin{lemma}\label{lem:recurrent-semigroup}
If some two-sided normalized LPS of bond dimension $d$ reproduces $\nlp$ at every position, then there is an intertwining semigroup
(Definition~\ref{def:intertwining}) with target $\Alb$ whose image contains $\W w^\sharp$ for every word $w$
whose length is a positive multiple of $6$.
\end{lemma}

\begin{proof}
The adjoint $\W w^\sharp$ acts on future effects by prefixing $w$ to the future word.
In an LPS this changes the position at which the effect is evaluated. For $|w|$ divisible by six,
extend $w$ by six-letter words acting as scalars until the shifted LPS is close to the original one.

\emph{A recurrent LPS.} In the product topology, the set $\mathcal C$ of two-sided normalized
LPS of bond dimension $d$ reproducing $\nlp$ at every position is nonempty, compact and
metrizable by the proof of Lemma~\ref{lem:two-sided}. The shift $\mathrm{sh}$ by six sites maps
$\mathcal C$ continuously into itself. By Zorn's lemma and compactness there is a
minimal nonempty closed $\mathcal M\subseteq\mathcal C$ with $\mathrm{sh}\mathcal M\subseteq\mathcal M$. For
$C\in\mathcal M$ the set of limits of subsequences of $(\mathrm{sh}^nC)_{n\ge1}$ is nonempty, closed and
$\mathrm{sh}$-invariant, hence equals $\mathcal M$; so $C$ is recurrent, a limit of its own shifts. Let $\varkappa$ be the largest rank of the
state at position $0$ over $\mathcal M$, attained at $C$, and let $\mathrm{sh}^{n_j}C\to C$ with $n_j\to\infty$. The state $\upsilon_{6n_j}$ of $C$ is the state at position $0$ of
$\mathrm{sh}^{n_j}C\in\mathcal M$, so its rank is at most $\varkappa$ and, by lower semicontinuity of rank, eventually at least $\varkappa$. Spectral projections
are continuous across the gap below the least positive eigenvalue of $\upsilon_0$, so the support projections
$\Pi_j$ of $\upsilon_{6n_j}$ converge to that of $\upsilon_0$. Fix an isometry $\iota\colon\C^{\varkappa}\to\C^d$ onto the support of
$\upsilon_0$ and put $\iota_j=\Pi_j\iota(\iota^*\Pi_j\iota)^{-1/2}$, isometries onto the supports of $\upsilon_{6n_j}$
with $\iota_j\to\iota$.

\needspace{6\baselineskip}
\emph{The quotient datum.} Each $W_a$ is self-adjoint, so the Albert effect for a future word $v$ is
$\omega_v=\W v^\sharp e=\W{\bar v}e$, with $\bar v$ the reversed word. Thus $\omega_{yv}=\W y^\sharp\omega_v$ for the trace-form
adjoint $\W y^\sharp$. Compress the LPS effects to the support of $\upsilon_0$ and scale them
so that their traces agree with those of the Albert effects. With
$\Xi=(3\iota^*\upsilon_0\iota)^{1/2}\succ0$, put
\[
  F_v=\Xi\iota^*\mathsf E^{(0)}_v\iota\Xi,\qquad
  \Tr F_v=3\Tr(\upsilon_0\mathsf E^{(0)}_v)=3\nlp(v)=\tr\omega_v .
\]
For a past word $y$ of length $s$, the unnormalized state $\mathsf P_y=\Phi^{(-s)}_y(\upsilon_{-s})$
satisfies $\mathsf P_y\le\upsilon_0$, so it is supported on $\im\iota$. Hence
\[
  \Tr\bigl((\Xi^{-1}\iota^*\mathsf P_y\iota\Xi^{-1})F_v\bigr)
  =\Tr(\mathsf P_y\mathsf E^{(0)}_v)=\nlp(yv)=\tf{\W y(e/3)}{\omega_v}.
\]
Since $\W y(e/3)$ spans $\Alb$ as $y$ varies (minimality in Theorem~\ref{thm:C}(2)),
every linear relation among the $F_v$ holds among the $\omega_v$. Thus
$\varpi(F_v)=\omega_v$ defines a linear map from $\reach_0=\Span_\R\{F_v\}$ onto $\Alb$,
as the $\omega_v$ span too. The $F_v$ are psd and $Y=F_\emptyword=\Xi^2$ is positive definite,
so $(\reach_0,Y,\varpi,\tr)$ is a quotient datum of size $\varkappa$.

\emph{Padded words.} By \eqref{eq:frame-cycle} the word $\mathsf z=((0,0)(0,1)(0,2))^2$
has $\W{\mathsf z}=1458^{-2}\,1$. Fix $w$ with $|w|=6N_w>0$. For $n_j>N_w$ put
\[
  y_j=w\mathsf z^{n_j-N_w},\qquad
  \W{y_j}=\lambda_j\W w,\qquad \lambda_j=1458^{-2(n_j-N_w)} .
\]
Thus $y_j$ ends at the recurrent position $6n_j$. Write $\Phi_j=\Phi^{(0)}_{y_j}$.
For each Kraus operator $A$ of $\Phi_j$,
$A\upsilon_0 A^*\preceq\Phi_j(\upsilon_0)\preceq\upsilon_{6n_j}$, so $A$ sends
$\im\iota$ into $\im\iota_j$. Consequently
$\iota^*\Phi_j^*(\Pi_j Z\Pi_j)\iota=\iota^*\Phi_j^*(Z)\iota$.

\emph{Returning to position zero.} The effects $F_{v,j}=\Xi\iota_j^*\mathsf E^{(6n_j)}_v\iota_j\Xi$
converge to $F_v$ by recurrence and $\iota_j\to\iota$. To prepend $y_j$ and divide out the
padding factor, use the CP map on $\Mat{\varkappa}$ given by
\[
 T_j(Z)=\lambda_j^{-1}\Xi\iota^*\Phi_j^*(\iota_j\Xi^{-1}Z\Xi^{-1}\iota_j^*)\iota\Xi .
\]
At $F_{v,j}$ the middle projections $\iota_j\iota_j^*=\Pi_j$ drop out by the support
calculation. Since $\Phi_j^*(\mathsf E^{(6n_j)}_v)=\mathsf E^{(0)}_{y_jv}$, this gives
\[
  T_j(F_{v,j})=\lambda_j^{-1}F_{y_jv}\in\reach_0,\qquad
  \varpi(T_j(F_{v,j}))=\lambda_j^{-1}\omega_{y_jv}=\W w^\sharp\omega_v .
\]

Taking $v=\emptyword$ gives $F_{v,j}=Y$ and $\Tr T_j(Y)=3\lambda_j^{-1}\nlp(y_j)=3\nlp(w)$.
By the estimate for arbitrary CP maps in the proof of Lemma~\ref{lem:support},
$\|T_j\|\le\|T_j(1)\|\le\Tr T_j(Y)/\lambda_{\min}(Y)$. Pass to a subsequence converging to a CP map $T_w$.
For each $v$ the displayed identities pass to the limit since $\reach_0$ is closed and
$\varpi$ continuous. As the $F_v$ span $\reach_0$, this gives
$T_w\reach_0\subseteq\reach_0$ and $\varpi\circ T_w=\W w^\sharp\circ\varpi$ on $\reach_0$.

\emph{The semigroup.} The pairs $(T,g)$ with $T$ CP on $\Mat{\varkappa}$, $T\reach_0\subseteq\reach_0$ and $\varpi\circ T=g\circ\varpi$
on $\reach_0$ form a closed submonoid containing every $(T_w,\W w^\sharp)$.
This intertwining semigroup is closed under positive scalar multiples, since
replacing $(T,g)$ by $(cT,cg)$ for $c>0$ preserves all three conditions.
\end{proof}

\leannote{route}{\leandecl{exists_uniformExclusionHorizon}, \leandecl{no_nineLetter_paddedSemigroup}, \leandecl{nineLetterExponentUnit_pow_six_mem_units}; Lean excludes each start separately and takes a common length by compactness.}
\begin{lemma}\label{lem:uniform-length}
For every $d\ge1$ there is $k\ge1$ such that for no state $\rho$ is the length-$k$ marginal of $\nlpr\rho$
reproduced by an LPS with bond dimensions at most $d$.
\end{lemma}

\begin{proof}
Otherwise the hypothesis of Lemma~\ref{lem:two-sided} holds, and Lemmas~\ref{lem:two-sided}
and~\ref{lem:recurrent-semigroup} give an intertwining semigroup $\cS$ with target $\Alb$.
Use the semigroup constructed at the end of the proof of Lemma~\ref{lem:recurrent-semigroup},
whose image is closed under positive multiples. For a letter $a=(s,i)$ with $\{i,i',i''\}=\{0,1,2\}$,
\eqref{eq:letter-exp} and \eqref{eq:frame-cycle} give $\W{a^6}^\sharp=\kappa^6g_a^6$ and
$\W{((s,i')(s,i''))^6}^\sharp=\kappa^{12}g_a^{-6}$, as the $g_{(s,\cdot)}$ are self-adjoint and commute. So
$g_a^{\pm6}$ lie in the image, and $g_a^6$ lies in the subgroup $\G\cap\units(\cS)$ of $\G$. By
Lemma~\ref{lem:settings-dense}(2) with $m=6$, $\G\subseteq\Zcl{\G\cap\units(\cS)}$, against
Corollary~\ref{cor:albert-semigroup}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lps}]
Take $L_0$ from Lemma~\ref{lem:uniform-length} for the bound $d^2$.
A purification of bond dimension at most $d$ gives an LPS in CP form with bond dimensions at most
$d^2$ by the conversions above. For $L\ge L_0$ such an LPS for the length-$L$ marginal of $\nlpr\rho$
would give one for its length-$L_0$ marginal by Lemma~\ref{lem:normalize}(1), contradicting the choice
of $L_0$. Hence the puri-rank is larger than $d$ for $L\ge L_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tv}]
A uniform gap on one segment of $k$ letters bounds the Bhattacharyya coefficient away from one.
The same bound holds after conditioning on any prefix of positive probability under both laws.
Each new segment therefore reduces the upper bound by the same factor.

For probability distributions $\nu_1,\nu_2$ on a finite set, the Bhattacharyya coefficient is
$\mathrm{BC}(\nu_1,\nu_2)=\sum_x\sqrt{\nu_1(x)\nu_2(x)}$. Then $\TV\ge1-\mathrm{BC}$, as $\TV=1-\sum_x\min(\nu_1(x),\nu_2(x))$, and $\TV^2\le1-\mathrm{BC}^2$ by
the Cauchy--Schwarz inequality applied to $\TV=\frac12\sum_x|\sqrt{\nu_1}-\sqrt{\nu_2}|(\sqrt{\nu_1}+\sqrt{\nu_2})$.

\emph{Gap on one segment.} Take $k$ from Lemma~\ref{lem:uniform-length} for the bound $d$. The length-$k$ marginals of the $\nlpr\rho$ form
a compact set $\mathfrak P$. By Lemma~\ref{lem:normalize}(2), the probability distributions on $\Al^k$ reproduced by
LPS with bond dimensions at most $d$ are those reproduced by normalized LPS of bond dimension $d$, a compact set
$\mathfrak Q$. The two sets are disjoint, so $\TV$ has a positive minimum $\delta_0$ on $\mathfrak P\times\mathfrak Q$.
Put $\delta=\min(\delta_0,\tfrac12)$; then $\mathrm{BC}\le\sqrt{1-\delta^2}$ on $\mathfrak P\times\mathfrak Q$.

\emph{Segments.} Let $n=\lfloor L/k\rfloor$ and let $\nu_1,\nu_2$ be the marginals of $\nlpr\rho|_{\Al^L}$ and $\nu$ on the
first $nk$ letters; marginalization does not increase $\TV$. For a prefix $y$ of $t<n$ segments with
$\nu_1(y)\nu_2(y)>0$, the conditional distribution of the next segment under $\nu_1$ is the length-$k$ marginal of $\nlpr{\rho'}$ with
$\rho'=\W y\rho/\tr(\W y\rho)$, in $\mathfrak P$. By Lemma~\ref{lem:normalize}(2) take a normalized LPS of bond dimension $d$ for $\nu$.
Summing over all letters after the next segment preserves trace. Under $\nu_2$ this segment therefore uses start $\Phi^{(0)}_y(x)/\nu_2(y)$, sites $tk+1,\dots,(t+1)k$
and final matrix $1$, so its law lies in $\mathfrak Q$. Writing $b_t$ for the Bhattacharyya coefficient of the marginals on the first $t$ segments,
\[
b_{t+1}=\sum_y\sqrt{\nu_1(y)\nu_2(y)}\;\mathrm{BC}\bigl(\nu_1(\cdot\mid y),\nu_2(\cdot\mid y)\bigr)\le\sqrt{1-\delta^2}\,b_t ,
\]
the sum running over prefixes with $\nu_1(y)\nu_2(y)>0$. Hence $b_n\le b_0(1-\delta^2)^{n/2}=(1-\delta^2)^{n/2}$ and
$\TV(\nlpr\rho|_{\Al^L},\nu)\ge\TV(\nu_1,\nu_2)\ge1-(1-\delta^2)^{n/2}$.
\end{proof}

\subsection{Unrecorded settings give nonnegative realizations}

With strictly positive setting coefficients, a set of unsharp settings whose tested atoms generate $\Alb$ gives a
function $p_\rho$ with no CP realization (Theorem~\ref{thm:C} and the paragraph after its proof). For the nine-letter process
and for generating sets of unsharp binary tests with positive setting probabilities, recording only the outcome
sums the letter operators over the settings. Every composition of two resulting operators sends every state into the
interior of $\Om$. This gives a polyhedral cone containing the state space and invariant under each of these sums. Its
generators, scaled to trace one, index the coordinates of a finite nonnegative realization.

\leannote{formal}{(a) \leandecl{averagedBinaryLetter_atom_not_ray}, \leandecl{averagedBinaryLetter_twoStep_interior}; (b) \leandecl{sum_quadratic_atom_not_ray}; composition: \leandecl{twoStep_interior_of_noRays}, \leandecl{pairing_pos_of_noRays}; common orthogonal atom: \leandecl{exists_common_orthogonal_atom}.}
\begin{lemma}\label{lem:two-letter}
Let $c_1,\dots,c_n$ be atoms of $\Alb$, $\pi_s>0$, $f_s=\alpha_se+\beta_sc_s$ and $\widetilde W=\sum_s\pi_s\Qr{f_s}$,
in one of the following two cases. \textup{(a)} The $c_s$ generate $\Alb$ as a unital Jordan algebra, $\sum_s\pi_s=1$,
and for strengths $q_s>1$ and one outcome $o\in\{+,-\}$ each $f_s$ is $f_{(s,o)}$, where
$f_{(s,+)}=(1+q_s^2)^{-1/2}(e+(q_s-1)c_s)$ and $f_{(s,-)}=(1+q_s^2)^{-1/2}(q_se-(q_s-1)c_s)$. \textup{(b)} $n=3$,
$\alpha_s=\beta_s=1$, the $\pi_s$ are equal, the $c_s$ are pairwise distinct with pairwise nonzero trace products, and
no atom $z$ has $\tf z{c_s}=0$ for all $s$. Then $\widetilde W$ maps no atom to a multiple of an atom. In case
\textup{(a)}, if $\widetilde W'$ is the map of case \textup{(a)} for the same $c_s$, $q_s$ and $\pi_s$ and either
outcome, then $\widetilde W'\widetilde W$ maps every state into $\Omo$. Finally, let $\widetilde V$ and $\widetilde V'$ be
linear maps of $\Alb$ that are self-adjoint for the trace form, map $\Om$ into $\Om$, have positive trace on
$\Om\setminus\{0\}$, and map no atom to a multiple of an atom. Then $\widetilde V'\widetilde V$ maps every state into $\Omo$.
\end{lemma}

\begin{proof}
In case (a), $\alpha_s$ and $\alpha_s+\beta_s$ are $(1+q_s^2)^{-1/2}$ and $q_s(1+q_s^2)^{-1/2}$ in some order, and
$\beta_s=\pm(q_s-1)(1+q_s^2)^{-1/2}$. So in both cases $\alpha_s>0$, $\alpha_s+\beta_s>0$ and $\beta_s\ne0$.
Take $\J=\Alb$. For an atom $p$ the Peirce spaces $\J(p,1)=\R p$, $\J(p,\tfrac12)$ and $\J(p,0)$ are the
eigenspaces of $\Lm p$, mutually orthogonal for the trace form as $\Lm p$ is
self-adjoint; write $\|x\|^2=\tf xx$. As $e\in\R p\oplus\J(p,0)$, $\J(p,\tfrac12)$ is traceless. By
Lemma~\ref{lem:jordan-facts}(1), $\exp(t\Lm p)=e^{t/3}\exp(t\Lm{p-e/3})$ maps $\Om$ into itself; it acts by $e^t$,
$e^{t/2}$, $1$ on the Peirce spaces, and as $t\to-\infty$ it tends to the orthogonal projection onto $\J(p,0)$,
which therefore maps $\Om$ into $\Om$. Likewise $\Qr f$ for $f=\alpha e+\beta c$ as above acts by the distinct positive
numbers $(\alpha+\beta)^2$, $\alpha(\alpha+\beta)$, $\alpha^2$ on the Peirce spaces of $c$ and is a positive multiple of
some $\exp(t\Lm{c})$, so it is a self-adjoint linear bijection mapping $\Om$ into $\Om$. On these spaces
$\Qr c$ acts by $1,0,0$, so $\Qr cx=\tf cx\,c$ and $\Qr f=\alpha^2+2\alpha\beta\Lm c+\beta^2\Qr c$.

\emph{Two atoms.} Let $p,q$ be atoms, $\lambda=\tf pq$, and $q=\lambda p+q_{1/2}+q_0$ the Peirce decomposition of
$q$ for $p$. From $\tf pq=\tf p{q^2}=\tf{p\jp q}q=\lambda^2+\tfrac12\|q_{1/2}\|^2$ and $1=\|q\|^2=\lambda^2+
\|q_{1/2}\|^2+\|q_0\|^2$ follow $\|q_{1/2}\|^2=2\lambda(1-\lambda)$ and $\|q_0\|^2=(1-\lambda)^2$, while
$\tr q_0=1-\lambda$. Hence $0\le\lambda\le1$, and $\lambda=1$ forces $q=p$. If $\lambda=0$, then $q\in\J(p,0)$, that
is, $p\jp q=0$. If $\lambda<1$, the eigenvalues $\mu_i\ge0$ of $q_0\in\Om$ satisfy $\sum_i\mu_i=1-\lambda$ and
$\sum_i\mu_i^2=(1-\lambda)^2$, so $q_0=(1-\lambda)d$ for an atom $d$ with $d\jp p=0$. Then $z=e-p-d$ is an idempotent of trace one, hence an atom,
with $z\jp p=0$ and $\tf zq=\tf z{q_0}=0$, hence also $z\jp q=0$. So two distinct atoms have a common orthogonal atom.
Consequently, for $y\in\Om$ and an atom $q$, $\tf{e-q}y=0$ implies $y\in\R_{\ge0}q$: in a spectral
decomposition $y=\sum_k\mu_kd_k$ each $\tf{e-q}{d_k}=1-\tf q{d_k}$ is nonnegative and vanishes only for $d_k=q$.
Two elements of $\Om$ have nonnegative trace product, and $0\le y\le tq$ in the order of $\Om$ forces $y\in\R_{\ge0}q$.

\emph{Positive pairings.} If $x,y\in\Om$ are nonzero and neither is a multiple of an atom, then $\tf xy>0$.
Indeed, $x$ has eigenvalues $\nu_1,\nu_2>0$ on orthogonal atoms $d_1,d_2$, so $\tf xy=0$ gives
$\tf{d_1+d_2}y=0$. As $d_1+d_2=e-d_3$ for an atom $d_3$, $y$ would be a multiple of $d_3$.

\emph{No atom goes to a multiple of an atom.} Suppose $\widetilde Wp=tq$ for atoms $p,q$. Each $\pi_s\Qr{f_s}p$ lies between $0$ and $tq$, and is nonzero,
so $\Qr{f_s}p=t_sq$ with $t_s>0$. If $q=p$, then $p$ is an eigenvector of $\Qr{f_s}$ and lies in one Peirce space of
$c_s$; as $\J(c_s,\tfrac12)$ is traceless, $p=c_s$ or $p\jp c_s=0$. Under (a) all $c_s$ lie in
$\R p\oplus\J(p,0)$, a unital subalgebra by the Peirce multiplication rules \cite[Ch.~IV]{FarautKoranyi1994} and proper
since $\J(p,\tfrac12)\ne0$ (Lemma~\ref{lem:jordan-facts}(2)). Under (b) at most one $c_s$ equals $p$ and the others
have trace product $0$ with $p$, which contradicts the nonzero trace products if one $c_s$ equals $p$ and the
assumption on $z=p$ otherwise. If $q\ne p$, let $z$ be a common orthogonal atom of $p$ and $q$. Then
\begin{align*}
0=t_s\tf zq=\tf z{\Qr{f_s}p}&=\alpha_s^2\tf zp+2\alpha_s\beta_s\tf{z\jp p}{c_s}+\beta_s^2\tf{c_s}p\tf{c_s}z\\
&=\beta_s^2\tf{c_s}p\tf{c_s}z .
\end{align*}
If $\tf{c_s}p=0$, then $p\in\J(c_s,0)$ and $\Qr{f_s}p=\alpha_s^2p$ is not a multiple of $q$. So $\tf{c_s}z=0$ for
every $s$. Under (b) this is excluded. Under (a) every $c_s$ lies in the proper unital subalgebra
$\R z\oplus\J(z,0)$, against generation.

\emph{Two letters.} Let $x\in\Om\setminus\{0\}$. Then $\tr\widetilde Vx>0$, so $\widetilde Vx\ne0$. Suppose $\widetilde Vx$
were a multiple of an atom $q$. A positive eigenvalue $\nu$ of $x$, on an atom $d_1$, gives $x\ge\nu d_1$. Then
$0\le\widetilde Vd_1\le\nu^{-1}\widetilde Vx$ and $\widetilde Vd_1\ne0$, so $\widetilde Vd_1$ would be a positive
multiple of $q$, against the hypothesis on $\widetilde V$. For every atom $p$, $\widetilde V'p$ is a nonzero element of
$\Om$ and not a multiple of an atom, so $\tf p{\widetilde V'\widetilde Vx}=\tf{\widetilde V'p}{\widetilde Vx}>0$ by the
positive pairings. The eigenvalues $\tf{d_k}{\widetilde V'\widetilde Vx}$ of $\widetilde V'\widetilde Vx$ are
therefore positive, and $\widetilde V'\widetilde Vx\in\Omo$. In case (a), $\widetilde W$ and $\widetilde W'$ are
self-adjoint and map $\Om$ into $\Om$, and for $x\in\Om\setminus\{0\}$ each $\Qr{f_s}x$ is a nonzero element of $\Om$, so
$\tr\widetilde Wx>0$ and $\tr\widetilde W'x>0$. By the previous step, $\widetilde V=\widetilde W$ and
$\widetilde V'=\widetilde W'$ satisfy the hypotheses.
\end{proof}

About the $f_s$, the proof of Lemma~\ref{lem:two-letter} uses only $\alpha_s>0$, $\alpha_s+\beta_s>0$ and $\beta_s\ne0$;
in case (a) it uses only that the $c_s$ generate $\Alb$, and in case (b) only $n\ge2$ and the conditions on the atoms.
The argument given for case (a) in the last step shows that every such map satisfies the hypotheses on
$\widetilde V$. The proof therefore gives the following general statement, which is not used later and is not
formalized beyond the two cases of Lemma~\ref{lem:two-letter}. Let $c_1,\dots,c_n$
be atoms of $\Alb$, $\pi_s>0$, and $f_s=\alpha_se+\beta_sc_s$ with $\alpha_s>0$, $\alpha_s+\beta_s>0$ and
$\beta_s\ne0$. Put $\widetilde W=\sum_s\pi_s\Qr{f_s}$, and assume that the $c_s$ generate $\Alb$ as a unital Jordan
algebra, or that $n\ge2$, the $c_s$ are pairwise distinct with pairwise nonzero trace products, and no atom $z$ has
$\tf z{c_s}=0$ for all $s$. Then $\widetilde W$ maps no atom to a multiple of an atom, and for another map
$\widetilde W'$ of this kind $\widetilde W'\widetilde W$ maps $\Om\setminus\{0\}$ into $\Omo$.

\leannote{route}{(1) \leandecl{nineLetter_erased_classical}, via \leandecl{erased_noOrth}; (2) \leandecl{hidden_generating_classical}, \leandecl{hidden_generating_diagonalCP}.}
If only the outcome is recorded, the process has a finite nonnegative realization, and the same matrices serve for
every start state; only the initial probability vector depends on the state.

\begin{proposition}\label{prop:erased}%
\textup{(1)} Put $M_i=\sum_sW_{(s,i)}$ for $i\in\{0,1,2\}$. There are $n\ge1$ and nonnegative
$T_0,T_1,T_2\in\R^{n\times n}$, whose sum has all column sums one, such that for every state $\rho$ some probability
vector $x_\rho\in\R^n$ satisfies $\tr(M_{i_k}\cdots M_{i_1}\rho)=\mathbf 1^{\mathsf T}T_{i_k}\cdots T_{i_1}x_\rho$ for all
words. \textup{(2)} The same holds, with $T_\pm$ and $\widetilde W_o=\sum_s\pi_s\Qr{f_{(s,o)}}$ in place of $T_i$ and
$M_i$, for unsharp binary tests of atoms $c_1,\dots,c_m$ that generate $\Alb$, strengths $q_s>1$ and probabilities
$\pi_s>0$ with $\sum_s\pi_s=1$, recording only the outcome $o\in\{+,-\}$; this function has a normalized CP
realization of dimension $n$ with maps $K_\pm(X)=\operatorname{diag}\big(T_\pm(X_{11},\dots,X_{nn})^{\mathsf T}\big)$ independent of $\rho$.
\end{proposition}

\begin{proof}
\emph{Products of two operators.} In (2), $f_{(s,+)}=(1+q_s^2)^{-1/2}(e+(q_s-1)c_s)$ and $f_{(s,-)}=(1+q_s^2)^{-1/2}(q_se-(q_s-1)c_s)$
meet the conditions of Lemma~\ref{lem:two-letter}, with (a). In (1), $M_i=\tfrac1{18}\sum_s\Qr{e+c_{s,i}}$ has
$\alpha_s=\beta_s=1$, and (b) holds. The atoms are $c_{0,i}=E_{i+1,i+1}$,
$c_{1,0}=e-X^2/25$, $c_{1,1}=(X^2+5X)/50$, $c_{1,2}=(X^2-5X)/50$, $c_{2,0}=e-Y^2/9$, $c_{2,1}=(Y^2+3Y)/18$ and
$c_{2,2}=(Y^2-3Y)/18$, with $X^2$ having rows $(9,0,12)$, $(0,25,0)$, $(12,0,16)$ and $Y^2$ rows $(5,2j\ell,4k)$,
$(-2j\ell,8,-2i\ell)$, $(-4k,2i\ell,5)$. The trace products $\tf{c_{0,i}}{c_{1,i}}$, $\tf{c_{0,i}}{c_{2,i}}$,
$\tf{c_{1,i}}{c_{2,i}}$ are $\tfrac{16}{25},\tfrac49,\tfrac49$ for $i=0$, then $\tfrac12,\tfrac49,\tfrac{13}{36}$ for $i=1$,
and $\tfrac8{25},\tfrac5{18},\tfrac{13}{36}$ for $i=2$. They lie in $(0,1)$, so the three atoms are distinct with
nonzero trace products. For $i=0,1,2$ the determinant (the product of the eigenvalues) of $\sum_sc_{s,i}$ is
$\tfrac1{25}$, $\tfrac5{36}$ and $\tfrac{197}{900}$, respectively. Each sum lies in $\Om$, so all its eigenvalues are positive and it lies in $\Omo$; an atom
$z$ with $\tf z{c_{s,i}}=0$ for all $s$ would give $\tf z{\sum_sc_{s,i}}=0$, which is impossible. Each $\Qr{e+c}$ with $c$ an atom is self-adjoint and maps $\Om$ into $\Om$, and
$\tr\Qr{e+c}x=\tf{(e+c)^2}x=\tf{e+3c}x\ge\tr x$ for $x\in\Om$; so the $M_i$ satisfy the hypotheses on $\widetilde V$ in
Lemma~\ref{lem:two-letter}.

\emph{An invariant polyhedral cone.} In either case write $M_a$ for the one-letter maps.
On the state space $B$ each $M_a$ has positive output trace and each $M_bM_a$ takes values
in $\Omo$. These finitely many strict conditions hold in a common neighbourhood of $B$.
By compactness choose a polytope $P$ in the trace-one hyperplane containing $B$ and lying
in that neighbourhood. Write $K$ for the cone generated by $P$.

Adjoin the one-letter images to form $K+\sum_a M_aK$. Each $M_b$ sends the first summand
into $M_bK$ and all other summands back into $K$, since $M_bM_aK\subseteq\Om\subseteq K$.
This polyhedral cone contains every state and has generators of positive trace.
Normalize them to trace one and express each letter image in these generators. The resulting nonnegative matrices have
a column-stochastic sum because the sum of the letter operators preserves trace
\cite[arXiv v1, Def.~5 and Thm.~6, pp.~5--6]{MonrasWinter2016}.
In (2), start from $\operatorname{diag}(x_\rho)$. The Kraus operators
$\sqrt{(T_o)_{ij}}\,E_{ij}$, with $E_{ij}$ the matrix units, give $K_o$.
The column sums make $K_++K_-$ trace preserving.
\end{proof}

\leannote{formal}{\leandecl{disclose_leastBond}, \leandecl{disclose_chainFits_iff}; the resulting divergence for $\nlp$: \leandecl{nineLetter_disclosure_leastBond_tendsto}.}%
Recording the full letter at only some sites leaves the puri-rank unchanged, provided every site has a
positive probability of full recording. At each site $t$, independently across sites, record the full letter
with probability $\beta_t$, where $0<\beta_t\le1$, and otherwise record only the outcome, with a tag saying
which of the two was recorded. Restricting an LPS for the tagged process to the
fully recorded letters and dividing their maps by $\beta_t$ gives an LPS for the original process with the
same bond dimensions. Conversely, applying the recording rule to the maps of an LPS for the original process gives
an LPS for the tagged process with the same bond dimensions. The two processes therefore have marginals of equal
puri-rank at every length. The division by $\beta_t$ uses the site index $t$, on which the maps of an LPS may depend
(Definition~\ref{def:lps}) and those of a CP realization may not.
\section{Limits and open problems}\label{sec:open}

Theorem~\ref{thm:C}(7) excludes CP realizations for functions on words with a Zariski-dense quasi-realization on
$\Alb$. The exclusion of LPS of bounded bond dimension and its total variation bound concern the nine-letter
process from any state of $\Alb$ (Theorems~\ref{thm:lps} and~\ref{thm:tv}). No nonempty word of ideal outcomes
gives a unit of the closed word monoid. Ideal tests on $\Alb$ have finite realizations even when
their atoms generate it, with nonnegative realizations of dimension at most $3M+1$ for $M$ ideal frame tests
\cite[\S8.3, Prop.~8.10, p.~72]{EarlierSeq} and CP realizations of dimension at most $17n+1$ for $n$ ideal binary
tests \cite[\S8.1, Thm.~8.1, p.~66]{EarlierSeq}. The process $\nlp$ and unsharp binary tests whose atoms generate $\Alb$ also have
nonnegative realizations when only the outcome is recorded (Proposition~\ref{prop:erased}).

\emph{Hankel blocks: lengths and gap.} Theorem~\ref{thm:twelve} gives no value of $n_0$. The block
$H_{n_0,n_0}(\nlp)$, read as a probability distribution on $\Al^{2n_0}$, has positive total variation distance from
the probability distributions on $\Al^{2n_0}$ whose Hankel block at $(n_0,n_0)$ has complex psd rank at most $11$.
These form a closed set by the bounded normalization of the factors in step~\ref{st:cuts}. The same gap is a lower
bound for every block $H_{s,t}(\nlp)$ with $s,t\ge n_0$. Keeping the last $n_0$ past letters and the first $n_0$ future letters recovers
$H_{n_0,n_0}(\nlp)$ by stationarity and normalization. Summing the corresponding factors preserves their size,
and marginalization contracts total variation. What explicit $n_0$ and gap suffice?

\emph{Real and quaternionic lifts.} Real and quaternionic psd lifts of $\Om$ are those of
Definition~\ref{def:lift}(2), and real and quaternionic psd ranks of a Hankel block are defined as in
Definition~\ref{def:lift}(1) with $\Herm d\R$ and $\Herm d\Hq$ and the real part of the trace. Over both fields the real trace is cyclic and the
Hermitian spectral decomposition supplies the compression and square roots in step~\ref{st:cuts}.
The factor and limit arguments of steps~\ref{st:factors} and~\ref{st:cuts} therefore show that each
Hankel block $H_{s,t}(\nlp)$ with $s$ and $t$ sufficiently large has real and quaternionic psd ranks equal to the least sizes of psd lifts of $\Om$ over
their respective fields.

\leannote{route}{\leandecl{FiniteMemoryTargets.field_lift_ranges}. Lean builds a real lift of size $17$ in place of Yin's slice, and pulls back along $X\mapsto EXE^*$ with $E\in\Hq^{n\times(2n-1)}$ in place of the complex form.}
\begin{proposition}\label{prop:field-lifts}
The least size of a real psd lift of $\Om$ lies in $[14,17]$, and that of a quaternionic psd lift lies in $[7,9]$.
\end{proposition}

\begin{proof}
\emph{Real.} Yin's slice \cite[arXiv v1, \S1, pp.~2--3]{Yin1986} gives $17$.
View a real lift of size $k$ as a complex one in steps~\ref{st:factors}--\ref{st:hessian} of
Theorem~\ref{thm:twelve}. Replace $B_q$ by its real part, still psd with the same pairing
on $S$. The section $\sigma$ is real since $S$ is. Thus $P,N,Z,C,\beta_q$ are complexifications
of real ones. For $j=\dim_\C P=1$, the derivative $D$ embeds $\R^{16}$ in
$\mathrm{Hom}_\R(\R,\R^{k-1})$, so $k\ge17$.

For $j\ge2$ use steps~\ref{st:spinors}--\ref{st:codim} with real bases in the Hessian identity.
The forms $\phi_{il}$ are real on $\R^{16}$ with common real kernel $\ker T_q$ of dimension
eight, so their complex span has dimension eight. Thus $(\spadesuit)$ requires eight
independent values.

\needspace{5\baselineskip}
For a real null direction $[n]\in U$ (step~\ref{st:rows}), the rows killed by $n$ form $R_n$.
Its $\alpha$ basis rows have domain of dimension $j$, so $\alpha j\ge8$ and $\alpha+j\ge6$ by integrality. Write $\varrho=\dim R\le k-j$ for the
dimension of the row space and $\nu$ for the minimum common annihilator dimension on $Y$.
For $\nu=1$ the count by rows gives $\varrho\ge8+\alpha$, so $k\ge j+\varrho\ge14$
(and $k\ge8+9$ if $\alpha=1$). For $\nu\ge2$ the common kernel bound (iv) limits
each row to rank at most four. Thus $\alpha\ge2$, so the codimension bound applies
and $\varrho\ge11+\alpha-\nu$. For $\nu=2$ or $3$ this gives $k\ge15$ or $14$,
respectively. For $\nu\ge4$ each row has rank at most one, giving $\alpha\ge8$
and $\varrho\ge14$ since $\nu\le5$.

\emph{Quaternionic.} As $\Herm n\C\subset\Herm n\Hq$, a complex lift is quaternionic. In the complex form $\iota$ of
\cite[arXiv v1, \S II.C, eq.~(7)]{Graydon2013}, the antiunitary is $J(z,w)=(\bar w,-\bar z)$.
Every quaternionic line, viewed as a complex $2$-plane, meets the coordinate hyperplane $\C^{2n-1}\subset\C^{2n}$.
For a nonzero $z$ in the intersection, $z$ and $Jz$ form an orthogonal basis of that plane with equal norms.
Thus $zz^*+(Jz)(Jz)^*$ is $\|z\|^2$ times the projection onto the quaternionic line. The spectral decomposition therefore shows that
$X\mapsto\iota^{-1}(X+JXJ^{-1})$ maps the psd cone of $\Herm{2n-1}\C$ onto that of $\Herm n\Hq$,
where $X$ is extended by zero to $\C^{2n}$. Taking the preimage of a quaternionic lift of size $n$
gives a complex lift of size $2n-1\ge12$, so $n\ge7$.

For the upper bound let $\tau(b)=k\bar bk^{-1}$, an anti-automorphism of $\Hq$ fixing $1,i,j$, and
$\psi(a,b)=(a,\tau(b))$, an isometry $\Oc\to\Hq^2$, with $\Hq$ acting on $\Hq^2$ on the left. As
$(q,0)(c,d)=(qc,dq)$, $\psi(qz)=q\psi(z)$ for $q\in\R+\R i+\R j$. Write $u=\sum_ru_re_r$ in the basis
$e_r=1,i,j,k,\ell,i\ell,j\ell,k\ell$ and put $\hat u=(u_0+u_1i+u_2j,u_3,\dots,u_7)\in\Hq^{1\times6}$; then
$\psi(uz)=\hat uB(z)$, where $B(z)\in\Hq^{6\times2}$ has rows $\psi(e_rz)$, $r=0,3,4,\dots,7$. For $x,y\in\Oc^3$ with
$x_1,y_3$ real, as in \eqref{eq:twelve-pairing}, put
\[
\Lambda(x)=\bigl(x_1,\ \widehat{\bar x_2},\ \psi(\bar x_3)\bigr)\in\Hq^{1\times9},\qquad
\Gamma(y)=\begin{pmatrix}\psi(y_1)\\B(y_2)\\y_3\,1_2\end{pmatrix}\in\Hq^{9\times2}.
\]

Then $\Lambda(x)\Gamma(y)=\psi(x_1y_1+\bar x_2y_2+y_3\bar x_3)$, so $\tf{xx^*}{yy^*}=\|\Lambda(x)\Gamma(y)\|^2
=\operatorname{Re}\Tr\bigl(\Lambda(x)^*\Lambda(x)\,\Gamma(y)\Gamma(y)^*\bigr)$, as $\operatorname{Re}\Tr(AB)=
\operatorname{Re}\Tr(BA)$. Let $S\subseteq\Herm9\Hq$ be the real span of the $\Gamma(y)\Gamma(y)^*$ and
$\chi(\Gamma(y)\Gamma(y)^*)=yy^*$. As $\operatorname{Re}\Tr(\Lambda(x)^*\Lambda(x)\,\cdot)$ and $\tf{xx^*}{\chi\,\cdot}$ agree on the generators and the atoms $xx^*$ span $\Alb$, $\chi$ is well defined and they agree on $S$; since
$\operatorname{Re}\Tr(\Lambda^*\Lambda X)=\Lambda X\Lambda^*\ge0$ for psd $X$ and $\Om$ is self-dual,
$\chi(S\cap\{X\psd\})\subseteq\Om$; and this image is a convex cone containing every atom, so it is $\Om$.
\end{proof}

What are the least real and quaternionic sizes within these ranges?

\emph{Rates for LPS.} For a fixed bound on the bond dimension, what explicit choices of $k$ and $\delta$ work in
Theorem~\ref{thm:tv}? How fast does the puri-rank of the length-$L$ marginal of $\nlp$ grow with $L$?

\emph{Settings from a tight code.} The tight $39$-point codes of Cohn, Kumar and Minton
\cite[\S8.2, eq.~(8.2) and Theorem~8.3]{CohnKumarMinton2016} are unions of thirteen frames with
$\tr(p\circ q)=\tfrac13$ across frames \cite[\S3]{EarlierTight}. In the member of their four-parameter family with
all parameters $1$, number the frames $0,\dots,12$ and their outcomes as in \cite[\S4, eq.~(7)]{EarlierTight}. Take
three frames as unsharp frame tests at a common sharpness $0<\eta<1$, with equal setting probabilities and $\rho=e/3$.
Probabilities of words of length at most two depend only on the trace products $\tr(p\circ q)$, so the $286$ choices of
three frames agree there. They can differ at length three: at $\eta=\tfrac12$, with the settings in the order listed,
the conditional probability of recording $0$ three times is $25/648$ for frames $(0,1,2)$ and $24/648$ for frames $(0,1,4)$.

An exact computation outside the formalization finds $25$ triples whose atoms lie in a copy of $\Herm3\C$.
Sixteen are the three-element subsets of $\{0,3j+1,3j+2,3j+3\}$ for $j=0,1,2,3$.
The other nine are $\{4+s,7+t,10+u\}$ with $s,t,u\in\{0,1,2\}$ and $s+t+u\equiv0\pmod3$.
The remaining $261$ triples generate $\Alb$.

For a check from the frame coordinates, let $R_m$ be the real span of $\W w e$ for
$|w|=m$. Reversing the future words makes $H_{m,m}(p_{e/3})$ a Gram matrix divided
by three, of rank $\dim R_m$. Since $\sum_a W_a e=e$, summing over the first letter
gives $R_m\subseteq R_{m+1}$. The effects $\eta p+(1-\eta)e/3$ give $R_1$ as the span of the nine atoms.
For $m\ge1$, the next span is obtained by adjoining all $p\jp x$ for these atoms $p$
and $x\in R_m$, since for $f=ae+bp$ in Definition~\ref{def:tests},
$\Qr f x=a^2x+2ab(p\jp x)+b^2\tf px\,p$ with $ab>0$.
Thus the ranks are independent of $\eta$ in the stated interval.

For the generating triples the ranks are $19$ at $m=2$ and $27$ at $m=3$. For a function reproduced by an LPS, the
Hankel block at a position has rank at most the square of the bond dimension there, so the puri-ranks of their
length-four and length-six marginals are at least $5$ and $6$. For the triples in a copy of $\Herm3\C$, the rank at $m=2$ is $9$, so every CP
realization has dimension at least three. These functions have CP realizations of dimension three, so
$\mem(p_{e/3})=3$ for them.

\emph{Depolarized updates.} Each $W_a$ maps atoms to multiples of atoms. Apply
$\Delta_\varepsilon x=(1-\varepsilon)x+\varepsilon\tr(x)\,e/3$, $0<\varepsilon<1$, after each $W_a$, giving the process
$\nlp^{(\varepsilon)}(a_1\cdots a_n)=\tr(\Delta_\varepsilon W_{a_n}\cdots\Delta_\varepsilon W_{a_1}(e/3))$.
Write $B$ for the state space. Each normalized letter image lies in the compact set
$(1-\varepsilon)B+\varepsilon e/3$ inside the relative interior of $B$.
Each point of this set lies inside a small simplex in $B$ of full dimension in the trace-one
hyperplane. Finitely many such interiors cover the set. The convex hull of their vertices
therefore contains $e/3$ and every normalized image of the hull under a letter.
The map $\Delta_\varepsilon$ preserves trace, so the vertex construction in the proof of
Proposition~\ref{prop:erased} gives an exact finite nonnegative realization. This construction is outside Lean.
How fast do $\mem(\nlp^{(\varepsilon)})$ and the least dimension of a nonnegative realization grow as $\varepsilon\to0$,
and how does the growth of the least nonnegative realization compare with that for cones of psd matrices?
For a noisy qubit family, Fanizza, Lumbreras and Winter \cite[arXiv v2, Thm.~6, eqs.~(12)--(13)]{FLW2024} assume nonnegative realizations exist at every angle and give a lower bound on the worst-case classical memory for sufficiently weak noise. Svegborn, Bernal and Tavakoli \cite[Result~2 and eq.~(16), pp.~6--7]{SvegbornBernalTavakoli2026} study the classical message size for transmitting all pure states after isotropic noise, with shared randomness.

\emph{Real and quaternionic CP realizations.} A CP realization over $K\in\{\R,\Hq\}$ uses matrices over $K$ and the
real part of the trace. Under the hypotheses of Theorem~\ref{thm:B}, the proof of Proposition~\ref{prop:sufficiency} with
the standard inclusion $\Herm nK\subset M_n(K)$ gives dimension $n$ over $K$ for $\J=\Herm nK$, which is least, as real
CP realizations are complex and quaternionic ones of dimension $d$ are complex of dimension $2d$. For the other pairs
the least sizes of Jordan representations over $K$
are classical \cite[\S\S6.1--6.3, Props.~3--4, pp.~142--145]{Satake1972}\,\cite[p.~219]{Satake1976corr},
\cite[\S4, Prop.~(4.2), Table~1, pp.~10--11]{AtiyahBottShapiro1964}; they would be the least dimensions of CP realizations over $K$ if
Theorem~\ref{thm:A} held over $K$, which is not proved here. Are they the least dimensions over $K$?

\appendix
\section{Formalization}\label{app:formalization}

The \texttt{finite\_quantum\_memory} package uses Lean~\cite{deMouraUllrich2021} 4.36.0 and unmodified
Mathlib~\cite{Mathlib2020}; its proofs are kernel-checked with \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. It covers the numbered theorems, propositions, lemmas and corollaries.
The generalization of Lemma~\ref{lem:two-letter} lies outside the formalization, as do the
unnumbered results of Section~\ref{sec:open} on the Hankel gap, real and quaternionic
Hankel ranks, tight codes, depolarized updates and real and quaternionic CP realizations.
Margin notes give short declaration names and mark differences in the statement
or proof; the package README gives fully qualified names, the Lean statements, and how they imply the printed
results. Eight numbered results are proved in print only in outline, under the heading ``Idea of proof'':
Corollary~\ref{cor:dense-minimal}, Propositions~\ref{prop:congruence} and~\ref{prop:sizes}, Lemma~\ref{lem:interior},
Propositions~\ref{prop:sufficiency} and~\ref{prop:witness}, Lemma~\ref{lem:settings-dense} and Theorem~\ref{thm:C}; for
these the declarations named in the margin supply the detailed argument.
TauCeti~\cite{TauCeti2026} supplies
Lie-group and representation results. The author's earlier AI-generated development~\cite{EarlierSeq,EarlierSeqLean}
supplies the octonions, the Albert algebra and Albert's theorem; it adapts code under Apache~2.0 from the author's
earlier AI-generated formalization~\cite{MacGregor2026recognition} and Ehrlich's composition
algebras~\cite{Ehrlich2026composition}. Semialgebraic choice and generic analyticity come from seven files
adapted under Apache~2.0 from the formal-papers repository of Google DeepMind~\cite{DeepMindFormalPapers}.

\Needspace{9\baselineskip}

\Needspace{11\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{2}{24 December 2026} Section~\ref{ss:intro-earlier} now cites Dumas on compatibility across cuts and Bisio and coauthors on minima that cannot be attained together when classical storage is free. The discussion of Lemma~\ref{lem:quotient} credits Churilov for the common quotient map.
Proposition~\ref{prop:twelve-lift} now explains how to choose factors for all lengths at once.
The proof of Theorem~\ref{thm:twelve} separates the counts by row and by direction.
Lemma~\ref{lem:recurrent-semigroup} explains closure under positive rescaling.
Section~\ref{sec:open} lists the $25$ triples in complex subalgebras and gives a check of the ranks.
After Theorem~\ref{thm:tv} the comparison concerns Douglas and Mghirbi's examples with unbounded positive semidefinite ranks across cuts.

\PFversion{1}{9 December 2026} First public version.
\par\endgroup
\end{document}